\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks,unicode,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Poisson--Dirichlet Shapes and Macroscopic Cycle Mass in Three-Dimensional Quantum Interchange},pdfauthor={Qian Peng and Peiwei Wu}}
\newtheorem{theorem}{Theorem}

\newtheoremstyle{local}{5pt plus 2pt minus 1pt}{4pt plus 1pt minus 1pt}
  {\normalfont}{}{\bfseries}{.}{.5em}{}
\theoremstyle{local}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{example}{Example}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\cE}{\mathcal E}

\newcommand{\PD}{\mathrm{PD}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Tr}{\operatorname{Tr}}
\AddToHook{env/thebibliography/begin}{\small\interlinepenalty=10000\relax}
\title{Poisson--Dirichlet Shapes and Macroscopic Cycle Mass\\in Three-Dimensional Quantum Interchange}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026}
\begin{document}
\maketitle
\vspace{-1.6em}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}

\begin{abstract}
For T\'oth interchange on three-dimensional tori with weight two per cycle, the ranked cycle lengths divided by $L^3$ converge in law to $2mP$, $P\sim\mathrm{PD}(2)$, at sufficiently large fixed $\beta$. We start from the identity with rate-one nearest-neighbor exchanges and let $L\to\infty$ through all integers. The spontaneous magnetization $m$ satisfies $1-2m\asymp\beta^{-3/2}$ as $\beta\to\infty$.

For the $\mathrm{SU}(N)$ model with integer cycle weight $N\ge3$ and $0<\epsilon<1$ we prove long-range order at fixed $\beta\ge\beta_0(N,\epsilon)$. Let $X_L$ denote the ranked volume fractions and $Y_L$ the cycle fractions in global rank order in any deterministic rectangular box whose sides all diverge. Every subsequential joint limit has law $(MP,SP)$, where $P\sim\mathrm{PD}(N)$ is independent of $(M,S)$, $\mathbb{E}[S\mid M]=M$ and $1-\epsilon\le M,S\le\rho_N<1$. Both vectors normalized in $\ell^2$ converge jointly to the same $P/\|P\|_2$ along the full sequence.

We identify the ranks by reconnecting arcs with an independent Ewens permutation. A weak color field yields a positive Fourier kernel controlling visits of long arcs to one box.

For the pressure $p$ in a field counting one color, $\rho_N=1-Np'(0-)$. Whether $M=\rho_N$ almost surely in every limit remains open. This holds exactly when the one-site density has spectral diameter $\rho_N$ almost surely in every decomposition of every periodic zero-field local limit into extreme translation-invariant equilibrium states.
\end{abstract}

\section*{Introduction}
What is the probability that three independent uniform sites lie on one
cycle? For cycle fractions $x_i$ it is $p_3(x)$, where $p_j(x)=\sum_i x_i^j$.
With independent fair signs the spin projection $S(x)=\sum_i\varepsilon_i x_i$
satisfies $\E_\varepsilon S(x)^2=p_2(x)$. Its law determines the mean pair
probability but can leave the three-site question open.

\begin{example}[The missing third moment]\label{ex:signs}
For $x_i=2^{-i}$ and $P\sim\PD(2)$ independent of the signs,
\[
 S(x)\stackrel{\rm law}=S(P)\sim\mathrm{Unif}[-1,1],\quad
 p_2(x)=\E p_2(P)=\tfrac13,\quad
 p_3(x)=\tfrac17\ne\tfrac16=\E p_3(P).
\]
\end{example}
\begin{proof}
The bits $(1+\varepsilon_i)/2$ form the binary expansion of $(1+S(x))/2$,
and $p_j(x)=1/(2^j-1)$. For $a>0$, $P_a\sim\PD(a)$ ranks the pieces
obtained by breaking off independent $\mathrm{Beta}(1,a)$ fractions of
the remaining mass. Conditioning on the first fraction $B$ gives
$\E p_j(P_a)=\E B^j/(1-\E(1-B)^j)$, in particular $\E p_2(P_a)=1/(1+a)$.
At $a=2$ the mass with sign $+1$ is uniform on $[0,1]$ by Lemma~\ref{lem:ewens}.
\end{proof}

A swap within a cycle produces two cycles whose lengths are the cyclic
distances between the sites. In T\'oth's representation~\cite{toth} we mark sites in one box. Even a
cycle with the correct fraction of visits to a box may make all those
visits during its first half. If every long arc visits a positive
fraction of the box, enough marks cut the cycles into small pieces with
high probability.
After reweighting, a local change of clocks reconnects the pieces by an
independent Ewens permutation.

The distinction between a spin projection and a partition already arises
in the complete-graph transforms of Bj\"ornberg, Fr\"ohlich and
Ueltschi~\cite[Section 3 and Appendix D]{bfu}. Bj\"ornberg, Mailler,
M\"orters and Ueltschi~\cite{bmmu} prove nonidentifiability under fair
coloring even among residual allocation models.

On $\Lambda_L=(\mathbb Z/L\mathbb Z)^3$ of volume $V=L^3$ we start from the identity
and interchange labels at the rings of independent rate-one Poisson clocks on
unordered nearest-neighbor edges up to time $\beta$. If $\pi$ is their chronological
product (earliest map on the right), the density relative to this prior is
$\theta^{c(\pi)}/\E_{\rm prior}\theta^{c(\pi)}$, where $\theta>0$ and the cycle
count $c(\pi)$ includes fixed points. We denote the decreasing cycle lengths
divided by $V$ and padded by zeros by $X_L$.

The space
$\{x_1\ge x_2\ge\cdots\ge0:\sum_i x_i\le1\}$
is compact for coordinatewise convergence, equivalently convergence in each $\ell^p$, $1<p<\infty$,
since $\sum_{i>j}x_i^p\le(j+1)^{1-p}$.
Although $\sum_i X_{L,i}=1$, the limiting sum can be smaller, since mass in
cycles of length $o(V)$ disappears coordinatewise. We write $b\,\PD(a)$ for
the law obtained by multiplying each part by $b$.

\begin{theorem}[Two colors]\label{th:two}
For $\theta=2$ there exists $\beta_0<\infty$ such that, for every fixed $\beta\ge\beta_0$ and
$L\to\infty$ through all integer side lengths,
\begin{equation}\label{eq:two}
 X_L\ \Longrightarrow\ 2m\,\PD(2),\qquad
 m=\left.\partial_{h+}\right|_{h=0}\lim_{L\to\infty}
 \frac{1}{V}\log\Tr\exp\!\left(\beta\sum_e P_e+h\sum_x S_x^3\right).
\end{equation}
Here $P_e$ swaps two tensor factors and the $S^a$ are half the Pauli matrices. Moreover,
\[
  0<1-C\beta^{-3/2}\le 2m\le 1-c\beta^{-3/2}<1
\]
for absolute constants $C\ge c>0$.
\end{theorem}
In particular, three independent uniform sites, sampled with replacement, lie on
one cycle with limiting probability $(2m)^3/6$, by bounded continuity of $p_3$.
The dyadic partition of Example~\ref{ex:signs} at the same scale would give
$(2m)^3/7$. For two samples from the normalized limiting mass the coincidence
probability is $1/3$, compared with $2/3$ for $\PD(1/2)$.
Theorem~\ref{th:two} thus confirms at low temperature the cycle-weight prediction
of Goldschmidt, Ueltschi and Windridge~\cite[Conjectures 8.1--8.2 and Section 8.4]{guw}
for the ranked law in Misaki's question~\cite[Section 8.3(1)]{misaki}.
The asymptotics for a prescribed length and for pairs of equal lengths remain
outside the scope of rank convergence.

For higher colors we can identify the partition even when its total mass is
unknown. The relevant upper bound comes from a field counting sites of color
one. With $Q_1$ the corresponding number operator on $(\mathbb C^N)^{\otimes V}$, let
\[
 p(h)=\lim_{L\to\infty} V^{-1}\log\Tr\exp\!\left(\beta\sum_e P_e+hQ_1\right),
 \qquad a_-=p'(0-),\qquad \rho_N=1-Na_- .
\]
For two colors $\rho_2=2m$. The next result separates the role of this bound
from that of the cycle weight.
\begin{theorem}[Order and normalized shape for higher colors]\label{th:many}
Fix an integer $N\ge3$ and $0<\epsilon<1$.
For cycle weight $\theta=N$ on the same tori there is a finite $\beta_0(N,\epsilon)$ such that at each
fixed $\beta\ge\beta_0(N,\epsilon)$, writing $\rho=\rho_N$, we have
\[
 1-\epsilon\le\rho<1,\qquad
 \frac{(1-\epsilon)^2}{N+1}\le\liminf_L\E\|X_L\|_2^2
 \le\limsup_L\E\|X_L\|_2^2\le\frac{\rho^2}{N+1}.
\]
Every subsequential rank limit $X$ admits the representation
\[
 X=MP,\quad M=\sum_i X_i,\quad 1-\epsilon\le M\le\rho\ \text{a.s.},
 \qquad P\sim\PD(N)\ \text{independent of }M .
\]
Consequently, along all integer sides tending to infinity,
\[
           X_L/\|X_L\|_2\ \Longrightarrow\ P/\|P\|_2
           \qquad\text{in }\ell^2 .
\]

Let $B$ be any deterministic rectangular box with all side lengths tending to infinity.
In the order of the global cycles $C_i$ (breaking ties by a fixed rule), put
$Y_{L,i}=|C_i\cap B|/|B|$.
The pairs $(X_L,Y_L)$ are tight in $\ell^2\times\ell^2$ and every joint limit has the form
\begin{equation}\label{eq:joint}
 (X,Y)=(MP,SP),\qquad 1-\epsilon\le S\le\rho,\qquad \E[S\mid M]=M .
\end{equation}
Here $P$ is independent of $(M,S)$. In particular $\E[Y\mid X]=X$, and the two
normalized vectors converge jointly to the same random vector.
The assertion holds simultaneously for any fixed finite list of such boxes, with $P$
independent of the entire vector of masses.
\end{theorem}

The distinction between the two normalizations matters here. Only after taking
the rank limit can we recover a sum-one partition as $X/M$. Division by the
Euclidean norm already removes the scale at finite volume and is continuous
at every nonzero limit. The relation $\E[S\mid M]=M$ still allows the box mass
to fluctuate at fixed global mass.

For $N\ge3$ it remains open whether the law of $M$ is the same on all
subsequences at fixed $\beta$, or whether $M=\rho$ almost surely. The choice
of temperature depends on $\epsilon$, so we cannot send $\epsilon$ to zero
at fixed $\beta$. Proposition~\ref{prop:gap} separates two possible losses
in the limiting pair probability. In a decomposition of a periodic zero-field
local limit, extreme components may have one-site radii below $\rho$, and
the local mass may fluctuate about $M$. Saturation along the full sequence
is equivalent to maximal radius almost surely in every such decomposition
of every periodic limit.

Even the pressure bound falls short of one. For every fixed integer $N\ge2$,
\begin{equation}\label{eq:thermal}
 \liminf_{\beta\to\infty}\beta^{3/2}(1-\rho_N)
 \ \ge\ \frac{N\zeta(3/2)}{(4\pi)^{3/2}} .
\end{equation}
For $N=2$ the sharper magnetization asymptotics in~\cite[Theorem 1.1]{bloch}
and~\cite[Theorem 2.5]{misaki} give equality in the limit. In the spin normalization
of~\cite{bloch}, $P_{xy}=2\mathbf S_x\cdot\mathbf S_y+I/2$ gives inverse temperature
$2\beta$ at unit coupling. We give direct bounds here to keep the ranked law independent
of those results.
For $N\ge3$ the estimate concerns the pressure ceiling itself.

\subsection*{From spin averages to cycles}
The difficulty in changing clocks locally is that each cycle carries a
weight, however far it travels outside the box. Wen~\cite[Sections 10.2--10.6]{wen}
developed local replacement and Fourier arguments for unweighted interchange.
Misaki~\cite{unweighted} treats the unweighted ranks and winding, and
Klippel~\cite[Theorem 1.4 and Section 5.3]{klippel} reconnects nearby marks
and compares second moments for that law. At weight $\theta$ we must first
remove the contribution of the $K$ old cycles touched by the marks. The
factor $\theta^{-K}$ biases the choice of marks, but the new cycles receive
exactly the Ewens weights. One permutation therefore acts on all the
weights of each piece, giving the common partition in \eqref{eq:joint}.

A cycle can spend the right fraction of its time in the box and still
avoid it for half its length. To control the gaps between marks at
integer weights $N\ge2$, we insert two spin flips in a field of order
$V^{-1}$. The field distinguishes the possible
separations of the flips along a cycle. Positivity of the resulting
Fourier kernel lets us control the distribution of visits along the
cycle by comparing pair probabilities in the box and on the torus.
In two colors we prove that both attain the pressure bound. The argument in
Sections~\ref{sec:pins}--\ref{sec:radius} adapts the sparse pins, field
comparisons, negative square and harmonic selection of OpenAI~\cite{spont,sphere}
to all integer sides. The spherical law of~\cite[Theorem 1.1 and Sections 2--8]{sphere}
concerns even cubes.

Misaki~\cite[Theorem 2.2(2b--d) and Theorem 2.3]{misaki} gives centered two-color spin estimates
for all sides, long-mass and spin-radius tails along even sides, and a limiting clock law and
nonperiodic density along that even sequence.
Chen~\cite[Theorem 1.1 and Proposition 3.1]{chen} derives spatial and contact estimates on even cubes
under two spin hypotheses.
A maximum over cycles of cell-averaged absolute errors, as in Proposition 3.1
there, need not bound the sum of squared cell errors over many small cycles.
The assumed centered spin estimate offers a different possible route to that sum.

For higher colors the box and torus spin averages agree in direction
in the limit, although their lengths may differ. Inserting a diagonal
observable alongside the spin flips cancels the unknown ratio of the
lengths. The resulting lower bound on visits to the box suffices for
reconnection. To compare directions we adapt the angular method of
Mishra and Senthilkumar~\cite{ms} and its use for bond dilution
in~\cite{pw}. In Sections~\ref{sec:measure}--\ref{sec:scales}, measurements
near a surface give the initial estimates, and exchange currents in
two-color compressions let us follow the direction to larger scales.
Section~\ref{sec:rank} uses this alignment to identify the common partition.

The $\SU(N)$ interaction here is the swap in the fundamental representation.
For example, at $N=3$ it is $\boldsymbol S_x\cdot\boldsymbol S_y+(\boldsymbol S_x\cdot\boldsymbol
S_y)^2-I$ in spin-one notation, as follows on the three total-spin sectors.
The bilinear Heisenberg interaction alone has different eigenvalues.
Caci, Chudy, Mendez Mariscal, Ueltschi and Wessel~\cite[Sections II.A--B]{caci} study precisely this
cubic $\SU(3)$ point. They compute the order-parameter distribution under a
rank-one symmetry-breaking hypothesis and, separately, under the $\PD(3)$
conjecture, comparing both predictions with quantum Monte Carlo data.
Here the ranked shape follows from the exchange histories.
The deterministic mass in Ueltschi's loop conjecture~\cite[Conjecture 2]{uel} remains a separate issue
for $N\ge3$.
Pure transpositions correspond to $u=1$, outside the interval $0\le u\le1/2$ in~\cite[Theorem
5.1]{uel}.

Section~\ref{sec:face} relates the remaining question about mass to
pressure. Slowly varying rotations explain why a finite difference can
miss the pressure slope at zero. They also give a lower bound on the
probability of a short measured average that matches the upper bound
in the power of the box width. The appendices discuss uniform split--merge
and two obstructions to extending the two-color argument.

\section{From a local swap to Ewens resampling}\label{sec:reroute}
A swap cuts a cycle or joins two cycles according as its two sites lie
on the same cycle or on different ones. For a positive integer $N$ the
resulting change in $N^{c(\pi)}$ has a trace interpretation. At cycle
weight $N$ let $H_0=\beta\sum_e P_e$, $\gamma=e^{H_0}/\Tr e^{H_0}$ and
$\langle A\rangle=\Tr(\gamma A)$. The prior mean permutation operator
is $\exp(\beta\sum_e(P_e-I))$ by the generator formula. In its trace
a basis coloring contributes to a given permutation precisely when it
is constant along each cycle. There are $N^{c(\pi)}$ such colorings,
so the quantum law of the occupation counts $n_i$ is obtained by coloring
the cycles independently and uniformly under the tilted law. Arbitrary
nonnegative time-homogeneous rates enter as coefficients of the edge terms.

\begin{lemma}[One swap]\label{lem:swap}
Let $N\ge2$. For distinct sites $x,y$ with common-cycle probability $s_{xy}$,
\begin{equation}\label{eq:swap}
 N s_{xy}+N^{-1}(1-s_{xy})=\langle P_{xy}\rangle\le1,\qquad
 \E p_2(X_L)\le(1+N/V)/(N+1).
\end{equation}
\end{lemma}
\begin{proof}
Insertion multiplies the trace weight by $N$ on a common cycle and by $N^{-1}$
otherwise. Since $P_{xy}\le I$ and $N-N^{-1}>0$, we get $s_{xy}\le1/(N+1)$.
Averaging over independent sites includes a fraction $1/V$ of coincident
pairs, giving the second bound. For a uniform permutation prior, invariance
under swaps gives equality after tilting by $N^c$.
\end{proof}

For real $\theta>0$ the same changes in the cycle count determine the relative
weights of all reconnections. We shall use the resulting law twice, first
to rank the new cycles and later to color their limiting masses. We write
$a^{\overline k}=a(a+1)\cdots(a+k-1)$, with empty product one.

\begin{lemma}[Ewens sampling and coloring]\label{lem:ewens}
Give $\xi\in\mathfrak S_k$ probability $a^{c(\xi)}/a^{\overline k}$, $a>0$.
At finite $k$, independent uniform $N$-coloring of the cycles gives Dirichlet--multinomial
letter counts with parameters $k$ and $(a/N,\ldots,a/N)$.
As $k\to\infty$ the ranked cycle fractions converge in law to $\PD(a)$.
Independent uniform $N$-coloring of the parts of this limiting partition gives color masses with
law $\mathrm{Dirichlet}(a/N,\ldots,a/N)$.
\end{lemma}
\begin{proof}
Inserting the last letter as a singleton or after any previous letter proves the normalizer and
consistency under deletion.
Choosing the other members and cyclic order of the cycle of 1 gives size-$j$ probability
\[
 \binom{k-1}{j-1}(j-1)!\,a\,\frac{a^{\overline{k-j}}}{a^{\overline k}}
 =\binom{k-1}{j-1}\int_0^1 t^{j-1}(1-t)^{k-j}a(1-t)^{a-1}\,dt.
\]
Thus the cycle size has law $1+\mathrm{Binomial}(k-1,B)$ mixed by
$B\sim\mathrm{Beta}(1,a)$. Since the remaining permutation conditional on the
removed cycle is again Ewens, successive removals give independent beta breaks
in the limit by the binomial law of large numbers. The expected remaining
fraction after $j$ removals is at most $(a/(1+a))^j$, which justifies ranking
and shows that the limiting total mass is one.

Coloring first, the probabilities of counts $s_1+\cdots+s_N=k$ are
$\binom{k}{s_1,\ldots,s_N}\prod_j(a/N)^{\overline{s_j}}/a^{\overline k}$ since
each cycle now has weight $a/N$ in its assigned class.
By beta integration this is a multinomial law mixed over the stated Dirichlet vector.
The counts are uniform on compositions when $a=N$.
Conditional on the mixing vector, the fractions converge to it by the law of large numbers.
They also converge in law to the color masses of the limiting partition by first coloring finitely
many ranks and then letting the tail mass vanish.
\end{proof}

\subsection{The geometric input}\label{sec:input}
To see what information a cut requires, consider an even-sided torus and a
fixed permutation with two cycles of length $V/2$. Each contains half the
sites of a small box $B$ of even volume,
all in the first half of the cycle. Both whole cycles have the correct box
fractions, yet each contains an arc of length $V/4$ that marks in $B$ can
never cut. The passage from whole cycles to arcs below uses an estimate
averaged over the interchange law.

For a set $I$ let $\mu_B(I)=|B\cap I|/|B|$ and $\lambda(I)=|I|/V$.
At each fixed integer $r$, $B$ is a uniformly translated rectangular box with
side lengths in $[r/2,4r^2]$ (one deterministic shape for each $L,r$ suffices).
The uniform arc estimate asks that for every $\delta>0$,
\begin{equation}\label{eq:arcs}
 \lim_{r\to\infty}\limsup_{L\to\infty}
 \Pr\left(\sup_{C,\ I\subseteq C}|\mu_B(I)-\lambda(I)|>\delta\right)=0,
\end{equation}
where $I$ ranges over all consecutive cyclic arcs, including whole cycles.
All estimates can be restricted to a subsequence.
In practice one can use cubes of side $r$.

For the cuts themselves, it suffices that no long arc receives too little box mass.
More precisely, we ask that for each $\eta>0$ there be a deterministic
$a(\eta)>0$ such that
\begin{equation}\label{visit}
 \limsup_{r\to\infty}\limsup_{L\to\infty}
 \Pr\bigl(\exists C,\ I\subseteq C\text{ a cyclic arc},\
     |I|\ge\eta V,\ \mu_B(I)\le a(\eta)\bigr)=0 .
\end{equation}
It suffices to use an unbounded sequence of widths, for instance dyadic $r$.
In particular \eqref{eq:arcs} with $\delta=\eta/3$ gives $a(\eta)=\eta/2$.
For higher colors we shall prove \eqref{visit} directly. For two colors the
starting point is instead the mean-square discrepancy on whole cycles,
\begin{equation}\label{eq:whole}
 \lim_{r\to\infty}\limsup_{L\to\infty}
 \E\sum_C\big(\mu_B(C)-\lambda(C)\big)^2=0.
\end{equation}
Translation averaging gives the exact identity
\begin{equation}\label{eq:pairdiff}
 0\le \E\sum_C(\mu_B(C)-\lambda(C))^2
 =\E\sum_C\mu_B(C)^2-\E\sum_i X_{L,i}^2 ,
\end{equation}
since the conditional mean of $\mu_B(C)$ given the cycles is $\lambda(C)$.
Thus \eqref{eq:whole} compares the probabilities that two independent sites
lie on one cycle, first in a common box and then on the torus.

\begin{theorem}[Spatial criterion]\label{th:arc}
On the homogeneous nearest-neighbor tori above, fix $\beta>0$ and $\theta>0$.
Along any sequence of integer side lengths tending to infinity for which the spatial arc
estimate~\eqref{eq:arcs} holds, each subsequential rank limit has law $MP$ with $0\le M\le1$ and
$P\sim\PD(\theta)$ independent of $M$.
The weaker lower bound~\eqref{visit} suffices as well.
For integer $\theta=N\ge2$, the whole-cycle estimate~\eqref{eq:whole} implies~\eqref{eq:arcs}.
\end{theorem}

\subsection{Changing the early clocks}\label{sec:change}
A permutation of the marks can be realized by changing only the early clocks
inside the box if no ring crosses its boundary. Averaging the likelihood ratio
over translates makes it insensitive to a change in one such history. We
will truncate its reciprocal, since this argument alone gives no pointwise
lower bound.

For fixed $k$ and $|B|\ge k$, we draw $k$ distinct uniform marks in $B$ and
independently permute them uniformly by $\tau$. Let $A_B$ be the event of no
boundary rings in $[0,u]$, $0<u<\beta$. The internal permutation $\gamma_B$
in this interval has prior mass function $p_B$ of full support by connectivity.
A product of at most $k-1$ transpositions changes the cycle weight by a factor
between $d$ and $1/d$, where $b=\max(\theta,\theta^{-1})$ and $d=b^{1-k}$.
Summing over all $V$ translates, we define
\[
 R_B=\one_{A_B}\E_{\mathrm{marks},\tau}
               \frac{p_B(\gamma_B\tau^{-1})}{p_B(\gamma_B)},\qquad
 R=V^{-1}\sum_B R_B,\quad a=V^{-1}\sum_B\one_{A_B}.
\]

\begin{lemma}[Local change of law]\label{lem:change}
Uniformly for $|F|\le1$ on final permutations, at fixed $k,r,u$,
\begin{equation}\label{eq:reweight}
 \E F(\pi)=
 \E\left[\frac{\theta^{c(\pi\tau)-c(\pi)}}{\max(R,d/4)}
                   F(\pi\tau)\right]+O_{k,r,\theta}(u)+o_L(1).
\end{equation}
\end{lemma}
\begin{proof}
At fixed $k,r,u$ all the ratios are bounded. Changing one early internal
history affects only overlapping clock neighborhoods, hence changes $R$ by
$O_{k,r,u}(V^{-1})$. This permits the substitution $\gamma_B\mapsto\gamma_B\tau$
even in the presence of a bounded Lipschitz function $\psi$ of $R$. We obtain
\begin{equation}\label{eq:insert}
 \E[\psi(R) R F(\pi)]
 =
 \E\left[\psi(R)\one_{A_B}
   \theta^{c(\pi\tau)-c(\pi)}F(\pi\tau)\right]+o_L(1).
\end{equation}
Here $\E$ includes the tilted history and the independent choices.
Indeed, conditional on the exterior clocks we can evaluate $\psi$ on both
sides with the early internal clocks deleted. On $A_B$ the remaining dependence
on those clocks is through their permutation alone, so the substitution in
its prior mass function is exact. Restoring $\psi$ costs at most its Lipschitz
constant times the oscillation of $R$ times a bounded factor, since
$|c(\pi\tau)-c(\pi)|\le k-1$ by transposition distance.

A single ring can change the weight by at most a factor $b$. Integrating
out a marked Poisson point therefore bounds the expected number of rings
in any region by $b$ times its prior mean, in particular
$\E(1-a)\le C_rbu$. To estimate how often the truncation matters, we
use \eqref{eq:insert} with $F=1$ and a Lipschitz cutoff $0\le\psi\le1$
equal to one below $d/4$ and zero above $d/2$. The cycle weight ratio
is at least $d$, whereas $R\psi(R)\le(d/2)\psi(R)$. Consequently
$d\E[\psi a]\le(d/2)\E\psi+o_L(1)$, so
$\Pr(R<d/4)\le\E\psi\le2C_rbu+o_L(1)$.
Returning to \eqref{eq:insert} with $\psi(R)=1/\max(R,d/4)$, we can now
replace $R\psi(R)$ by one on the left and remove $\one_{A_B}$ on the right
at total cost $O_{k,r,\theta}(u)+o_L(1)$. This proves \eqref{eq:reweight}
without assuming independence of distant regions under the tilt.
\end{proof}

\begin{proposition}[Independent reconnection]\label{prop:reroute}
Cut at the marks.
Label each incoming piece by its terminal mark, including that mark and excluding the preceding one.
Let $\sigma$ send each mark to the next on its cycle, $K=c(\sigma)$.
On the right of \eqref{eq:reweight}, weight the history, box and marks by
\[
 W=\frac{\theta^{\overline k}}{k!}\frac{\theta^{-K}}{\max(R,d/4)},
\]
then independently reconnect the pieces by Ewens$(\theta)$, retaining untouched cycles.
After normalization the output differs from the original law by $O_{k,r,\theta}(u)+o_L(1)$ in total
variation.
\end{proposition}
\begin{proof}
From terminal $i$ the new edge follows the old outgoing edge at $\tau(i)$, so the successor is
$\sigma\tau$.
For instance, if the four marks occur in order on one cycle, then
$(1\,2\,3\,4)(1\,3)=(1\,4)(2\,3)$. The pieces ending at $1$ and $4$ now
form one cycle, those ending at $2$ and $3$ the other. Their lengths add
within each pair, as do their numbers of visits to any observation box.

Only the touched cycles change in number, from $K$ to $c(\sigma\tau)$.
As $\tau$ runs through the permutations of the marks, each possible
successor permutation $\xi=\sigma\tau$ occurs once. Thus
\[
 \frac{1}{k!}\sum_\tau \theta^{c(\sigma\tau)-K} F(\pi\tau)
 =\frac{\theta^{\overline k}}{k!}\theta^{-K}
   \sum_{\xi\in\mathfrak S_k}\frac{\theta^{c(\xi)}}{\theta^{\overline k}}
    F(\pi\sigma^{-1}\xi),
\]
where the permutations fix unmarked sites. The last sum averages over an
Ewens permutation $\xi$ whose law is the same for every choice of the
old connections.
With $F=1$, \eqref{eq:reweight} gives $\E W\to1$ as $L\to\infty$ and
then $u\downarrow0$ at fixed $r,k$. Once $\E W\ge1/2$, the normalized
input density is at most $8\theta^{\overline k}\max(1,\theta^{-k})/(k!d)$
uniformly in $r,u,L$. Conditional on the history and box, only
$\theta^{-K}$ biases sampling without replacement, since $R$ already
averages over the marks.
\end{proof}

In the four-mark example the same pairs of pieces supply both the lengths
and the visits. For many marks the following variance bound shows how
each resulting weight concentrates around its share of the total.

\begin{lemma}[Weights under one reconnection]\label{lem:weights}
Let $\xi$ be an Ewens permutation of $k$ letters, independent of the entire
random vector $(w_1,\ldots,w_k)$ with $w_i\in\mathbb R^d$, and put
$H=\sum_i w_i$. If the cycles $D$ of $\xi$ are ordered by decreasing size
with ties broken by independent uniform randomization, then
\[
 \E\!\left[\sum_D
 \left\|\sum_{i\in D}w_i-\frac{|D|}{k}H\right\|_2^2
 \ \middle|\ (w_i)_i,(|D|)_D\right]\le\sum_i\|w_i\|_2^2 .
\]
\end{lemma}
\begin{proof}
Conditional on the weights and cycle sizes, conjugation invariance makes
the letters of each size-$j$ cycle a uniform $j$-subset. In a coordinate
with weights $v_i$ the sum over this subset has mean $j\sum_i v_i/k$ and,
for $k>1$, variance
\[
 \frac{j(k-j)}{k(k-1)}\sum_i (v_i-\bar v)^2
 \le \frac jk\sum_i v_i^2,\qquad \bar v=k^{-1}\sum_i v_i .
\]
Summing first over coordinates and then over cycles proves the bound, which
is immediate for $k=1$.
\end{proof}

For a fixed number of nonnegative coordinates with bounded totals, the
right side tends to zero as soon as the largest weight in each coordinate
does. The point of the visit condition is to ensure this smallness for the
lengths, despite the bias in the old marks.

\begin{proof}[Resampling assertion of Theorem~\ref{th:arc}]
For $\epsilon>0$, each cycle of length $|C|>\epsilon V$ can be divided into
$\lceil3|C|/(\epsilon V)\rceil$ nearly equal arcs. At large $V$ their lengths
lie in $[\epsilon V/5,\epsilon V/2]$, so there are at most $5/\epsilon$ in total.
Off the bad event in \eqref{visit} each has box mass at least $a_*=a(\epsilon/5)$.

Provided $|B|\ge2k/a_*$, conditioning on the history, box and all other
marks leaves at least $a_*|B|/2$ choices in each such arc. Adding a mark
changes $K$ by at most one, so the relative weights of these choices
and any others differ by a factor of at most $b$. The chance of hitting
the arc is therefore at least $a_*/(2b)$ even if we condition only on
earlier misses at fixed history and box. A union bound over the arcs gives
a miss probability under the normalized input law of at most its bad-box
probability plus $(5/\epsilon)(1-a_*/(2b))^k$.

If every arc is hit, a cut interval on a long cycle spans at most two arcs.
The largest piece and the largest untouched cycle then both have volume
fraction at most $\epsilon$.

The density bound in Proposition~\ref{prop:reroute} depends on $k$. Thus on
a rank-convergent subsequence, as $\epsilon\downarrow0$, we first let $k$
grow fast enough to make the miss term vanish. With this $k$ fixed, we can
make the biased bad-box probability small by taking $r$ large in \eqref{visit}.
Only then do we take $u$ small and finally $L$ large on the subsequence.
Both maxima vanish in probability along this choice, and \eqref{eq:reweight}
preserves the rank limit.

For the normalized lengths $w_i$ of the incoming pieces, $H=\sum_i w_i\le1$.
The bound in Lemma~\ref{lem:weights} is at most $H\max_i w_i$, which tends
to zero in expectation by boundedness. Thus the new cycle lengths in volume
units differ uniformly by $o_{\Pr}(1)$ from $H$ times the Ewens label
fractions. Ranking contracts the maximum norm, and adding the untouched
cycles changes it by at most their largest fraction, using zero padding.
Along a further subsequence $H$ converges in law to some $M$. The Ewens
label fractions are independent of $H$ for each $k$ and converge by
Lemma~\ref{lem:ewens} to $P\sim\PD(\theta)$. The output limit is therefore
$X=MP$ with $P$ independent of $M$. Since $\sum_i P_i=1$, the total
mass of $X$ is $M$, including when $M=0$. This sum is measurable as the
supremum of its finite partial sums, so on $\{M>0\}$ the output itself
determines the sum-one partition $X/M$.
\end{proof}

\section{A spin-flip test for cyclic arcs}\label{sec:modes}
In the example of Section~\ref{sec:input}, each of the two half-volume
cycles carries half the box mass, all on one half of the cycle. A test
of the constant Fourier mode sees only the total. To locate the mass
along the cycle we use two spin flips. A weak field gives different
weights to different separations of the flips and thereby detects each
fixed nonzero mode.

For integer $N\ge2$ let $a=e^{-1/V}$ and let $Q_2$ count color 2.
We allow diagonal coefficients in the flip
$T=\sum_x F_x E_{12}^{(x)}$ to accommodate the later comparison of aligned
averages. Here $E_{ij}$ are matrix units and the $F_x$ are real diagonal
functions unchanged by interchanging 1 and 2 at any site separately.
For $C=(x_0,\ldots,x_{l-1})$ we give $C$ color 1 and the other cycles $D$
independent uniform colors $i_D$. Denoting the resulting value of $F_{x_s}$
by $f_{x_s}$, we write $\widehat f_C(j)=\sum_s f_{x_s}e^{2\pi ijs/l}$.

\begin{lemma}[Positive Fourier kernel]\label{lem:kernel}
With $\E_{-C}$ denoting this outside coloring,
put $\mathcal K_C(f)=\sum_{s,t=0}^{l-1} f_{x_s} f_{x_{s+t}} a^t$ (cyclic indices). Then
\[
 0\le\Tr(\gamma a^{Q_2}TT^*)=
 \frac1N\E\sum_C\E_{-C}\left[
 a^{\sum_{D\ne C}|D|\one_{\{i_D=2\}}}\mathcal K_C(f)\right]
 \le\langle TT^*\rangle,
\]
where
\begin{equation}\label{eq:fourier}
 \mathcal K_C(f)
 =\frac{1-a^l}{l}\sum_{j=0}^{l-1}
 \frac{1-a\cos(2\pi j/l)}{(1-a)^2+2a(1-\cos(2\pi j/l))}
 |\widehat f_C(j)|^2.
\end{equation}
For $l\ge\eta V$ each fixed integer $j$, read modulo $l$, has coefficient at least
$(1-e^{-\eta})/[2(1+(2\pi j/\eta)^2)]$.
\end{lemma}
\begin{proof}
Since $Q_2$ commutes with $H_0$ and $e^{-1}I\le a^{Q_2}\le I$, the trace bounds follow without
commuting $T$ through the field.
In the trace the two flips must occur on one cycle, where they force color
2 on a directed arc of $t$ steps and 1 elsewhere. This costs one free
color, including at coincidence where $E_{12}E_{21}=E_{11}$ gives $t=0$.
The $F_x$ commute with the flips and see the same values on both arcs.
Reversing the orientation merely transposes the real quadratic form.
At zero field the same finite sum, with $a=1$, gives
\begin{equation}\label{eq:zero}
 \langle TT^*\rangle=\frac1N\E\sum_C\E_{-C}|\widehat f_C(0)|^2.
\end{equation}

For $a=e^{-1/V}$ the geometric series gives circulant eigenvalues
$(1-a^l)/(1-a e^{2\pi ij/l})$, whose real parts yield \eqref{eq:fourier}.
For $l\ge\eta V$ the numerator of the fraction in that formula is at
least $1-a\ge1/(2V)$ and the denominator at most $V^{-2}+(2\pi j/l)^2$.
Together with $\eta V\le l\le V$ these bounds give the stated coefficient
estimate. The colors outside $C$ contribute a factor at least $e^{-1}$,
since at most $V$ sites can have color two.
\end{proof}

\begin{lemma}[From modes to intervals]\label{lem:grid}
Let $\nu_C,\nu_C^0$ be positive measures of mass at most one on the circle, possibly random, with
$\nu_C^0(J)\le |J|+2/V$ on intervals.
If the maximum over the specified cycles of the absolute Fourier discrepancy tends to zero in
probability at every fixed integer frequency, so does the supremum of interval discrepancies over
these cycles.
\end{lemma}
\begin{proof}
For the finitely many intervals of a fixed regular grid, continuous upper
and lower approximations to their indicators can differ only in narrow
collars of the endpoints. Uniform trigonometric approximation and the mass
bounds give convergence of the discrepancies for these continuous functions
from the Fourier hypothesis. In passing to indicators we pay only the mass
that the comparison measure assigns to the collars. Positivity then bounds
an arbitrary interval between its inner and outer grid intervals, at a
further cost of twice the mesh plus $O(1/V)$. Letting the collar widths and
then the mesh decrease to zero proves the claim. A discrete arc is represented
by a half-open interval of length $|I|/l$, also when it crosses the origin.
\end{proof}

For scalar coefficients the zero mode in \eqref{eq:zero} is just a sum
over a whole cycle. This is where the mean-square hypothesis enters.

\begin{proof}[Completion of Theorem~\ref{th:arc}]
For $F_x=f_x=\one_B(x)/|B|-1/V$, \eqref{eq:zero} equals
$N^{-1}\E\sum_C(\mu_B(C)-\lambda(C))^2$ at fixed $B$.
In the weak field the outside average is
$\prod_{D\ne C}\frac{N-1+a^{|D|}}{N}\ge e^{-1}$. Positivity in
Lemma~\ref{lem:kernel} therefore lets \eqref{eq:whole} control every fixed
Fourier discrepancy in mean square, even with the maximum
inside the expectation over $l\ge\eta V$, for the measures
\[
 \nu_C=\frac1{|B|}\sum_{s:x_s\in B}\delta_{s/l},\qquad
 \nu_C^0=\frac1V\sum_{s=0}^{l-1}\delta_{s/l}
 \quad\text{on }\mathbb R/\mathbb Z .
\]
The lattice count for $\nu_C^0$ gives the interval bound in Lemma~\ref{lem:grid}.
On shorter cycles the error is at most $\eta+|\mu_B(C)-\lambda(C)|$,
so letting $\eta$ decrease to zero gives \eqref{eq:arcs} without conditioning
on the order of marks.
\end{proof}

\section{When a pair probability determines all ranks}\label{sec:pairs}
By \eqref{eq:pairdiff}, if the global pair probability reaches an upper
bound valid also for local pairs, the whole-cycle discrepancy must vanish.
Two constraints give such a bound. Color symmetry limits the relative
sizes of the cycles on general graphs, while pressure limits their total
mass on the torus.

\begin{theorem}[Color symmetry and pressure]\label{th:color}
On any sequence of growing finite graphs with time-homogeneous nonnegative exchange rates and integer
weight $N\ge2$, a rank limit $X$ of deterministic total mass $\rho>0$ satisfies
\begin{equation}\label{eq:masspair}
 \E\sum_i X_i^2\le \rho^2/(N+1).
\end{equation}
For $N\ge3$ allow the mass $M=\sum_i X_i$ to be random.
If $\Pr(M>0)>0$ and the conditional law of $X/M$ given $M>0$ is $\PD(a)$, then $a\ge N$.
Equality is attainable. No independence of shape and mass is assumed.

In the homogeneous nearest-neighbor model on periodic cubes at fixed $\beta>0$, let $Q_1$ count sites
of color one in $(\mathbb C^N)^{\otimes V}$, and set
\[
 a_-=\left.\partial_{h-}\right|_{h=0}\lim_{L\to\infty}
 V^{-1}\log\Tr\exp\!\left(\beta\sum_e P_e+hQ_1\right),\qquad \rho_N=1-Na_- .
\]
Then $0\le\rho_N\le1-e^{-6\beta}$ and
$\limsup_L\E\sum_i X_{L,i}^2\le\rho_N^2/(N+1)$.
Convergence of the second moment to this upper bound is equivalent to $X_L\Rightarrow\rho_N\,\PD(N)$.
\end{theorem}
For two colors $\rho_2=2m$. Equality of a limsup alone identifies only the
subsequences attaining it. The visit bound in Theorem~\ref{th:arc} will let
us treat higher colors without assuming equality.
\subsection{Color symmetry on finite graphs}\label{sec:colors}
For the finite-volume color fractions $Z_{j,L}=n_j/V$, the part of the
mass that disappears from the ranks still contributes equally to all
colors in the limit. Indeed, along a subsequence with rank limit $X$
and $M=\sum_i X_i$, the vector $(Z_{j,L})_j$ converges in law to
\[
 Z_j=(1-M)/N+\sum_i X_i\one_{\{\iota_i=j\}},
\]
where the $\iota_i$ are independent uniform colors independent of $X$.
To see this, we center the color indicators. Before and after passage to
the limit the vector tail beyond rank $k$ then has conditional mean
square at most $(1-1/N)/(k+1)$, by the squared tail bound for the ranks.

\begin{lemma}[Two-color radius]\label{lem:color}
For the limiting fractions, also for growing regions in states invariant under common color rotations,
one can realize the joint marginal
\begin{equation}\label{eq:grid}
 D=Z_1-Z_2=R U,\qquad U\ \text{uniform on }[-1,1]
 \text{ independent of } (R,Z_3,\ldots,Z_N).
\end{equation}
If $Z_i\ge t$ almost surely for all $i$, $t<1/N$, then $Y_i=(Z_i-t)/(1-Nt)$ satisfy
$\E Y_1^2\le2\E Y_1Y_2$ and $\E(Y_1-Y_2)^2\le2/[N(N+1)]$.
\end{lemma}
\begin{proof}
Conditioning on $n_3,\ldots,n_N$ preserves the $\SU(2)$ symmetry on colors
1 and 2. In each irreducible summand the state is scalar on the representation
factor. The simple weights of spin $r/2$ therefore give $n_1-n_2$ as a
mixture of uniform grids $\{-r,-r+2,\ldots,r\}$ with $0\le r\le n_1+n_2$.
Coupling these grids to one continuous uniform variable and taking a
subsequential limit of the scaled radii and other counts gives \eqref{eq:grid},
including the possibility $R=0$.

Given those data, the uniform radius of $Y_1-Y_2$ is at most $Y_1+Y_2$, since a larger radius allows a
negative coordinate.
Thus $3\E(Y_1-Y_2)^2\le\E(Y_1+Y_2)^2$.
Expansion gives both inequalities by exchangeability and
$N\E Y_1^2+N(N-1)\E Y_1Y_2=1$.
\end{proof}

For fixed mass one can subtract the contribution of small cycles from every
color. When the mass is random, a ratio of two centered color statistics
will cancel it before we use the Dirichlet law.

\begin{proof}[Graph assertions of Theorem~\ref{th:color}]
When $M=\rho>0$, shifting by $t=(1-\rho)/N$ leaves exactly the colored
fractions $Y_i$ of the normalized partition. For $p=\E p_2(X/\rho)$,
coloring gives $\E Y_1^2=(1+(N-1)p)/N^2$ and $\E Y_1Y_2=(1-p)/N^2$.
Substitution into $\E Y_1^2\le 2\E Y_1Y_2$ gives \eqref{eq:masspair}.
On a fixed graph whose positive-rate edges connect all vertices, the prior approaches uniform
at large time by finite irreducibility and symmetry.
A diagonal sequence gives equality at $\rho=1$ by Lemma~\ref{lem:ewens}.

For $N\ge3$ consider $B=Z_1+Z_2-2/N$ and $D=Z_1-Z_2$.
The other colors determine $B$, so on $B>0$, conditional on those colors
and the radius in \eqref{eq:grid}, $D/B$ is uniform on a centered interval,
possibly a point.
Consequently
\[
 \Pr(B>0,\ 0<D/B<1/2)\ge\Pr(B>0,\ 1/2<D/B<1).
\]
Suppose that, given $M>0$, the shape has law $\PD(a)$.
In this conditional law the color shares $Y_i$ of the normalized parts are Dirichlet
with common parameter $\alpha=a/N$ by Lemma~\ref{lem:ewens}.
With $T=Y_1+Y_2$ we have $B=M(T-2/N)$ on $M>0$, while $B=0$ at $M=0$.
Thus on $B>0$ the random mass cancels regardless of its dependence on the shape,
\[
 \frac{D}{B}=\frac{T}{T-2/N}\left(2\frac{Y_1}{T}-1\right).
\]
The Dirichlet density gives $Y_1/T\sim\mathrm{Beta}(\alpha,\alpha)$ independently of $T$.
If $\alpha<1$, at each $T>2/N$ the displayed ratio has strictly increasing density on $(0,1)$,
proportional there to $(1-(1-2/(NT))^2 x^2)^{\alpha-1}$ at $x$.
Since $T>2/N$ has positive probability, integration strictly reverses the preceding inequality.
The uniform-permutation limit above attains $a=N$.
\end{proof}

\subsection{Pressure and support}\label{sec:thermo}
For the homogeneous periodic model let $p_L$ denote the finite-volume
counterpart of $p$ in the introduction and let $\rho=\rho_N$.
Convexity and symmetry give $0\le a_-\le1/N$.
A single-site comparison improves the lower bound to $Na_-\ge e^{-6\beta}$.
Removing a site $x$ and its incident bonds leaves an exponent $H^\circ$
with field $h$. We write $\Pi_x=E_{11}^{(x)}$.
For $H=H_0+hQ_1$, eigenvalue monotonicity gives
$\Tr e^H\le e^{6\beta}(N-1+e^h)\Tr e^{H^\circ}$.
In the product of color one at $x$ with an eigenbasis of $H^\circ$, each incident swap has
nonnegative diagonal since its compression is $\Pi_y$ at the other endpoint $y$.
Scalar Jensen on these vectors gives $\Tr(\Pi_x e^H)\ge e^h\Tr e^{H^\circ}$.
Hence $p'_L(h)\ge e^{h-6\beta}/(N-1+e^h)$. Integration from $h<0$ to zero
followed by $L\to\infty$ gives the claim on taking the left derivative.
To use this slope for boxes as well as for the torus we need its variational
interpretation.

\begin{lemma}[Equilibrium face]\label{lem:face}
For bounded translation-invariant finite-range interactions on fixed finite-dimensional site spaces,
the pressure equals the maximum of mean entropy plus expected exponent per site over
translation-invariant states.
Every periodic Gibbs limit lies in this maximizing face $\cE$.
For a summed local perturbation the right and left derivatives are respectively the maximum and
minimum of its expectation on $\cE$.
In any extreme translation-invariant state, rectangular averages of local observables converge in
mean square to their expectations as all side lengths tend to infinity, with no restriction on their
ratios.
\end{lemma}
\begin{proof}
Diagonal extraction on finite regions gives compactness. By entropy
subadditivity, tiling with fixed cubes identifies the mean entropy with
the infimum of the normalized cube entropies. It is therefore upper
semicontinuous, and the entropy bounds for a binary mixture give affinity
since their difference per site vanishes in the limit.

Restricting a translation-invariant state to a cube and applying the
finite Gibbs principle gives the lower bound with boundary cost $O(L^2)$.
Conversely, along a locally convergent subsequence attaining the upper
limit, tiling bounds the limiting entropy density above by each normalized
cube entropy of the limit. Their infimum gives the reverse bound, proving
existence of the pressure. The same comparison puts every periodic limit
in $\cE$. Comparing maximizers at zero and at small fields gives the
derivative formulas by compactness and upper semicontinuity.

For the mean-square assertion in an extreme translation-invariant state
$\omega$, linearity, shifting and rescaling reduce the problem to a local
$B$ with $0\le B\le I$.
Any subsequential weak limit of $A\mapsto\omega(A\bar B)$ for rectangular averages $\bar B$ is
invariant, positive and dominated by $\omega$, since fixed translation boundary errors and commutators
with fixed local operators vanish in norm.
By extremality it equals $\omega(B)\omega$.

The Hilbert space mean ergodic theorem for the three commuting translations gives strong convergence
of these averages on the state vector to the invariant projection, also for varying side lengths.
The correlations determine this projection on dense local vectors, giving the assertion.
By affinity, every extreme member of $\cE$ is extreme among translation-invariant states, so the
same convergence holds there.
\end{proof}

\begin{lemma}[Mass ceiling and local pairs]\label{lem:ceiling}
Every rank limit on these tori satisfies $M\le\rho$ almost surely, at any fixed $\beta>0$.
For a rectangle $B$ with side lengths $d_j(B)$, let $Z_i(B)$ be its fraction of color $i$.
For each color $i$, uniformly over the zero-field equilibrium face $\cE$,
\[
 \lim_{b\to\infty}\ \sup_{\substack{\omega\in\cE,\ B\text{ rectangular}\\
                                   \min_j d_j(B)\ge b}}
 \omega\big((a_--Z_i(B))_+\big)=0 .
\]
For the rectangles in Section~\ref{sec:input},
\[
 \limsup_{r\to\infty}\limsup_{L\to\infty}
 \E\sum_C\mu_B(C)^2\le \rho^2/(N+1).
\]
\end{lemma}
\begin{proof}
Since $Q_1$ commutes with $H_0$, the finite-volume fraction $Z_{1,L}=n_1/V$ satisfies, for
$b<a_-$ and $h<0$,
\[
 \Pr(Z_{1,L}\le b)\le \exp\{V[p_L(h)-p_L(0)-hb]\}.
\]
For fixed $h<0$ sufficiently near zero the bracket has negative limit,
so $Z_1\ge a_-$ in any limiting global color law. Given $X$, the lower
endpoint of $Z_1$ is $(1-M)/N$, since the first $k$ ranks avoid color
one with positive probability $(1-1/N)^k$ and the remaining ranked mass
tends to zero. It follows that $(1-M)/N\ge a_-$ independently of the
law of the normalized ranks.

For the local assertion we must allow the state to vary with the rectangle.
Given $\omega_n\in\cE$ and rectangles $B_n$ with $b_n=\min_j d_j(B_n)\to\infty$,
we may pass along a subsequence attaining the limsup of the expected shortfall
to a local limit $\omega_n\to\omega\in\cE$. A tiling of $B_n$ by translates
of a fixed cube $C_u$ of side $u$ leaves a fraction $O(u/b_n)$ uncovered.
Convexity on the commuting color indicators and translation invariance give
\[
 \omega_n\big((a_--Z_i(B_n))_+\big)
 \le \omega_n\big((a_--Z_i(C_u))_+\big)+O(u/b_n).
\]
At fixed $u$ the right side tends to $\omega\big((a_--Z_i(C_u))_+\big)$ as
$n\to\infty$. By Lemma~\ref{lem:face} every equilibrium mean of color $i$
is at least $a_-$, since permuting the colors leaves the one-color pressure
unchanged. In a Choquet representation~\cite{phelps} of $\omega$ on the
extreme points of the compact metrizable face, $Z_i(C_u)$ converges in
mean square to its mean in each component as $u\to\infty$. Bounded convergence
of the expected shortfall now proves uniformity.

To pass from color fractions to local pairs we condition on the cycles.
Each cycle contributes its box fraction with opposite signs for colors
one and two, and zero for the other colors. Independence gives
\[
 \E(Z_1(B)-Z_2(B))^2=\frac{2}{N}\E\sum_C\mu_B(C)^2 .
\]
At fixed $r$ only finitely many shapes occur, so we may fix the shape and take a periodic local
limit along a subsequence attaining the inner limsup.
These limits inherit invariance under common color rotations.
As $r\to\infty$, the uniform bound puts every limiting vector of box fractions in $[a_-,1]^N$
even if the periodic local limit varies with $r$.
For $\rho>0$, Lemma~\ref{lem:color} with $t=a_-$ bounds the limiting second moment of the
difference by $2\rho^2/[N(N+1)]$.
If $\rho=0$, all limiting fractions equal $1/N$, which gives the same bound.
\end{proof}

The local estimate can now be compared to the global one before taking the
box width to infinity.

\begin{proof}[Torus assertions of Theorem~\ref{th:color}]
Identity \eqref{eq:pairdiff} and Lemma~\ref{lem:ceiling} give the global
upper bound and force \eqref{eq:whole} along any subsequence attaining it
as a limit. By Theorem~\ref{th:arc} each further rank limit is $X=MP$ with
$P\sim\PD(N)$ independent of $M$. Continuity of $p_2$ gives
\[
 \lim \E p_2(X_L)=\E M^2/(N+1)=\rho^2/(N+1)
\]
along each such rank-convergent subsequence. Since $0\le M\le\rho$
almost surely, this equality forces $M=\rho$, including at $\rho=0$.
Compactness gives convergence along the original sequence whenever the
pair probability tends to the bound. The same moment formula gives the
converse.

For $N=2$ the identity $Q_1=VI/2+\sum_i S_i^3$ separates the scalar
part of the field from the spin field. Color interchange makes the spin
pressure even, whence $a_-=1/2-m$ and $\rho=2m$.
\end{proof}
In Example~\ref{ex:signs} the global pair moment by itself could not distinguish
$1/6$ from $1/7$ for the third moment. Here equality across spatial scales
also controls the arcs by \eqref{eq:fourier}, allowing the reconnection
to determine the higher moments.

\subsection{Mass outside the macroscopic cycles}\label{sec:depletion}
The single-site estimate loses the contribution of low frequencies.
We adapt Roepstorff's strengthened Bogoliubov inequality and spin-wave bound
\cite[eqs.~(1), (7) and (20)]{roep} to a pair of colors in the swap model.
We include a finite-dimensional proof by the log-sum inequality.
The resulting estimate controls the right field slope, which for two colors determines $\rho_2$.
The link to the left slope for higher colors will follow from Proposition~\ref{prop:spectra}.

\begin{lemma}[Low-frequency bound]\label{lem:thermal}
Let $b_+=p'(0+)$, $r=(Nb_+-1)/(N-1)>0$ and $a=(1-r)/N$.
With $\varepsilon(k)=2\sum_{j=1}^3(1-\cos k_j)$,
\begin{equation}\label{eq:bose}
 a\ge r\int_{[-\pi,\pi]^3}
 \frac{1}{\exp\{\beta(1+2a/r)\varepsilon(k)\}-1}\,\frac{dk}{(2\pi)^3}.
\end{equation}
In particular if $r\to1$ as $\beta\to\infty$, then
$\liminf_{\beta\to\infty}\beta^{3/2}a\ge\zeta(3/2)/(4\pi)^{3/2}$.
\end{lemma}
\begin{proof}
To estimate the minority fraction we favor color two with exponent
$H=H_0+hQ_2$, $h>0$, and use brackets for this state. With
$\Pi_i^x=E_{ii}^{(x)}$ let $a_h=\langle\Pi_1^x\rangle$,
$b_h=\langle\Pi_2^x\rangle=p'_L(h)$ and $d=b_h-a_h>0$ by strict convexity.
To see how the different frequencies contribute to $a_h$, we use the
Fourier modes of the flip $F_x=E_{12}^{(x)}$. For each torus frequency
$k$ we write
\[
 A=V^{-1/2}\sum_x e^{ik\cdot x} F_x,\quad
 s_k=\langle AA^*\rangle,\qquad
 D_k=\langle[[H,A],A^*]\rangle .
\]
The commutator of the two flips gives $\langle A^*A\rangle=s_k+d$,
while summation over frequencies gives $V^{-1}\sum_k s_k=a_h$. In an
eigenbasis of $H$ with Gibbs probabilities $p_i$, the arrays
$u_{ij}=p_i|A_{ij}|^2$ and $v_{ij}=p_j|A_{ij}|^2$ thus have totals
$s_k$ and $s_k+d$. Applying the log-sum inequality in both directions
gives
\[
 D_k=\sum_{i,j}(u_{ij}-v_{ij})\log(u_{ij}/v_{ij})
 \ge d\log(1+d/s_k),
\]
omitting common zeros.

To bound $D_k$ from above we separate the field contribution $hd$ from
the exchange terms. Each swap $P=P_{xy}$ commutes with $F_x+F_y$, so
only the difference of the two Fourier coefficients enters. Reflection
interchanging $x,y$ makes the two diagonal coefficients equal, and this
bond contributes $\beta|e^{ik\cdot x}-e^{ik\cdot y}|^2/V$ times
\[
 \langle[[P,F_x],F_x^*]\rangle
 =\langle P\Pi_1^x+\Pi_2^xP-\Pi_1^x\Pi_2^y-\Pi_2^x\Pi_1^y\rangle
 \le a_h+b_h.
\]
Indeed $P\Pi_i^x=\Pi_i^y P\Pi_i^x$, so Cauchy--Schwarz and translation
invariance bound its expectation in modulus by $\langle\Pi_i^x\rangle$.
Summing over bonds gives $D_k\le hd+\beta(a_h+b_h)\varepsilon(k)$.
Solving the log-sum bound for $s_k$ and averaging now gives
\[
 a_h\ge\frac{d}{V}\sum_k
 \frac{1}{\exp\{h+\beta(1+2a_h/d)\varepsilon(k)\}-1}.
\]
At a differentiability point $h>0$ of $p$, convexity gives
$b_h\to p'(h)$ as $L\to\infty$, and $a_h=(1-b_h)/(N-1)$. Since the
limiting difference tends to $r>0$ as $h\downarrow0$, we can pass to
the integral at each sufficiently small such $h$. Letting $h$ decrease
to zero through these points gives \eqref{eq:bose} by Fatou's lemma.
After $k=u/\sqrt\beta$, a second application bounds the scaled liminf below by
\[
 \int_{\mathbb R^3}\sum_{j\ge1} e^{-j|u|^2}\,\frac{du}{(2\pi)^3}
 =\frac{\zeta(3/2)}{(4\pi)^{3/2}} .\qedhere
\]
\end{proof}

\section{Sparse pins and returns for two colors}\label{sec:pins}
For two colors it remains to prove $\liminf_L\E p_2(X_L)\ge4m^2/3$.
We use the finite pin method of~\cite{spont,sphere} to estimate the
probability of a return to a single site and hence the loss of
magnetization. The obstacles left by previously exposed trajectories
could form a large cluster even if each site is rarely blocked. We
therefore estimate the probability of blocking a whole sparse set at
once. Constants $C,c$ may vary, and a subscript $\beta$ permits dependence
on the fixed exchange time.

\subsection{Avoidance and exposure}\label{sec:avoid}
Identifying time $\beta$ with time zero turns each cycle of $\pi$ into a closed
trajectory on the time circle, with one period for each site of the cycle.
We prescribe a finite set $E$ of line points at deterministic time slices,
called pins, and denote by $\Pr_E$ the clock law weighted by $2^{c_E}$,
where $c_E$ counts cycles missing all pins.

\begin{lemma}[Simultaneous avoidance]\label{lem:avoid}
For a set $T$ of $s\ge1$ additional points at a common instant, disjoint from $E$, put $P=E\cup T$.
Under $\Pr_P$ let $\sigma$ be the next-pin permutation of $P$, always using strictly positive travel.
Then
\begin{equation}\label{eq:avoid}
 \Pr_E(\text{all cycles meeting }T\text{ miss }E)
 \le (2r_T)^s,\qquad
 sr_T=\E_P|\sigma(T)\cap T|.
\end{equation}
\end{lemma}
\begin{proof}
Cutting at every pin layer leaves all sites of these layers as distinct variables.
A real polynomial is stable if it has no zero when all variables lie in the open upper half-plane.
The unweighted wiring permutation $\xi$ between layers has real stable polynomial
$\E\prod_i(x_i+y_{\xi(i)})$.
Indeed deterministic wiring is stable, and each independent Bernoulli transposition partially
symmetrizes the output variables, preserving multiaffine stability~\cite[Theorem 4.20]{bbl}.

Poisson layers follow by time subdivision, since the chance of two or more rings in one bin summed
over bins tends to zero at fixed volume.
Independent Bernoulli switches and deterministic transport are also allowed.

We can eliminate an unpinned wire point by setting its two variables equal
to $t$ and extracting the coefficient of $t$. Identification, differentiation
and real specialization preserve stability up to zero.
Along a path the factors $(x+t)(t+y)$ become $x+y$, while closing a loop gives the factor 2.
The result is $\E[2^{c_P}\prod_{i\in P}(x_i+y_{\sigma(i)})]$.
Differentiating in the $x$ variables of $P\setminus T$ and setting all $x$
to zero therefore gives, after normalization, the stable generating polynomial
of $\sigma(T)$.
Negative association~\cite[Theorem 4.9]{bbl} bounds the probability of containing all of $T$ by the
product of the individual inclusion probabilities, at most $r_T^s$.
As $\sigma$ is bijective, $\sigma(T)\supseteq T$ means that no cycle meets both $T$ and $E$.
The comparison $2^{c_P}\le2^{c_E}\le 2^s2^{c_P}$ of unnormalized weights
suffices for \eqref{eq:avoid}, without monotonicity of event probabilities
under adding pins.
\end{proof}

A soft penalty on each visit to the seam can be realized with these same
pins. Each site has an extra stationary line carrying one mandatory pin.
At the seam the line exchanges with its site independently with probability
$q$, and we write $w=1-q$. A successful switch inserts the pinned line into
the cycle.
A real cycle of length $\ell$ therefore has integrated weight $1+w^\ell$ if it misses the other
prescribed pins.
In all sparse estimates, $E$ includes these mandatory pins.
A real contact with the seam is taken just after its switches.

A real trajectory now stops at each successful switch, with time on the
extra line suppressed. Under $\Pr_P$ we expose the complete trajectories
of all cycles avoiding $P$, together with the switch outcomes that touch
them. Their positions are called blocked, and the remaining real positions
holes.

A path from a pin may cross the seam twice before reaching the next pin.
On its second turn it encounters the same wiring, and the exposure rules
out any residual cycle missing $P$. Yet for the distribution of the next
pin alone we may renew the free clocks on every traversal. The determinant
in the proof below accounts for the conditioning that makes this possible.

\begin{lemma}[Stopped kernel]\label{lem:stop}
Given this exposure, run independent rate-one exchanges on available hole pairs and move a hole
oppositely whenever an exposed line jumps through it.
Keep the original laws of unused switches.
Condition this fresh experiment on every residual cycle meeting $P$.

This gives the conditional history law.
If $\Pi$ is the row permutation matrix of fresh wiring between cut layers \emph{before} conditioning,
$K=\E\Pi$ and $Q$ denotes the complement of $P$, then the conditional mean next-pin matrix is
\begin{equation}\label{eq:stop}
 K_{PP}+K_{PQ}(I-K_{QQ})^{-1}K_{QP}.
\end{equation}
\end{lemma}
\begin{proof}
For a proposed set of real starting labels of the exposed lines, two independent
clock families suffice, one for edges meeting a proposed label and one for
the rest. Predictable selection preserves the rates, and the first family
alone determines the proposed paths. The proposal is correct precisely when
these labels close among themselves, their cycles avoid the pins, and every
residual cycle hits a pin. Each realization thus has a unique proposal. Its
weight depends only on the exposed cycles, giving the stated disintegration
with positive conditioning probability almost surely.

The determinant needed for the conditioning is easy to average because
each minor of $\Pi$ has expectation equal to the corresponding minor of
$K$. For a single Bernoulli switch the two possible matrices differ by
rank one, along which every minor is affine. Cauchy--Binet extends this
identity to independent products, and subdivision extends it to continuous
time. Even for several layers, the block cyclic wiring has independent
factors given the exposed paths before the all-hit conditioning. Expanding
in minors now gives $\E\det(I-D\Pi)=\det(I-DK)$ for arbitrary $D$.

With $D=W\oplus I_Q$ the determinant on the left vanishes if there is an
internal cycle. Otherwise elimination along the paths gives
$\det(I-W\Pi_\sigma)$ for the next-pin matrix. Comparing constant terms
identifies $\det(I-K_{QQ})$ with the probability that every residual
cycle hits $P$. Taking the Schur complement and comparing linear terms
in $W$ now gives \eqref{eq:stop} after division by this probability.

Since $K_{QQ}$ is substochastic and $I-K_{QQ}$ is invertible, its
geometric series converges. The term $K_{PQ}K_{QQ}^j K_{QP}$ describes
a fresh walk with $j$ transitions inside $Q$ between leaving and hitting
the pin set. Summing these terms and the direct transition $K_{PP}$
recovers the conditional first moment, with no assertion of independence
between successive arcs.
\end{proof}

For example, the fresh walk from a test slice back to that slice in
one turn, ignoring other real stops, has row kernel $U=wK_0$ with
$K_0$ doubly stochastic. The factor $w$ is the probability of surviving
the single seam crossing. Between crossings, both heat evolution on
hole edges and the forced bijections are doubly stochastic.

We shall also need an unconditional estimate under every $\Pr_P$. The
factorial moment densities of any $j$ distinct physical clock rings are at
most $2^j$ relative to the rate-one product intensities. Indeed, on deleting
the rings in the Poisson integral, each reinsertion splits or joins two
strands and changes the number of avoiding cycles by at most one.

\subsection{Sparse clusters and detours}\label{sec:detours}
On a typical time slice the holes must support two estimates. Local
diffusion requires short paths around small obstructions, while the energy
estimate for later returns needs flows that can bypass entire clusters.
Both follow from control of sparse sets of blocked sites. Distances here
are in the maximum norm, wrapped on the torus. With $\alpha=1/100$ and a
sufficiently large fixed absolute constant $C_s$, we call $T$ sparse if
each ball of radius $h$ contains at most $C_s(1+h)^\alpha$ points of $T$.

\begin{lemma}[Sparse crossings]\label{lem:cross}
If each specified sparse set of blocked sites has probability at most $\gamma^{|T|}$ of being entirely
blocked, with $\gamma$ small, then for clusters joined at distances at most eight,
\begin{equation}\label{eq:tail}
 \Pr(\text{a blocked path from }z\text{ reaches distance }h)
       \le C e^{-c h^\zeta}
\end{equation}
for some $\zeta>0$.
\end{lemma}
\begin{proof}
To extract a sparse set from a crossing, we work on scales $h_j=h_0 A_0^j$
with $h_0$ large fixed, $A_0^\alpha>4$ and $A_0\ge100$.
A crossing at scale $j$ contains two crossings at scale $j-1$, one
from its starting point and one from the first point to reach distance
$h_j/2$. Truncating both at the smaller scale leaves their ranges at
least $h_j/4$ apart. After $j$ subdivisions we have $2^j$ leaves, of
which a ball of radius less than $h_k/8$ can meet at most $2^{k-1}$
for $1\le k\le j$, by the first branch separating them. This gives
sparsity even if each leaf is replaced by up to six sites in a bounded
neighborhood, provided the initial separation is large enough.
The number of choices of all descendant roots is at most
$\prod_{k=1}^j(C h_k^3)^{2^{j-k}}\le C_1^{2^j}$.
A union bound proves \eqref{eq:tail}, with constants uniform for small enough $\gamma$.
This works also for a finite subset lifted from a box of radius $L/5$ and declared vacant outside, by
truncating crossings on the torus or projecting the sparse witnesses.
\end{proof}

\begin{lemma}[Detours]\label{lem:routes}
For each fixed $D<\infty$ there is a finite radius $M(D)\ge D$ with the following property on
$\mathbb Z^3$.
Two available sites $x,y$ at distance at most $D$ can be joined by an available nearest-neighbor
path in the ball of radius $M(D)$ about $x$ if that ball contains at most five blocked sites.

For a finite blocked set on $\mathbb Z^3$ there is a map $r$ into the available sites and a simple
available route joining the images of the ends of each edge.
Under \eqref{eq:tail} both vertex displacement and route radius about a given edge have uniform
moments of all orders.
\end{lemma}
\begin{proof}
A failure of the first assertion for some fixed $D$ would give counterexamples
with radii tending to infinity. After translating $x$ to the origin we could
pass to a subsequence with $y$ fixed and the blocked sets eventually constant
on each finite box. The limiting blocked set would have at most five sites.
From any available site at least one of the six axial rays, disjoint away from that site, is free.
Thus both endpoints reach the connected exterior of a finite box containing the blocked set.
A finite joining path in the limit persists inside the growing balls, a contradiction.

For the second assertion we thicken each cluster $C$ by four and fill the
finite nearest-neighbor components of its complement to obtain a hull.
The radius-four cubes intersect along cluster steps, so the thickening is
connected and the hull stays in its bounding box.
To see why the hulls are nested or disjoint, consider two thickenings.
They are connected and disjoint, so each lies in one complementary
component of the other. If one lies in a finite component, its hull
does too, since the other thickening can reach infinity without meeting
it. Otherwise each finite complementary component connects to its own
thickening while avoiding the other, and the two hulls are disjoint.

A detour will follow the outer vertex boundary of a hull. To prove this
boundary connected in maximum-norm steps of one, we group the cut edges
by adjacency in a unit square. Each class meets every square evenly and
hence meets every finite closed walk evenly, by commuting coordinate
steps and canceling inverses. If there were two classes, joining the
ends of one edge from each class inside and outside the hull would give
a closed walk meeting the first class just once. Thus there is only one
class, and exterior endpoints of adjacent cut edges are within one step.
Each such endpoint is at distance five from $C$ and at least four from
every other cluster. We can therefore interpolate the steps in coordinate
order to obtain available nearest-neighbor routes in the enlarged
bounding box.

Our map sends each maximal hull to one chosen exterior representative
and fixes all remaining sites. We apply it only once. An edge can then
be routed along the incident outer boundaries and the edge itself, with
loops erased. Between distinct maximal hulls the route follows the first
boundary to the opposite endpoint, crosses backwards and then follows the
second boundary. Both endpoints are available by the clearance just proved.

A hull of diameter in $[n,2n)$ covering a given site has a cluster point within $O(n)$ reaching
distance $cn$ for large $n$.
Summing \eqref{eq:tail} over sites and dyadic $n$ gives a uniform
stretched-exponential diameter tail and hence the moment bounds.
\end{proof}

\subsection{Induction on the pin set}\label{sec:pinind}
The two sides of \eqref{eq:avoid} use different pin sets. To bound
blocking under $\Pr_E$ we can estimate returns under $\Pr_{E\cup T}$,
where an induction hypothesis for larger pin sets is already available
to control the obstacles. This is why the induction runs downwards.
\begin{proposition}[Sparse blocking]\label{prop:pins}
Let $A=\lceil C_0\beta\rceil$ for a sufficiently large absolute $C_0$.
For a nonempty sparse test $T$ at a common deterministic slice let
$b_T$ be the largest number of its points within distance $4A$ of any one of them.
For all sufficiently large fixed $\beta$, $L\ge L_*(\beta)$, $L^{-5/2}\le q<1$ and any additional
deterministic real pins,
\begin{equation}\label{eq:pin}
 \Pr_E(T\text{ entirely blocked})\le (C b_T\beta^{-3/2})^{|T|}\le p^{|T|},
 \qquad p=\beta^{-9/10}.
\end{equation}
\end{proposition}
\begin{proof}
If $T$ meets $E$ the event is impossible. Otherwise we work under $\Pr_P$
with $P=E\cup T$ throughout the geometric argument. Initially the real pins
and tests lie on a finite time grid containing the seam, of mesh at most
$p^{12}$. The fully pinned grid starts the induction. In passing from $P$
to $E$ we assume only the weaker bound $p^{|T'|}$ under $\Pr_P$ for all
sparse tests $T'$ at grid times and recover the stronger bound under $\Pr_E$.

The grid estimates extend to a fixed intermediate time by accounting
for rings since the preceding grid point. For six prescribed distinct
sites the probability of simultaneous blocking is at most $Cp^6$, since
any incident ring in this interval costs $O(p^{12})$. For $n$ sparse
sites to be blocked, at least half must have been blocked on the grid
or at least half must have had an incident ring. In the latter case at
least $l=\lceil n/4\rceil$ distinct rings occurred on at most $6n$
edges, so the factorial moment bound gives probability at most
$(12np^{12})^l/l!\le(Cp^{12})^l$. In the former case a union bound
over subsets costs at most $2^np^{n/2}$. The combined bound
$(C\sqrt p)^n$ permits us to use \eqref{eq:tail} at each deterministic time.

\emph{Regular slices.} With each test site $z$ as anchor, we lift the
configuration at a fixed slice in the ball of radius $\lfloor L/5\rfloor$
about $z$ and declare all other sites in $\mathbb Z^3$ available.
The choice $M_0\ge\max\{M(100),40\}$ in Lemma~\ref{lem:routes} accommodates
both the local paths and the six-site cluster test. For $L$ large compared
with $A,M_0$, regularity at $z$ means that both of the following hold.

\begin{itemize}
\item Every ball of radius $M_0$ centered within $10A$ of $z$ contains at most five blocked sites.
\item For every site $x$ in the lift the diameter of any maximal hull containing it, increased by one,
is at most $C(1+\operatorname{dist}(x,z))^\nu$, where $\nu=1/300$.

\end{itemize}
Beyond $3A$ the hull tail gives the second condition except with
probability $Ce^{-cA^{\zeta'}}$ for some $\zeta'>0$. The same tail
bound allows us, at this cost, to restrict to hulls of diameter at
most $A$ whenever they meet the inner ball. Such a hull has at most
five cluster sites by the first condition, since six connected sites fit
within radius 40 and every larger cluster contains six connected sites.
This bounds the inner diameters by an absolute constant. A union bound
therefore gives irregularity probability at most
\begin{equation}\label{eq:bad}
 \Delta=C A^3p^6+C e^{-cA^{\zeta'}}=O(\beta^{-12/5}).
\end{equation}

\emph{Heat and flow estimates.} On a regular slice let $\mathcal D(v)$
denote the sum of squared differences on available nearest-neighbor edges.
We first use the local paths for a Nash inequality and then the full hull
construction for a point source.

\begin{itemize}
\item For nonnegative $v$ supported within $A$ of $z$, $\|v\|_2^{10/3}\le C\mathcal
D(v)\|v\|_1^{4/3}$.
For comparison with the full lattice we extend $v$ at missing sites within
$A+1$ by the value at a nearest available neighbor, and by zero farther away.
By the local paths the extension increases the energy and the one-norm
by at most bounded factors, while the two-norm can only increase.
Splitting the full-lattice Fourier integral at frequency $s\le1$ bounds
the squared two-norm by $Cs^3\|v\|_1^2+Cs^{-2}\mathcal D(v)$.
Optimizing in $s$ gives the claim, with $\|v\|_2\le\|v\|_1$ sufficient
when the energy is large.
\item From each available $y$ within $A$ of $z$ there is a flow of divergence $\one_y$ on the infinite
lifted available graph with magnitude at edge $e$ bounded by $C(1+\mathrm{dist}(e,y))^{-\kappa}$,
$\kappa=2-3\nu=1.99$.
On the full lattice the flow is the mean oriented crossing number of unit
cube faces by a ray from the center of the cube at $y$ in a uniform direction.
Its divergence is the point source and the solid angle of a face is
$O((1+\mathrm{dist}(e,y))^{-2})$.

Routing each edge by the hull map preserves the divergence at the image of
$y$. If $y$ moves, a bounded local path from $y$ to its image corrects the
source, since nearby hulls have bounded size. A route reaching an edge at
distance $l$ from $y$ starts within $C(1+l)^\nu$ of it.
Indeed inside $3A$ hulls are bounded, and outside $3A$ their size is at most
$C(1+\mathrm{dist}(\cdot,y))^\nu$ with $\nu<1$.
There are $O((1+l)^{3\nu})$ possible starts, each with original decay of order $(1+l)^{-2}$, adjusting
the constant for bounded $l$.
The loss of $3\nu$ in the decay exponent accounts for these possible starts.
\end{itemize}
For summation by parts on the torus we taper the flow linearly between
distances $L/12$ and $L/7$ from $z$ before projecting it.
The divergence error has two-norm at most $CL^{1/2-\kappa}$, by $O(L^{-1})$ variation per edge and the
decay in the annulus.

Averaging the sources against a packet that has had time to diffuse saves a
further factor $\beta^{-1/2}$ in the squared flow norm.
At each of the $s=|T|$ anchors let $\lambda_i$ be a subprobability on holes within $A$
of the anchor, zero at irregular anchors, with $\|\lambda_i\|_2\le C\beta^{-3/4}$.
Then
\begin{equation}\label{eq:flow}
 |\langle\textstyle\sum_i\lambda_i,v\rangle|
 \le C(s b_T\beta^{-1/2})^{1/2}\mathcal D(v)^{1/2}
          +Cs L^{1/2-\kappa}\|v\|_2 .
\end{equation}
Indeed, two point flows of decay exponent $a$ with $3/2<a<3$ have absolute
inner product at most $C(1+D)^{3-2a}$ for source distance $D$.
This follows by summing in balls of radius $D/2$ about the sources and
dyadic shells outside, using at most cubic volume growth.

For each source $y$ the flow beyond distance $A$ has squared norm
$O(A^{3-2\kappa})$. Within distance $A$ we can keep the original decay
exponent two. Indeed, every such edge is within $2A$ of the anchor, so
the sublinear route bound places all its preimages within $3A$, where
the hulls have bounded size. The inner parts of two flows thus have
inner product bounded in modulus by $C/(1+D)$. Splitting the sum at
distance $\sqrt\beta$ and using Cauchy--Schwarz gives
\[
 \sum_{y'}\frac{\lambda_i(y')}{1+\mathrm{dist}(y,y')}
 \le C\beta^{1/4}\|\lambda_i\|_2+\beta^{-1/2}\le C'\beta^{-1/2}.
\]
Hence each flow averaged against $\lambda_i$ has squared norm
$O(\beta^{-1/2}+A^{3-2\kappa})=O(\beta^{-1/2})$ by the triangle inequality for the outer parts.
For each anchor, Cauchy--Schwarz controls the contributions from the at most
$b_T$ nearby anchors. For more distant anchors the sources are separated
by at least half the anchor distance, so sparsity and the dyadic shell
bound with $a=\kappa$ give a total of
$O(A^{\alpha+3-2\kappa})=O(\beta^{-1/2})$ per anchor. Pairing the resulting
flow with the gradient of $v$ and adding the divergence errors gives
\eqref{eq:flow}.

\emph{Returns.} A direct heat estimate controls the first traversal. Later
returns involve the hitting probability itself, and replacing it by one
would lose the required power of $\beta$. We retain the negative energy
in the return identity to absorb the two cross terms.

Conditional on the exposure, \eqref{eq:stop} allows us to ignore the other
real stops for an upper bound on returns to $T$ before the mandatory
extra-line stops. With $\eta=\one_T$ and $U=wK_0$ on the test slice,
the hitting probability $F$ is one on $T$ and solves $F=UF$ off $T$.
Subtracting the initial hit leaves $g=F-\eta$ with $0\le g\le1$ and
$\mathcal D_U(g)=\langle g,(I-U)g\rangle\ge q\|g\|_2^2$ by double
stochasticity of $K_0$. The functions $g$ and $F-UF$ have disjoint
supports, so expanding $\langle g,F-UF\rangle=0$ gives
\begin{equation}\label{eq:return}
 \langle\eta,UF\rangle
 =\langle\eta,U\eta\rangle+\langle(U+U^*)\eta,g\rangle-\mathcal D_U(g).
\end{equation}
The expectation of the left side bounds $sr_T$ from above.

For the direct term we kill the walk on leaving its starting $A$-ball.
An exit requires $A$ ordered steps using physical rings for forced transport
or independent fresh clocks. Since one traversal uses each time only once,
the factorial bounds along the paths give expected lost mass at most
$(C\beta)^A/A!\le Ce^{-c\beta}$ in either direction.

By \eqref{eq:bad} and Markov's inequality, except on an event of
probability at most $100\Delta$, at most $1/100$ of the turn is irregular.
On regular intervals the Nash inequality gives $H'\le-cH^{5/3}$ for the
squared two-norm $H$ of a killed unit packet. Neither the other intervals
nor the forced transports increase this norm. Integrating on each half,
with the adjoint on the second half, gives two packets of norm at most
$C\beta^{-3/4}$ at the midpoint. Their inner product bounds the killed
entry by $C\beta^{-3/2}$ on the good event. Both halves use the same ball
centered at the starting anchor, so only its regularity is needed.
At most $b_T$ targets remain in the killing ball. The expected direct term is thus at most
$Cs(e^{-c\beta}+\Delta+b_T\beta^{-3/2})$.

For either cross term we propagate the test packets in the corresponding
direction to elapsed time $v\in[\beta/3,2\beta/3]$. Propagating $g$ back
from the end by the adjoint suffix gives $Y(v)$. Since $\|Y\|_\infty\le1$,
we lose at most $Cs(e^{-c\beta}+\Delta)$ in expectation by discarding
escaped mass, packets at irregular anchors on this slice and those whose
anchors are irregular for more than $\beta/100$ of the turn.
The remaining killed packets satisfy $\|\lambda_i\|_2\le C\beta^{-3/4}$ by the heat
estimate over at least $\beta/3-\beta/100$ regular time.
Averaging \eqref{eq:flow} over $v$ brings in the energy along the suffix.
The full squared norm loss is at least twice the integrated heat energy,
while $\|g\|^2-\|Ug\|^2\le2\mathcal D_U(g)$, also with $U^*$ in place
of $U$. Thus $\int \mathcal D(Y(v))\,dv\le\mathcal D_U(g)$.
Together with $\|Y(v)\|_2\le\|g\|_2\le(\mathcal D_U(g)/q)^{1/2}$,
Cauchy--Schwarz in $v$ bounds the two remaining pairings by
\[
 C\left(\sqrt{s b_T\beta^{-3/2}}
       +s L^{1/2-\kappa}/\sqrt q\right)\mathcal D_U(g)^{1/2}.
\]
Absorbing this into the negative term in \eqref{eq:return} and dividing
by $s$ gives, since $s\le C L^\alpha$,
\[
 r_T\le C\big(e^{-c\beta}+\Delta+
 b_T\beta^{-3/2}+L^{\alpha+1-2\kappa+5/2}\big).
\]
The last exponent is $-.47$, so for $L_*(\beta)$ sufficiently large that
term is at most $\beta^{-3/2}$.
Since $1\le b_T\le C A^\alpha$ and $\Delta=O(\beta^{-12/5})$, \eqref{eq:avoid} proves
both bounds for all sufficiently large $\beta$, closing the induction.
Any finite prescribed times can be added to the grid, proving \eqref{eq:pin}.
\end{proof}

\section{Comparing spin averages across scales}\label{sec:spin}
The pin estimate has a direct spin interpretation. Let $X,Y,Z$ be the three
half-Pauli matrices, with $Y$ purely imaginary in the $Z$ basis. We denote
the Gibbs state with field $h=-\log w>0$ in one direction by
$\langle\cdot\rangle_h$. After factoring out $e^{hV/2}$, the two colors
on a cycle of length $\ell$ have weights $1$ and $w^\ell$. These are
exactly the diagonal measurement weights in the model of
Section~\ref{sec:pins} with only the mandatory extra pins. Conditional on
the clock word the cycle is a hole cycle with probability
$(1-w^\ell)/(1+w^\ell)$ and then has the favored color. Exposed cycles
have independent fair colors.

\begin{lemma}[Singleton bound]\label{lem:positive}
For sufficiently large $\beta$, $2m\ge1-C\beta^{-3/2}>0$.
\end{lemma}
\begin{proof}
The smallest switch probability allowed by Proposition~\ref{prop:pins} is
$q_L=L^{-5/2}$. For $h_L=-\log(1-q_L)$ and
$p_L^{\rm sp}(h)=V^{-1}\log\Tr\exp(H_0+h\sum_iY_i)$, the derivative counts
the holes $\mathcal H$ at the seam, since the conditional spin mean along
the field is $+1/2$ there and zero elsewhere.
Proposition~\ref{prop:pins} with $b_T=1$ gives
$(p_L^{\rm sp})'(h_L)=\E_{h_L}|\mathcal H|/(2V)\ge(1-C\beta^{-3/2})/2$.
For fixed $h>0$ and large $L$, evenness and convexity give
$p_L^{\rm sp}(h)-p_L^{\rm sp}(0)\ge(h-h_L)(1-C\beta^{-3/2})/2$.
After division by $h$, the limits $L\to\infty$ and then $h\downarrow0$
give the asserted bound by rotation of the axis in \eqref{eq:two}.
\end{proof}

\subsection{Two uses of nonvanishing}\label{sec:disk}
The singleton estimate leaves open how much a spin average can change
from one cell to another. We shall use nonvanishing of traces first to
bound longitudinal fluctuations and then to continue a transverse estimate
through a complex strip. Both applications rely on the same disk contraction.
\begin{lemma}[Cyclic contraction]\label{lem:disk}
Suppose each exchange layer in a cyclic product is immediately preceded by a tensor product of
single-site matrices sending $(1,x)^t$, $|x|\le1$, to a nonzero multiple of $(1,\phi(x))^t$,
$|\phi(x)|<1$, in a common qubit basis.
Then the trace is nonzero.
\end{lemma}
\begin{proof}
As in~\cite{sphere}, the symbol of an exchange layer between input vectors $(1,x_i)^t$ and output
covectors $(1,y_i)$ is proportional to $\E\prod_i(1+x_i y_{\xi(i)})$.
Substituting $i(1+x)/(1-x)$ and $i(1-y)/(1+y)$ in the stable symbol of
Lemma~\ref{lem:avoid} gives nonvanishing on the open unit polydisk.
On the original closed input disks, compactness bounds the transformed
inputs by $|x_i|\le r<1$. For $r<u<1$ and $|y_j|\le1$ the simultaneous replacement
$(x_i,y_j)\mapsto(x_i/u,u y_j)$ puts both sets of variables in the open unit disks and preserves
each factor since $1+(x_i/u)(u y_{\xi(i)})=1+x_i y_{\xi(i)}$.
Thus the composed symbols, including their nonzero single-site factors, are nonzero even when
$|y_j|=1$. By compactness we can enlarge the original input disks to radius $1+\epsilon$ while
keeping the output disks at radius 1.
Each trace pairing contracts $A+Bx+Cy+Dxy$ to $A+D$. With the other
variables fixed, the substitution $x=s z,y=t z$ at radii inside the disks
with $st>1$ gives a polynomial with nonzero constant term. If $D\ne0$, the
product of its roots gives $|D|st\le |A|$. Thus $A+D$ stays nonzero and
we can contract the pairs successively.
\end{proof}

In the $Y$ eigenbasis the field $e^{zY}$ contracts the disk for $\Re z>0$.
Real determinant-one matrices in the $Z$ basis preserve the disk projectively, since the other
coordinate is $\xi=i(1-x)/(1+x)$ in the upper half-plane.
Consequently
$e^{hY/2} e^{hz f Z}e^{hY/2}$ is a strict contraction in the above sense for real $|f|\le1$, $0<h\le1$ and
$|\Im z|<1/4$.
After the first half-field, $|x|\le e^{-h/2}$, so $\sin(\arg\xi)\ge\tanh(h/2)>h/4$.
The middle factor changes the argument by at most $h|\Im z|$ and the last factor contracts again.

\subsection{The transverse resolvent}\label{sec:transverse}
We test differences of spin averages by real coefficients $|f_i|\le1$
summing to zero on each cell of a rectangular partition with sides in
$[R/2,4R]$, $R\le L$. At fixed $\beta$ and sufficiently large $R$ we use
$q=R^{-5/2}$. This choice makes $qR^2$ small enough for a Poincar\'e estimate
within a cell, while $qR^3\to\infty$ makes the fluctuation of its total
hole weight negligible on the volume scale.

For the hole set $\mathcal H$ at the cut, let $K$ be the row kernel of one
fresh turn with switches omitted. The resolvent and its local energies are
\[
 G=(I-wK)^{-1},\quad u=qG f_{\mathcal H},\quad
 e_i=\sum_j K_{ij}(u_i-u_j)^2 .
\]
Here $|u|\le1$ coordinatewise and $\sum e_i=2\langle u,(I-K)u\rangle\le CqV$ by double stochasticity
and the resolvent equation.

\begin{lemma}[Transverse square and longitudinal fluctuation]\label{lem:resolvent}
For a transverse axis take $D_f=\sum f_i Z_i$ in field direction $Y$. Then
\begin{equation}\label{eq:transverse}
 \langle D_f^2\rangle_h=\tfrac14\sum f_i^2+
 \tfrac12\E_h\sum_{i\ne j\in\mathcal H} f_i f_j G_{ij}.
\end{equation}
For any cell $B$,
\begin{equation}\label{eq:fluct}
 \E_h\left|\sum_{i\in\mathcal H\cap B} f_i\right|
       \le C\sqrt{|B|/q}.
\end{equation}
\end{lemma}
\begin{proof}
Given the exposed trajectories, let $\Pi$ be the fresh hole permutation
before imposing the all-hit condition. On each fresh cycle at least one
switch must succeed, so integrating over the switches gives conditioning
weight $\prod_C(1-w^{|C|})=\det(I-w\Pi)$. This cancels the denominator
of $(I-w\Pi)^{-1}$. Averaging the adjugate and determinant separately
by the minor identity in Section~\ref{sec:avoid} therefore gives $G$
as the conditional mean of the inverse.

Given the original word, the inverse entry between distinct positions
at directed distance $t$ on a cycle of length $\ell$ is
$w^t/(1-w^\ell)$. Multiplying by the probability that this is a hole
cycle leaves $w^t/(1+w^\ell)$.
This contribution and the opposite orientation give exactly the two color
traces of a pair of spin flips, with factor $1/4$ each. Flips on different
cycles give zero, while the site squares are $I/4$.

The longitudinal test $T=\sum_{i\in B} f_iY_i$ controls the sum in \eqref{eq:fluct}.
The transform $\langle e^{zT}\rangle_h$ is zero-free for $|z|<h$ by the positive real parts of the
single-site fields in Section~\ref{sec:disk}.
Its analytic logarithm vanishes at zero and has real part at most $h|B|/2$ on that disk.
Borel--Carath\'eodory and Cauchy's inequality bound the variance by
$C|B|/h$. The mean vanishes by translation invariance, and the conditional
mean given the exposed lines is half the sum in \eqref{eq:fluct}. Jensen's
inequality now gives the claim since $h\ge q$.
\end{proof}

\subsection{Approximation by a cell constant}\label{sec:cell}
The estimate $\sum e_i\le CqV$ would already make $u$ nearly constant on
each cell if the energy were taken over all lattice edges. It is instead
the energy of a one-turn kernel on holes. The next argument constructs the
missing lattice comparison and controls the holes in small components
separately.
\begin{proposition}[Cell cancellation]\label{prop:cell}
For $q=R^{-5/2}$, $h=-\log(1-q)$ and the cellwise mean-zero tests of Section~\ref{sec:transverse}, at
large fixed $\beta$ and sufficiently large $R\le L$,
\begin{equation}\label{eq:cell}
 (q/V)\langle D_f^2\rangle_h\le C_\beta R^{-1/40}.
\end{equation}
\end{proposition}
\begin{proof}
\emph{The contact graph.} Following the hole trajectories with only the
forced transports and no fresh jumps gives a bijection $\phi$ of the cut
holes. The graph $\Gamma$ has edges from $i$ to $\phi(i)$ and also between
cut starts whose lines are nearest neighbors for a positive interval.
Each endpoint edge costs
$(u_i-u_{\phi(i)})^2\le C_\beta e_i$
by requiring no fresh jump. A contact of duration at least $\delta\le1$ at fixed positions costs
$(u_i-u_j)^2\le C_\beta(e_i+e_j)/\delta$.
Indeed, the event of exactly one fresh jump from line $i$ to line $j$ in
the interval and no other fresh jump on the trajectory allows comparison
through $\phi(j)$, since jump rates are bounded by six. Actual hole
exchanges switch between contacting lines, so each hole cycle stays
within one component. Each component therefore contains at least one
successful switch. Conditional on the word and the diagonal coloring,
expanding $1=w+q$ on each favored site shows that switches occur
independently with probability $q$ there and are absent elsewhere.
It follows that $\E_h\#\mathrm{components}(\Gamma)\le qV$.

To compare contacts with lattice paths we divide each coordinate circle
into nearly equal intervals of lengths between $d$ and $2d$, where
$d=\lceil C_2\beta\rceil$ for a sufficiently large absolute constant.
A box of this grid is bad if any of the following occurs.

\begin{itemize}
\item Within distance $10d$ of the box at the cut some radius-$M_0$ ball contains six blocked sites.
\item From within that neighborhood a chronological or reverse chronological nearest-neighbor path of
$\lfloor d/20\rfloor$ distinct physical rings occurs during one period.
\item Among rings incident to sites within $15d$ there is one within
$\delta$ of the seam or a pair less than $\delta$ apart. We call this
event a time flag.
\end{itemize}
For any collection of separated leaves in the tree proof of \eqref{eq:tail}, at $m$ prescribed leaves
of the first type the bound is $(C d^3 p^6)^m$ by \eqref{eq:pin}.
The six sites may be selected in at most $C d^3$ ways per leaf, with $M_0$ fixed.
Their union is sparse by the ball count in Section~\ref{sec:detours}, increasing $C_s$ once before
choosing $\beta$ and taking the leaf separation sufficiently large in coarse units.
At $m$ prescribed leaves of the other types the joint bound is
$(C d^3(C\beta)^{\lfloor d/20\rfloor}/\lfloor d/20\rfloor!+C_\beta\delta)^m$.
Indeed their neighborhoods are disjoint, so the factorial estimates for the distinct witnessing rings
integrate as a product.
At least half the leaves are of the first type or at least half of the
other types. Summing over the choice of this subset gives \eqref{eq:tail}
on the coarse grid since $d^3p^6=O(\beta^{-12/5})$, first taking $\beta$
large and then $\delta$ sufficiently small at fixed $\beta$.

Each good box has a representative cut hole. Holes in the same or adjacent
good boxes reach these representatives by $C_\beta$ contacts of duration
at least $\delta$. Indeed, on coordinate paths in the union we can replace
blocked sites by available neighbors and join consecutive replacements by
the bounded paths of Section~\ref{sec:pinind}. The absence of a time flag
prevents motion in the first $\delta$ units. This also joins representatives
along paths of good boxes.

Any realization of a $\Gamma$ edge visiting a good box stays within $d/2$ of the visit.
It uses at most two forced line segments (one possibly reversed) and a unit step.
A longer excursion would force a forbidden ordered subpath of $\lfloor d/20\rfloor$ steps from the
specified neighborhood in one time direction.

\emph{Extension across bad boxes.} For $n=\lceil R^{1/200}\rceil$ and
$\delta=R^{-1/8}$ we may assume $10^6dn<R$. We lift each partition cell
separately, padding it by $1000n$ coarse boxes, and apply
Lemma~\ref{lem:routes} to bad boxes in this window alone. The probability
that some cluster has diameter greater than $2n$ is at most
$C_\beta R^3\exp(-c n^\zeta)$ per cell. Indeed, truncation at the first
excursion to distance $n$ makes projection injective and preserves the
witness distances.

On the remaining, usable cells, $U(x)$ is the value of $u$ at the representative
of the image of the box of $x$ under a single application of the hull map.
These images are good and lie inside the padded window.

For neighboring sites in that cell the difference squared of $U$ is bounded by
\begin{equation}\label{eq:path}
 C_\beta n^6\delta^{-1}\sum_{i:\,\mathrm{dist}(i,x)\le C_\beta n}e_i .
\end{equation}
The route between the two image boxes uses $O(n^3)$ good boxes and lies within $O(n)$ coarse units.
Lifting this route by the local paths and telescoping with Cauchy--Schwarz
gives the factor $n^6$, allowing even $O_\beta(n^3)$ uses of a site.
To bound $(u_x-U(x))^2$ at a cut hole by the same expression we exclude
sites within $100n$ boxes of a time flag and holes in components of $\Gamma$
of size at most $C_\beta n^3$ for a sufficiently large constant.

Outside hulls the local path suffices. Inside a maximal hull we follow a
simple $\Gamma$ path to the first cut start outside its projection.
Its length is at most the number of sites above the hull, $O_\beta(n^3)$, unless the small-component
exception applies.
An edge leaving the hull crosses a good exterior box of clearance at least four.
Both ends lie within one coarse step by the excursion bound, precluding winding to another lift.
For an edge with both ends inside, its realization either stays in the lifted hull or visits
a good exterior box on first exit. In the second case the same excursion bound confines
the entire realization to within $d/2$ of that visit, even if it returns to the hull.

Any contact without a fixed-position interval of length at least $\delta$
would give a nearby time flag. From the exit, a path of good boxes leads
to the exterior representative and the outer boundary leads on to the
representative defining $U(x)$. Thus \eqref{eq:path} holds for this
comparison as well.

For $c_B$ equal to the average of $U$ on a usable cell and zero otherwise,
the rectangular Poincar\'e inequality costs $CR^2$ by one-dimensional
telescoping in each coordinate.
In summing \eqref{eq:path} over the partition, each $e_i$ appears for
at most $C_\beta n^3$ sites. The cost per site of a nearby time flag is
at most $C_\beta n^3\delta$, while the component count bounds the expected
number of sites in small components by $C_\beta n^3 qV$. Combining these
estimates gives
\[
 \frac1V\E_h\sum_B\sum_{i\in B\cap\mathcal H}(u_i-c_B)^2
 \le C_\beta\left(R^2n^9q/\delta+n^3\delta+n^3 q+
                        R^3 e^{-c n^\zeta}\right).
\]
The first two powers of $R$ are $-0.33$ and $-0.11$. Combining Cauchy--Schwarz with \eqref{eq:fluct} bounds
$V^{-1}\E_h|\langle f_{\mathcal H},u\rangle|$
by the square root of this estimate plus $C(qR^3)^{-1/2}$.
In \eqref{eq:transverse} the diagonal terms added to the resolvent are nonnegative.
Thus $(q/V)\langle D_f^2\rangle_h\le q/4+(2V)^{-1}\E_h|\langle f_{\mathcal H},u\rangle|$, giving
\eqref{eq:cell}.
\end{proof}

\subsection{Returning to zero field}\label{sec:strip}
We have a small second derivative at the origin in a positive field.
To return to zero field we need control of the logarithm out to distances
of order $\log R$. A positive convolution formula propagates the derivative
bound with only an exponential loss in distance.
\begin{lemma}[Strip comparison]\label{lem:strip}
For the same test in any common spin direction, with $c_0>0$ sufficiently small,
\begin{equation}\label{eq:strip}
 \log\langle e^{hxD_f}\rangle_0\le C_\beta hV
 \quad (|x|\le c_0\log R),\qquad
 \Pr_0\{|D_f|>C'_\beta V/\log R\}\le 2\exp(-hV).
\end{equation}
\end{lemma}
\begin{proof}
Under the hypotheses of \eqref{eq:cell} we consider the normalized logarithm
$F(z)=(hV)^{-1}\log\langle e^{hzD_f}\rangle_h$, $F(0)=0$.
Since the total field commutes with $H_0$, cyclicity of the trace lets
us split it around the insertion and use the strip of Section~\ref{sec:disk}.
The transform is that of a real spectral measurement and is even by
rotation about the field axis. Consequently $0\le F(x)\le |x|/2$ and
$\Re F(x+iy)\le F(x)$, while \eqref{eq:cell} gives
$F''(0)\le C_\beta R^{-1/40}$.

To propagate this last bound, we express the curvature as an average
of the nonnegative difference $g(x)=F(x)-\Re F(x+ia)$ at a fixed height
$0<a<1/4$. More precisely,
\[
 F''=(2/a^2)\,k*k*g,\qquad
 k(x)=\frac{\pi}{2a}\operatorname{sech}^2(\pi x/a).
\]
Indeed $u(x,y)=\Re F(x+iy)$ and its first two derivatives grow at most
linearly on closed inner strips. On a rectangle centered horizontally
at $x_0$, Harnack's inequality and interior derivative estimates apply
to the positive harmonic function $C(1+|x_0|)-u$ on a slightly larger
rectangle. The harmonic equation and $u_y(x,0)=0$ then give
$\widehat u(\xi,y)=\cosh(y\xi)\widehat F(\xi)$ locally in frequency.

Beta integration yields the multiplier needed to recover $F''$ from $g$,
\[
 \widehat k(\xi)=\frac{a\xi/2}{\sinh(a\xi/2)},\qquad
 \frac{2}{a^2}\widehat k(\xi)^2\big(\cosh(a\xi)-1\big)=\xi^2 .
\]
Both sides of the convolution identity are tempered, so agreement on
compact frequency sets suffices. Since $g\ge0$ and
$|(\log k)'|\le 2\pi/a$, translating one copy of $k$ by $x$ costs at
most a factor $e^{2\pi|x|/a}$. Thus $0\le F''(x)\le e^{2\pi|x|/a}F''(0)$,
and integrating twice gives $F(x)\le C_\beta$ on $|x|\le c_0\log R$
for sufficiently small $c_0$.

The two normalized density matrices satisfy $\gamma_0\le e^{hV}\gamma_h$ by commutation and the norm
bound $V/2$.
Taking the trace against $e^{hxD_f}\ge0$ and rotating axes gives the first bound.
Exponential Markov at $x=\pm c_0\log R$ gives the second when
$c_0 C_\beta^\prime\ge C_\beta+1$.
\end{proof}

\begin{proposition}[Zero-field comparison]\label{prop:compare}
At large fixed $\beta$ and then large fixed $r$, for all sufficiently large $L$ the torus admits a
rectangular partition $\mathcal P$ with sides in $[r/2,4r^{10/9}]$ such that separately for each axis
\begin{equation}\label{eq:compare}
 \frac1V\sum_{C\in\mathcal P}|C|\left\langle
      \left(|C|^{-1}\sum_{i\in C}S_i^a\right)^2\right\rangle_0
 \le \left\langle (V^{-1}\sum_i S_i^a)^2\right\rangle_0
       + C_\beta/\log r +o_L(1).
\end{equation}
\end{proposition}
\begin{proof}
The refinement must be fine enough to reach fixed widths, with few enough
children that a union bound still fits the tail in \eqref{eq:strip}.
Starting at $R_0=L$, we refine at scales $R_{j+1}=R_j^{9/10}$ until the
next scale would fall below $r$. Nearly equal integer subdivisions of
each parent coordinate interval give sides between half and four times
the new scale. For a simultaneous measurement of one spin axis let $D(C)$
be the average in a cell. At the step from $R=R_j$ to $R^{9/10}$ consider
\[
 T_j=V^{-1}\sum_{B\ \mathrm{parent}}\sum_{C\subset B\ \mathrm{child}}
                      |C|\,|D(C)-D(B)|.
\]
For each choice of signs $\sigma_C$, the function equal on each child to
half the difference of its sign and the site-weighted parent mean sign
has zero sum in each parent. Maximizing $D_f$ over these choices gives $VT_j/2$.
The number of tests is at most $\exp(CV R^{-27/10})$, so \eqref{eq:strip} bounds
$\Pr(T_j>2C'_\beta/\log R)$ by $2\exp(-cV R^{-5/2})$ for large $r$.
The weighted square increments are no larger than $T_j$ and telescope to the increase in the weighted
mean square.

The sum of $1/\log R_j$ is at most $C/\log r$, while $VR_j^{-5/2}\ge L^{1/2}$ and there are
$O(\log\log L)$ scales.
Taking expectations therefore gives \eqref{eq:compare} with the final scale
in $[r,r^{10/9}]$. The construction uses the same partition for each axis,
and the measurements are made separately.
\end{proof}

\section{The qubit radius}\label{sec:radius}
By rotation and Lemma~\ref{lem:face}, every state in $\cE$ has spin vector $\omega((X_0,Y_0,Z_0))$ of
length at most $m$, with $\omega(Y_0)=m$ attained by an extreme member.
To use \eqref{eq:compare} we need the same length in \emph{every} extreme member.
Following~\cite[Sections 6--8]{sphere}, we test radii $y$ by $xy-y^2$.
A large positive $x$ favors the largest radius, but decreasing $x$ can
make a smaller one preferable. We will see that these two preferences
would force incompatible contacts with a single harmonic minorant.
The construction uses several copies with a common random perturbation,
so we first identify the cross terms that disappear at equilibrium.

\begin{lemma}[Zero-sum insertions]\label{lem:replica}
For any fixed number of uncoupled copies of $H_0$, any translation-invariant equilibrium state of the combined model has
equilibrium marginals by entropy subadditivity.
In it, every product of two zero-sum local spin combinations on distinct copies has zero expectation.
\end{lemma}
\begin{proof}
Entropy subadditivity bounds the variational functional by the sum of its
marginal values. Since products of maximizers attain that sum, every marginal
of a maximizer is itself an equilibrium state.

For $O=(\sum v_i S_i^a)^{[1]}(\sum b_j S_j^d)^{[2]}$ with both sums of
coefficients zero, consider a tiling by $R$-cubes, $R\mid L$. Let $O'$
be the sum of translates whose bounding boxes fit inside single cells,
divided by a constant depending only on the coefficient one-norms.
Conditional on the second-copy axis measurements in the product periodic
Gibbs state $\gamma$, the remaining first-copy test has zero cell sums
and coefficients bounded by one after this division. Thus \eqref{eq:strip} gives
$\log\Tr(\gamma e^{\pm c_0 h\log(R) O'})\le C_\beta hV$.

For the restriction $\nu$ of a combined equilibrium state to the $L$-cube, expanding relative entropy
gives $D(\nu\Vert\gamma)=o(V)$ by Lemma~\ref{lem:face} and the boundary estimate.
For self-adjoint $A$, the Gibbs inequality and Golden--Thompson give
$\Tr(\nu A)\le D(\nu\Vert\gamma)+\log\Tr(\gamma e^A)$.
Applying this to both signs and dividing by $c_0 hV\log R$ leaves an
$O_\beta(1/\log R)$ bound after $L\to\infty$ at fixed $R$. The retained
fraction tends to one as $R\to\infty$, so $\omega(O)=0$ even in nonproduct states.
\end{proof}

\subsection{A negative square}\label{sec:pulse}
To realize the penalty $-y^2$ we use the square of a longitudinal average
on a cube of side $B$. The two transverse squares needed for the factorization
can be taken on a much larger cube of side $W$, so that their contribution
in a state directed along $Y$ can be made small after $B$ is fixed.
For integers $B\ge2$, $W\ge2B$, with bars denoting cube averages, let
\[
 A=-(\bar Y_B)^2-D_B\big((\bar X_W)^2+(\bar Z_W)^2\big),
 \qquad s(x)=\max_{\omega\in\cE}\{\omega(A)+x\omega(Y_0)\}.
\]

The cubes are anchored at the origin, and $A_L$ is the sum of translates.
The constant $D_B$ will be independent of $W$.
A half-turn about the $X$ axis fixes $A$ and reverses $Y$, so $s$ is even.
It is $1/2$-Lipschitz by the spin norm.

\begin{proposition}[Two contacts]\label{prop:contact}
For a choice of $D_B$ independent of $W$ and any $x_1,x_2>0$ there is a harmonic $v$ on $\Re z>0$ with
\begin{equation}\label{eq:contact}
 v(z)\le s(\Re z),\qquad v(x_i)=s(x_i)\quad(i=1,2).
\end{equation}
\end{proposition}
\begin{proof}
\emph{Factorization.} The generators of the random perturbation must have
zero coefficient sum for Lemma~\ref{lem:replica} to apply. On a $B$-cube
let $L_B$ be the internal nearest-neighbor graph Laplacian and $J_B$ the
complete graph Laplacian. Connectivity allows $c_B$ large enough that
$Q=c_B L_B-B^{-6}J_B\ge0$. On a $W$-cube we use
\[
 Q'=D_B W^{-6}J_W-
 \frac{c_B}{(W-B+1)^3}\sum_{B'\subset W}L_{B'},
\]
summing over all $B$-subcubes, extending by zero.
On the orthogonal complement of constants the first term is $D_B/W^3$ times the identity, and the
second has norm at most $96c_B B^3/W^3$ by the degree bound.
Thus $D_B=1+96c_B B^3$ suffices. Both matrices annihilate constants, so
each factors as a sum of real $vv^t$ with $\sum v_i=0$.

For $L>2W$ the generators $G_\alpha$ are $i\sum v_jY_j$ for $Q$ and
$\sum v_j X_j,\sum v_j Z_j$ for $Q'$, over all translates. To compensate
for the internal graph Laplacians we add the static term
$T=-2c_B(B-1)B^2\sum_{\langle i,j\rangle}(X_iX_j+Y_iY_j+Z_iZ_j)$.
Then
\begin{equation}\label{eq:square}
 T+\sum_\alpha G_\alpha^2=A_L+C_{B,W}VI .
\end{equation}
For the ordered off-diagonal $Y$ coefficients, the static negative edge term cancels the bond
contribution in $-Q$, leaving $-B^{-6}$ per small cube.
In the other axes the compensating term in $Q'$ cancels the static term, because each small cube
belongs to $(W-B+1)^3$ large ones.
The diagonal discrepancy is scalar since each site square is $I/4$.
As $P_{ij}=2\mathbf S_i\cdot\mathbf S_j+I/2$, $H_0+tT$ is still a positive-rate exchange exponent up
to a scalar for all small $t>0$ at fixed $B$.

To generate the squares while retaining nonvanishing for each realization,
we introduce independent centered real Gaussians $\lambda_{l\alpha}$ of
variance $2t/k$. With $Y_{\rm tot}=\sum_iY_i$ and a fixed product order, let
\[
 F_k(z)=\frac{e^{-tC_{B,W}V}}{\Tr e^{H_0}}
 \Tr\prod_{l=1}^k\left[
 e^{(H_0+tT)/k}\left(\prod_\alpha e^{\lambda_{l\alpha}G_\alpha}\right)
                           e^{tzY_{\rm tot}/k}\right].
\]
Each pulse is sitewise real of determinant one in the $Z$ basis, even
for a generator involving $iY$. Hence Section~\ref{sec:disk} gives a
zero-free half-plane $\Re z>0$ for every sample. Since the field matrix
is imaginary, conjugation also gives $\overline{F_k(z)}=F_k(-\bar z)$.

When $j$ copies share the same Gaussians, averaging one pulse gives
$\exp((t/k)(\sum_l G_\alpha^{[l]})^2)$, with $l$ now indexing copies.
The cross terms in this square are the only interactions between copies
in the following product limit at fixed $L,t$ as $k\to\infty$,
\begin{equation}\label{eq:replica}
 \E\prod_{l=1}^j F_k(z_l)\longrightarrow
 \frac{\Tr\exp\{\sum_l(H_0^{[l]}+tA_L^{[l]}
       +tz_lY_{\rm tot}^{[l]})+2t\sum_{\alpha,l<l'}G_\alpha^{[l]}G_\alpha^{[l']}\}}
      {(\Tr e^{H_0})^j}.
\end{equation}
The convergence is uniform on compact sets by expansion of each averaged
matrix step to order $1/k$ with $O(k^{-2})$ remainder. All cross terms are
self-adjoint, including those from $G=iD$ with $D$ a sum of $Y$ spins,
which enter as $-D^{[l]}D^{[l']}$.

For real arguments, the logarithm of the right side divided by $tV$
tends to $\sum_l s(z_l)$ as $L\to\infty$ and then $t\downarrow0$.
Indeed, in the variational derivative of Section~\ref{sec:thermo},
Lemma~\ref{lem:replica} removes every cross term and bounds each marginal
contribution by $s(z_l)$. The product of maximizing states attains the
sum, since entropy additivity makes it an equilibrium state. A uniform
Lipschitz bound gives locally uniform convergence on real arguments.
For complex arguments the modulus is bounded by the value at their real
parts, since the product formula and Schatten H\"older give
$|\Tr e^{H+iD}|\le\Tr e^H$ for Hermitian $H,D$.

\emph{Simultaneous contact.} Selecting a separate realization at each point
would give two unrelated harmonic functions. To force both contacts on the
same function we estimate the product of the two values, keeping the
Gaussian pulses common to all copies. Along a diagonal sequence with
$t\downarrow0$ we take $L$ large enough that $T_*=tV\to\infty$, then $k$
large enough for exponentially small absolute errors in \eqref{eq:replica}.
With two copies at $(z,-\bar z)$ the resulting estimate is
$\E|F_k(z)|^2\le e^{T_*(2s(\Re z)+o(1))}$ on compact sets. To estimate
the first and second moments of $U=|F_k(x_1)F_k(x_2)|^2$ we use four
and eight copies, respectively, obtaining
$T_*^{-1}\log\E U^j\to2j(s(x_1)+s(x_2))$ for $j=1,2$.

The second-moment inequality thus gives a subexponential lower bound
$\Pr(U\ge\E U/2)\ge e^{-o(T_*)}/4$. On a fixed compact $K$ in the
half-plane, the chance that $T_*^{-1}\log|F_k|$ anywhere exceeds $s(\Re
z)+\epsilon$ is at most $C_{K,\epsilon}e^{-c\epsilon T_*}$.
Indeed, a finite cover by disks on whose doubles $s(\Re z)$ oscillates by
less than $\epsilon/4$ suffices. On each disk the submean inequality bounds
the supremum of $|F_k|^2$ by a fixed multiple of its integral on the double,
to which Markov's inequality applies.

For fixed $K,\epsilon$ this exponential upper tail is eventually smaller
than the second-moment lower bound. Exhausting the half-plane by compact
sets containing both points, we may therefore choose samples along a
subsequence with $\epsilon\downarrow0$ for which $U\ge\E U/2$ and
$T_*^{-1}\log|F_k(z)|\le s(\Re z)+\epsilon$ throughout the chosen compact set.
The sum of the two normalized logarithms tends to $s(x_1)+s(x_2)$, so
each attains its own upper bound in the limit. On bounded connected
subdomains the local upper bounds and a lower bound at one interior
point give harmonic compactness by Harnack's inequality applied to a
constant minus the normalized logarithm. Any resulting harmonic limit
has both contacts in \eqref{eq:contact}.
\end{proof}

\subsection{Equality of radii and the ranked law}\label{sec:finish}
The two contacts play different roles. At $x_1=2$ the maximal radius
determines the limiting envelope, so contact fixes the harmonic function
on the entire half-plane. At $x_2=m/2$ a smaller radius would raise the
envelope above that function.
\begin{proposition}[Common radius]\label{prop:radius}
At sufficiently large fixed $\beta$, every extreme member of $\cE$ has spin vector of length $m$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:positive}, $m>0$. If an extreme equilibrium state had
radius $m'<m$, we could rotate it and an extreme maximizing state to
have vectors $(0,m',0)$ and $(0,m,0)$. As $B\to\infty$, the mean-square
convergence of Section~\ref{sec:thermo} permits $W(B)\ge2B$ so large that
the transverse mean squares times $D_B$ are at most $1/B$ in both states.
For the resulting functions $s_B$ we have
\[
 \liminf_B s_B(x)\ge\max(xm-m^2,xm'-(m')^2),\qquad
 s_B(x)\le\max_{|y|\le m}(xy-y^2).
\]
Discarding the other two negative squares and using positivity of variance
gives the upper bound, which equals $xm-m^2$ for $x>1$. For the contacts
$x_1=2$, $x_2=m/2$ in \eqref{eq:contact}, the harmonic functions are
bounded above by $\Re z/2$ and have a finite limit at 2. Harnack
compactness therefore gives a locally convergent subsequence. On
$\Re z>1$ its limit lies below the harmonic function $m\Re z-m^2$
and touches it at 2. The maximum principle and unique continuation
force equality throughout $\Re z>0$. Yet at $x=m/2$ the lower bound
from the smaller radius exceeds this value by $(m-m')(m/2+m')>0$,
contradicting the second contact.
\end{proof}

The remaining comparison uses rectangles because the repeated subdivisions
of an integer side need not have equal lengths.

\begin{proof}[Conclusion of Theorem~\ref{th:two}]
For a fixed rectangle $C$ let $\bar S_C^a=|C|^{-1}\sum_{i\in C}S_i^a$.
In an extreme equilibrium state $\omega$, positivity of variance and
the common radius give
\[
 \sum_a\omega((\bar S_C^a)^2)\ge\sum_a\omega(\bar S_C^a)^2=m^2 .
\]
The lower bound on the left extends to the whole face by affinity and
continuity.
At fixed $r$ only finitely many final shapes occur in \eqref{eq:compare}.
The bound therefore holds in every periodic local limit for all those
shapes simultaneously, regardless of the residue of $L$ at each subdivision.
Taking $L\to\infty$ first and then $r\to\infty$ gives, by rotation and coloring,
\[
 \tfrac34\liminf_L\E p_2(X_L)
 =\liminf_L\sum_a\left\langle(V^{-1}\sum_i S_i^a)^2\right\rangle_0\ge m^2 .
\]
Since $\rho=2m$, this attains the pair bound of Theorem~\ref{th:color}
and gives \eqref{eq:two} through all integer sides.

To estimate the missing mass, symmetry gives $p'(0+)=1/2+m$, so the
parameter $r$ in Lemma~\ref{lem:thermal} is $2m$. The upper bound on
$1-2m$ from Lemma~\ref{lem:positive} implies $r\to1$, allowing us to use
\eqref{eq:bose} for both the lower bound and \eqref{eq:thermal} at $N=2$.
\end{proof}

\section{Matrix measurements and initial scales}\label{sec:measure}
For $N\ge3$ the box and torus averages may differ in length. To compare
their directions we need to follow both averages through a succession of
overlapping cubes. Measuring each site once lets us form all these
averages from the same records and compare them on the same event.

Let $K_e=I-P_e$ and $G=-\sum_e K_e$. This scalar shift leaves the Gibbs
state $\gamma=e^{\beta G}/\Tr e^{\beta G}$ unchanged. The centered records
belong to the real Hilbert space $\mathcal H$ of traceless Hermitian
$N\times N$ matrices with inner product $\Tr(AB)$ and dimension $d=N^2-1$.
A centered rank-one projection has length $r_0=\sqrt{1-1/N}$, our reference
length. At each site we perform a projective measurement in an independently
chosen Haar orthonormal basis. For a recorded unit vector $u$ the record
and its centered version are
\[
 R=(N+1)uu^*-I,\qquad R^\circ=R-I/N,\qquad |R^\circ|=M_0=(N+1)r_0 .
\]
For a function $Y$ of the records, its quantization $\widehat Y$ is
the average over the bases of the diagonal measurement operator. This
map is positive, unital and contractive on real functions, and factorizes
on disjoint supports. At one site it amounts to integration against
$Nuu^*\,du$. Unitary invariance on the symmetric square and the trace
give $\int(uu^*)^{\otimes 2}du=(I+P)/(N(N+1))$, so the factor $N+1$
in the record ensures $\widehat{\Tr(AR)}=A$ for every Hermitian $A$.
Expanding the swap in an orthonormal Hermitian basis now gives
$\widehat{R_x^\circ\cdot R_y^\circ}=P_{xy}-I/N$ for distinct sites.

Lemma~\ref{lem:swap} now gives the quantum normalization of the spatial order parameter,
\begin{equation}\label{su3}
\E\left|V^{-1}\sum_x R_x^\circ\right|^2
   =(N-1/N)\E\sum_i X_{L,i}^2+O_N(V^{-1}).
\end{equation}
The left side also equals the sum of the Gibbs second moments of the spatially
averaged traceless generators in any orthonormal basis, up to $O_N(V^{-1})$.
In both comparisons the entire error comes from coincident sites.

We use the cubes $C_s(z)=z+\{0,\ldots,s-1\}^3$, the closed maximum-norm
balls $B_s(z)$ and the averages
\begin{equation}\label{su4}
u_t(z)=t^{-3}\sum_{x\in C_t(z)}R_x^\circ.
\end{equation}
An $s$-cell anchored at $z_0$ is the cube $C_s(z_0)$. Disjoint cells need
only have disjoint cubes. To compare neighboring cells and successive
widths, we associate to $(s,z_0)$ all parameters $(t,z)$ with $t=s,s/2$
and $|z-z_0|_\infty\le6s$. Their averaging cubes may overlap even for
disjoint cells.

Widths in the induction are dyadic, $[b]_2$ is the largest dyadic power
at most $b$, and logarithms are natural. Local arguments take place in the
ordinary lattice lift, with the torus larger than the largest window by a
sufficiently large fixed factor. Replacing $\epsilon$ by
$\min(\epsilon,1/10)$ only strengthens the conclusion. We put
$\delta=\epsilon/10$ and allow constants to depend on $N,\epsilon$.

To estimate the cost of exchanging two distinct sites $x,y$, we write
$K_{xy}=I-P_{xy}$ and compare the swap with a path of $j$ allowed
transpositions joining them. The operator inequality we need is
\begin{equation}\label{su5}
I-P_{xy}\le 4j\sum_{e\text{ on path}} K_e .
\end{equation}
Loop erasure leaves a simple path of length $j'\le j$. Traversing its
edges in order and then its first $j'-1$ edges in reverse order realizes
the endpoint swap in $2j'-1$ letters, each edge occurring at most twice. In the identity
\[
 I-U_1\cdots U_k=\sum_i U_1\cdots U_{i-1}(I-U_i)
\]
the prefixes preserve norms. After application to a vector, Cauchy--Schwarz
and $(I-P)^2=2(I-P)$ give a factor at most $2(2j'-1)\le4j$ in \eqref{su5}.

\subsection{Changing the measurement law}\label{sec:tilt}
To estimate a rare event in the records we increase its weight and compare
the resulting expectations with quantum pressure. The comparison requires
a state whose entropy cost is controlled by that of the change of measure.
Let $p_\beta(X)=\beta^{-1}\log\Tr e^{\beta X}$ and let $\mathbb P$ be the
joint law of bases and outcomes. A bounded function $K$ of the centered
records defines the tilted expectation $\E_K$ with density $e^K/Z$,
$Z=\E e^K$. At fixed bases the diagonal operator $F=Z^{-1/2} e^{K/2}$ gives
$w=\Tr\gamma F^2$ and $\nu=F\gamma F/w$. We write $\int$ for expectation
over the original bases, so $\int w=1$.

\begin{lemma}[Entropy and local symbols]\label{lem:tilt}
Suppose $K$ uses at most $B$ sites and oscillates by at most $v\le1/2$ when one record is replaced by
any vector of norm at most $M_0$.
Then, with $D$ the quantum relative entropy,
\begin{equation}\label{su6}
\int w\,\beta^{-1}D(\nu\Vert\gamma)
 \le \beta^{-1}(\E_K K-\log Z)+C Bv^2.
\end{equation}
For a record symbol $Y$ on a prescribed support of size $b$, possibly growing with $bv=o(1)$,
\begin{equation}\label{su7}
\left|\E_K Y-\int w\Tr\nu\widehat Y\right|
 \le Cbv\sup|Y| .
\end{equation}
\end{lemma}
\begin{proof}
Reversing the factors in $\nu$ gives
$\nu'=\gamma^{1/2}F^2\gamma^{1/2}/w$ with the same eigenvalues. The
advantage is that $\nu'$ and $\gamma$ are mixtures of the same pure
states $\gamma^{1/2}|q\rangle/\sqrt{r_q}$, where
$r_q=\langle q|\gamma|q\rangle$. Their respective weights are
$r_q F(q)^2/w$ and $r_q$. Contraction of relative entropy under this
preparation map~\cite{lindblad} gives
$\int w D(\nu'\Vert\gamma)\le\E_K K-\log Z-\int w\log w$,
and $\int w\log w\ge0$ since $\int w=1$.

Returning from $\nu'$ to $\nu$ changes only the energy term in the
relative entropy. Since $G$ commutes with $\gamma$, the correction
at fixed bases is
\[
w\Tr G(\nu'-\nu)=
\tfrac12\sum_{q,q'}\Re(\gamma_{qq'}G_{q'q})(F(q)-F(q'))^2.
\]
The square vanishes unless the bond touches one of the $B$ sites.
Each such bond changes at most two outcomes, has bounded entries and
allows at most $N^2$ outputs per row. Using
$|\gamma_{qq'}|\le(r_q+r_{q'})/2$ and $|F(q')-F(q)|\le CvF(q)$
on these pairs bounds the integrated correction by $CBv^2$, as required
in \eqref{su6}.

For \eqref{su7} let $F_0$ be obtained by replacing the centered records
on the support of $Y$ in $F$ by zero. It acts only on the exterior and
is independent of the interior bases, so the two integrals with $F_0$
agree by integration on those bases.
In each quadratic form the change is at most $Cbv\sup|Y|$ after integration, since
$\|(F-F_0)\gamma^{1/2}\|_{\rm HS}\le Cbv\sqrt w$.
This works term by term for sums, also with a bound on the sum of absolute coefficients.
In particular a quadratic test with many variables can use $b=2$ on its individual monomials.
\end{proof}

We repeatedly use the finite-dimensional Gibbs variational inequality
\begin{equation}\label{su8}
\Tr\nu Y\le p_\beta(G+Y)-p_\beta(G)+\beta^{-1}D(\nu\Vert\gamma),
\end{equation}
which follows from positivity of relative entropy with respect to the Gibbs state of $G+Y$.

\subsection{A measured shell}\label{sec:shell}
Filling the ball with a single polarized product state would cost its
surface area in bonds crossing the boundary. To improve this estimate
we measure a shell of small energy, match the observed directions near
the surface and interpolate to one direction in the interior. A local
bound of this kind will let us weaken a sparse set of bonds.

To allow for weakened bonds let $G_J=-\sum J_e K_e$ with
$1/2\le J_e\le1$ arbitrary, and denote the Gibbs deficits by
$D_{xy}=\langle I-P_{xy}\rangle_J$ for distinct sites and $D_{xx}=0$.

Let $e(r)$ sum the $D_e$ on internal edges of a ball of radius $r$ centered
at the origin after translation. If $e(2r)\le C r^{1+a}$ with $0<a\le1$,
summing over layers gives a cube surface $S=\{x:|x|_\infty=b\}$ with
$r\le b\le 3r/2$ on which internal surface edges and edges from $S$ to
the exterior have total deficit $H\le C r^a$. After the measurement of
Section~\ref{sec:measure} on $S$ alone, let $\sigma_y$ be the conditional
one-site density at an exterior site $y$ touching the surface.

\begin{lemma}[Surface smoothing]\label{lem:surface}
For $1\ll t\ll r$ let $A_x=\sum_{z\in S}w_x(z) R_z$ on the surface, with weights proportional to
$(1-|x-z|_\infty/t)_+$.
These weights sum to one, are $O(t^{-2})$ and change by $O(t^{-3})$ under a bounded displacement of
the center, since the normalizer is comparable to $t^2$ and changes by $O(t)$.
Then, for any fixed distance cutoff $c$,
\begin{equation}\label{su9}
\begin{aligned}
 \sum_{x\sim y,\ x\in S,\ y\text{ exterior}}\!
 \E\big[\|A_x-\sigma_y\|_{\rm HS}^2+1-\Tr\sigma_y^2\big]
       &\le C(r^2/t^2+t^2 H),\\
 \sum_{x,x'\in S:\ |x-x'|_\infty\le c}
        \E\|A_x-A_{x'}\|_{\rm HS}^2
       &\le C_c(r^2/t^4+H).
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Expanding the first integrand cancels $\Tr\sigma_y^2$. The remaining
mixed term involves $\E\Tr(R_z\sigma_y)=1-D_{zy}$ by the conditional
measurement formula. In $\E\Tr A_x^2$ we have
$\E\Tr(R_zR_{z'})=1-D_{zz'}$ off the diagonal, while the diagonal
costs $O(t^{-2})$ since $\|R_z\|_{\rm op}\le N$ and
$\sum_z w_x(z)^2=O(t^{-2})$. Dropping the nonpositive deficit terms
from $\E\Tr A_x^2$ thus bounds the expected integrand by
\[
 C/t^2+2\sum_z w_x(z)D_{zy}.
\]
The two-step path through $x$ in the proof of \eqref{su5} gives
$D_{zy}\le C(D_{zx}+D_{xy})$, reducing the problem to pairs on the
surface and the original crossing bonds. For the second sum in
\eqref{su9}, the difference weights $d_z=w_x(z)-w_{x'}(z)$ add to
zero, so the constant in the two-site formula cancels. Since
$\sum_z d_z^2=O(t^{-4})$, each summand is at most
$C/t^4+\sum_{zz'}|d_zd_{z'}|D_{zz'}$.

For a cover of $S$ by face squares of side comparable to $t$ with bounded
overlap of fixed enlargements, the sum of $D_{zz'}$ over surface pairs in
the $C_ct$ enlargement of a square costs at most $C_ct^4$ times the edge
deficit in a further fixed enlargement. Indeed, after assigning each edge
site to one face, the two sites are on a common face or on adjacent faces.
Unfolding adjacent faces along their shared edge gives a grid of sides
$O_c(t)$ even at corners. Paths that move first along the shared
coordinate have length $O_c(t)$. At most $O_c(t^3)$ pairs use a given
edge since one endpoint coordinate is fixed. The product of these two
bounds gives the factor $O_c(t^4)$ in \eqref{su5}. Bounded overlap
now gives \eqref{su9}, with factors $O(t^{-2})$ for the first sum and
$O(t^2t^{-6})$ for the second.
\end{proof}

\subsection{Extending the measurements into the ball}\label{sec:extension}
The smoothed matrices must supply pure directions for a product state
inside the surface. Projecting two nearby matrices with independent vectors
could separate their directions even when the matrices agree. Using one
Gaussian vector throughout the surface preserves closeness on average,
with a logarithmic cost from small denominators.
\begin{lemma}[Common Gaussian projection]\label{lem:gauss}
For a nonzero vector $v$ put $\Pi(v)=vv^*/\|v\|^2$.
Given a standard circular complex Gaussian vector $g$ and two bounded matrices $U,W$ with $\|U\|_{\rm
op}\ge c_*>0$, one has
\begin{equation}\label{su10}
\E_g[1-\Tr\Pi(Ug)\Pi(Wg)]
 \le C_{c_*}\log r\,\|U-W\|_{\rm HS}^2+C r^{-10}.
\end{equation} Use any rank-one fallback at zero.
\end{lemma}
\begin{proof}
For $Ug\ne0$ the loss is the squared distance of $Ug$ from the line of
$Wg$, divided by $\|Ug\|^2$. Using $Wg$ itself as an approximant bounds
it by $\|(U-W)g\|^2/\|Ug\|^2$, also for the fallback line when $Wg=0$.
In a right singular basis $\|Ug\|^2\ge c_*^2|g_1|^2$. The event
$\{|g_1|^2<r^{-10}\}$ has probability at most $r^{-10}$, so there we
simply bound the loss by one. On the complement we use
$\|(U-W)g\|^2\le\|U-W\|_{\rm HS}^2\|g\|^2$. The first coordinate
cancels the denominator in its own term, and independence reduces each
other term to the logarithmic integral of the reciprocal against the
exponential density of $|g_1|^2$. The argument also applies to rectangular
matrices of fixed size.
\end{proof}

\begin{proposition}[Local pressure cost]\label{prop:surface}
Fix $c>0$, $\beta\ge c r^2$ and torus side at least a sufficiently large fixed multiple of $r$.
Uniformly for $1/2\le J_e\le1$, $e(r)\le C_c r^{1.03}$.
For any subset $F$ of edges internal to $k_0$ such balls, possibly overlapping,
\begin{equation}\label{su11}
0\le p_\beta(G+\tfrac12\sum_{e\in F}K_e)-p_\beta(G)
     \le C_c k_0 r^{1.03}.
\end{equation}
\end{proposition}
\begin{proof}
Under the bound on $e(2r)$ in Section~\ref{sec:shell} we interpolate
between the measured surface and a constant interior using two independent
standard complex Gaussian $N$-vectors $g,g'$ shared throughout the ball.
At depth $j=b-|z|_\infty$ the trial pure state has direction
\[
(1-j/w)A_{x(z)}g+(j/w)g'\quad(0\le j<w),\qquad
             g'\quad(j\ge w).
\]
Here $w=\lfloor t^2\rfloor\le r/2$, and $x(z)$ rounds $bz/|z|_\infty$ to a nearest surface lattice
point.
On each used layer this projection has bounded multiplicity, and neighboring sites project a bounded
distance apart, since the radial scale factor is between one and two.
The matrices acting on $(g,g')$ have operator norm bounded below by a positive constant since $\Tr
A_x=1$.
Mixing the product of these states on the ball and the conditional state
outside over the measurements and Gaussians leaves the exterior marginal
unchanged.

On a bond crossing the surface we compare $U=A_x$ in \eqref{su10}
with $W=B$, a measurable rank-one projection onto a top eigenvector
of $\sigma_y$. Even in a tie such a choice is obtained by setting
$D=\lim_n(\sigma_y/\lambda_{\max})^n$ and taking $B=\Pi(De_j)$ for the
first nonzero $De_j$. We then have $\Pi(Bg)=B$ almost surely. Since
$\sigma_y\ge\lambda_{\max}B$ and $\lambda_{\max}\ge\Tr\sigma_y^2$,
\[
 \|B-\sigma_y\|_{\rm HS}^2=1+\Tr\sigma_y^2-2\lambda_{\max}\le1-\Tr\sigma_y^2,
\]
and $1-\Tr(\Pi(v)\sigma_y)\le1-\Tr(\Pi(v)B)+1-\Tr\sigma_y^2$.

For interior bonds the squared difference of concatenated matrices in \eqref{su10} costs
$C(w^{-2}+\|A_x-A_{x'}\|_{\rm HS}^2)$, only $Cw^{-2}$ at the last layer, and zero in the constant
region.
Thus \eqref{su9} bounds the total trial energy on bonds meeting the ball by
\[
 C+C\log r\left(r^2/t^2+t^2 H+w(r^2/t^4+H)+r^2/w\right).
\]

The entropy loss compared to the original state is bounded by twice the
log dimension on the ball by subadditivity and the entropy triangle inequality.
Gibbs optimality and $J_e\ge1/2$ give
\[
e(r)\le C+C r^{1+a/2}\log r+C r^3/\beta
\]
on taking $t=\lfloor r^{(2-a)/4}\rfloor$.
We used only the unchanged exterior marginal and positivity of all discarded original energy terms.

For each fixed $c>0$, $\beta\ge c r^2$, the initial bound $e(r)\le C_c r^2$ follows from the same
comparison with a single common product throughout, paying for the boundary.
Six iterations replace $a$ each time by $a/2+.005$, absorbing the logarithm.
At the doubled radius the hypothesis on $\beta$ holds with $c/4$ in place
of $c$. Since the final exponent increment is below $.03$, a sufficiently
large fixed multiple of $r$ in torus side suffices for $e(r)\le C_c r^{1.03}$,
uniformly in the coefficients.

As the couplings on $F$ decrease linearly from one to $1/2$, the pressure
derivative is half the sum of their Gibbs deficits. Integration gives \eqref{su11}.
\end{proof}

\subsection{Seed events}\label{sec:seed}
The local estimate pays for an entire ball even if only a few small cells
are tested. We therefore bound simultaneous failures in a family large
enough to share this cost. The exponent $\lambda$ sets the required family
size, $\kappa$ the decay per cell, and $\alpha$ allows a larger count
of failures after the change of measure. We use
\[
\kappa=.94,\qquad \lambda=1.12,\qquad \alpha=1.20,\qquad
m_{\rm seed}=(1-2\delta)r_0 .
\]
A seed at width $l$ requires all parameter averages of length at least $m_{\rm seed}$, and diameter at
most $(\log l)^{-40}$ of their \emph{directions}.

\begin{proposition}[Simultaneous seed failures]\label{prop:seed}
Take $k_0$ disjoint $T$-cells with $\beta\ge T^2$ and $L\ge K_0T$ for a sufficiently large fixed
$K_0$.
For a family of $m$ disjoint $l$-cells within anchor distance $1000T$ of these centers assume
\begin{equation}\label{su12}
(\log T)^{.90}\le l\le T^{.04},\qquad m\ge k_0(T/l)^\lambda.
\end{equation}
Then the probability that all $m$ seeds fail is at most $\exp(-ml^\kappa)$ for large $T$.
\end{proposition}
\begin{proof}
Disjoint cells have bounded overlap after enlargement to windows of radius
$Cl$ containing the parameter cubes and their connecting coordinate paths.
Greedy packing therefore retains $n\ge cm$ disjoint windows. They lie in
balls of radius $2048T$ about the assigned centers, so \eqref{su11} applies
with $c=2048^{-2}$ for sufficiently large torus side.

If a parameter average $a_i$ has length below $d_\delta=m_{\rm seed}$,
then $Y=(d_\delta^2+r_0^2)/2-|a_i|^2$ exceeds the positive constant
$(r_0^2-d_\delta^2)/2$. Otherwise normalization is Lipschitz on the
range of the averages, so a failure of the diameter bound gives
$Y=|a_i-a_j|^2\ge a_l=c_{N,\delta}(\log l)^{-80}$ for some pair.
For large $l$ either failure thus yields $Y\ge a_l$ in one of at most
$Cl^6$ tests, each with bounded absolute coefficient mass and
single-record oscillation at most $Cl^{-3}$.

Quantization turns both tests into upper bounds involving only the
bond deficits. At distinct sites
$\widehat{R_x^\circ\cdot R_y^\circ}=r_0^2 I-K_{xy}$, so the constant
term in the length test is negative. In the difference test the
constant cancels, and dropping the two negative within-cube terms
leaves twice the between-cube average of $K_{xy}$. Since coincidences
cost $O(l^{-3})$ and the paths have length $O(l)$, even allowing
complete overlap of paths in \eqref{su5} gives
\begin{equation}\label{su13}
\widehat Y\le C l^{-3}I+C l\sum_{e\text{ in window}} K_e.
\end{equation}

For one prescribed test per retained cell we tilt by $K=t\sum Y$.
We need $t$ large enough to absorb the number of tests and small
enough that $lt^2/l^3$ decays. The choice $t=l^{.97}$ meets both
requirements since $\kappa<.97<1$. If the probability of
$\sum Y\ge n a_l$ exceeds $e^{-tna_l/2}$, then $\log Z>tna_l/2$
and $\E_K\sum Y>na_l/2$. The oscillation estimates give $B\le Cnl^3$
and $v=Ct/l^3$, so we can apply \eqref{su6}--\eqref{su8}, using
\eqref{su7} on each monomial. Combining \eqref{su13} with \eqref{su11}
for the union of window edges gives
\[
a_l/2 \le C\left(t/l^3+l^{-3}
  +l\left[\frac{k_0}{n}T^{1.03}+t/\beta+t^2/l^3\right]\right).
\]
The first term inside the brackets is the price of allowing all paths
to overlap. After multiplication by $l$ it is at most
$CT^{1.03-\lambda+.04(1+\lambda)}=CT^{-.0052}$ by \eqref{su12}, while
the next two contributions are bounded by $T^{.04(1+.97)-2}$ and
$l^{-.06}$. All these powers decay faster than $a_l$, a contradiction
for large $T$. Since $.97>\kappa$, the probability bound survives
summation over the $(Cl^6)^n$ choices.
\end{proof}

\section{A pressure bound for exchange currents}\label{sec:currents}
The surface comparison requires $\beta$ to grow with the width. To go on
to arbitrarily large scales at fixed $\beta$, we estimate signed changes
of direction. A boundary comparison in three dimensions divides the sum
of order $R^3$ local currents by $R^2$. After division by the perturbation
strength $h$, a pressure cost quadratic in $h$ thus contributes
$hR^{1+o(1)}$. This is small for $h=R^{-1.01}$.

For a fixed two-color compression and a fixed axis we can rotate the
basis so that all the quantized currents in that class have purely
imaginary entries. Following the counted-transfer argument of~\cite{ms,pw},
we express each insertion as $i$ times a sum of real swap words with
diagonal coefficients. We then approximate the insertion using a real
function of the clocks in a phase of modulus one. Convexity allows us to
use a different basis for each class.

We write $\ell=\log R$ and allow $R^{-1.01}\le h\le R^{-1}$. A subpower
below is a uniform deterministic $R^{o(1)}$. For an orthonormal pair of
colors let $p:\mathcal H\to\mathbb R^3$ give the coordinates of the
traceless two-dimensional compression in the orthonormal Pauli basis
$\sigma_i/\sqrt 2$. We consider $m$ labels of bounded multiplicity per
center, supported within $C\ell^2$ of their centers.
Each $D_e$ is a real linear combination, of total absolute coefficient mass at most a subpower, of
\begin{equation}\label{su14}
\xi\cdot(p(R_x^\circ)\times p(R_y^\circ))\, f((\xi\cdot p(R_z^\circ))_z),
 \qquad |f|\le1,\quad \xi\in S^2,\quad 0<|x-y|_\infty\le C\ell^{.96}.
\end{equation}
Here $f$ is a real-valued measurable function of the indicated longitudinal projections.
For each class all labels use the same $p,\xi$.
We allow a fixed finite number of classes and an average over shared auxiliary variables
under a probability measure. The bounds on supports, multiplicities and total absolute
coefficients hold uniformly in those variables.

\begin{proposition}[Current bound]\label{prop:current}
Uniformly for either sign, $\beta\ge1$, and any prescribed sublist of size $m$,
\begin{equation}\label{su15}
p_\beta(G\pm h\sum_e\widehat D_e)-p_\beta(G)\le m h^2 R^{o(1)}.
\end{equation}
\end{proposition}

The list of labels must be prescribed before we see the records. This
restriction will matter when some cells fail the direction estimates.
For a prescribed list, convexity of the pressure first allows us to fix
the auxiliary variables. If there are $a$ classes, the perturbation is
the average of the $a$ single-class perturbations with coefficients
multiplied by $a$. This fixed factor is harmless in \eqref{su15}.

\subsection{From imaginary entries to swap words}\label{sec:words}
Within one class a common rotation sends the pair to colors $1,2$ and
$\xi$ to the third Pauli axis, leaving $G$ unchanged. In the operator-valued
Haar integral of Section~\ref{sec:measure} the phases are independent
uniform angles conditional on the component moduli. Under this conditioning
the longitudinal projections fix $f$, whereas the cross product in
\eqref{su14} contributes a real multiple of the sine of the difference
between the relative phases of colors $1,2$ at $x$ and $y$. Integrating
out the phases forces diagonal entries elsewhere. At $x,y$ only
$E_{12}^{(x)}E_{21}^{(y)}$ and its reverse survive, with purely imaginary
coefficients.

Thus in this basis $Q_e=\pm\widehat D_e=iT_e$ with $T_e$ real skew.
In the submultiplicative norm $\|X\|_a=\|\,|X|_{\rm entry}\,\|_{\rm op}$, $\|Q_e\|_a\le R^{o(1)}$
since each term has at most one allowed entry per row and column bounded by the symbol norm.
We write $Q=\sum_e Q_e$ and decompose
$G=G_{\rm diag}+\sum_\tau X_\tau$, with $G_{\rm diag}=-|E(\Lambda)|I$
and $X_\tau=P_\tau$ for every lattice bond. Each ring counts as an event,
even if equal colors leave the configuration unchanged. This convention
allows us to recover products of swaps from clock counts. Each $T_e$ is
a sum of words
\begin{equation}\label{su16}
X_{\tau_k}\cdots X_{\tau_1}D,\qquad k\le C\ell^{.96},
\end{equation}
with real diagonal $D$, of summed norms at most a subpower.
For each endpoint term, the signed entry goes on the input diagonal,
with zero off the allowed patterns. The path in \eqref{su5} then realizes
the swap. Permuting the input moves the diagonal to the left, and all
sites lie within $C'\ell^2$ of the center. The same construction works
for any fixed local purely imaginary Hermitian matrix preserving total
color counts. It has zero diagonal, and each allowed transition is a
permutation on the support realizable by lattice swaps.

\subsection{History interpolation}\label{sec:history}
For $0\le u\le1$ the Duhamel expansion of $\Tr e^{\beta(G+uhQ)}$ in the
product basis sums over cyclic configurations, event types $X_\tau,uhQ_e$
and ordered times in $[0,\beta)$. Each term contains the corresponding
matrix entries and the factors $\exp(\Delta t\,G_{\rm diag}(q))$ on constant
intervals. We denote by $B_u$ the sum divided by $\Tr e^{\beta G}$,
allowing bounded history weights and deterministic insertions at fixed
times in specified order. This series converges absolutely at fixed volume.
Only the $X_\tau$ events are base jumps. Neither a source event $uhQ_e$
nor a deterministic insertion contributes to a base clock count.

A test can observe part of the history. In each of $\lfloor\beta\rfloor$
equal windows $J$ of length in $[1,2)$ it sees the index trajectories
on a set $Y_J$ and all base clocks with both ends there, including bond
and time for equal-color swaps. A weight $|f_0|\le1$ may depend jointly
on these observations. A test may also have finitely many deterministic
insertions of absolute norm at most one. We charge a cost $c$ equal to
$\sum_J|Y_J|$ plus the sum over insertions of the larger of one and support size.

We seek one family of real phases $\phi_{eJ}$ for all tests and all $u$.
Each phase will use only observations within $C'\ell^2$ of $e$ in $J$
and satisfy $|\phi_{eJ}|\le W=R^{o(1)}$. To pay for enlarging a test
locally we introduce the penalized supremum
\[
Z_u=B_u[f_0\exp(i(1-u)h\sum_{e,J}\phi_{eJ})],\qquad
F(u)=\sup_{\rm tests} e^{-b(u)c}|Z_u|,\qquad b(u)=h(1+uW_1)
\]
with another subpower $W_1\ge1$.
The notation $Z_u[X(t)]$ indicates an additional insertion and $Z_u[\phi]$
a multiplying weight. We can enlarge the test by observations or insertions
of polylogarithmic total size at a cost of at most a factor two beyond
the product of their norms or weight bounds. Indeed, after rescaling,
the extra penalty in the bound by $F$ is at most $\exp(b(u)\ell^C)$,
which tends to one.

At $u=0$ taking absolute values removes the phases and leaves nonnegative
base histories between insertions. Schatten H\"older with exponent
$\beta/t$ on a heat interval of duration $t$ and infinity for an insertion
gives $F(0)\le1$. At $u=1$ the trivial test includes the desired trace
ratio. For intermediate $u$ we also need bounds uniform in the test.
Taking absolute values throughout replaces the generator by
$G+uh\sum_e |Q_e|_{\rm entry}$, so the same H\"older estimate bounds
$|Z_u|$ by $\exp(\beta h\sum_e\|Q_e\|_a)$. Conversely, a test observing
all sites can cancel the phases. The resulting penalized trace gives
$F(u)$ a positive lower bound uniform in $u$ at fixed volume.

Differentiation with the test held fixed marks a source event, turning
it into a deterministic insertion. The derivative of the phase supplies
the compensating term in
\begin{equation}\label{su17}
Z'_u=ih\sum_{e,J}\left(\int_J Z_u[T_e(t)]\,dt-Z_u[\phi_{eJ}]\right).
\end{equation}
In this differentiation a source retains its action on the indices and
never contributes to a base count. Differentiating once more introduces
at most two insertions or phase factors in all. The same absolute bounds,
summed and integrated over their locations, control the first two
derivatives uniformly over tests at fixed volume and parameters.

A pair $e,J$ is \emph{free} if in that window the test observes no site in
$B_{\ell^5}(e)$ and no test insertion in the closure of $J$ touches that
ball. Each observation or site of an insertion rules out at most
$\ell^{C_0}$ pairs by packing, counting both windows at a boundary time.
There are thus at most $c\,\ell^{C_0}$ nonfree pairs. By enlargement
their contribution to $e^{-bc}|Z'_u|$ is at most $chW_1 F(u)$ for a
sufficiently large subpower $W_1$. The derivative of the penalty absorbs
this cost. Each free pair must instead supply an extra factor of $h$.
\begin{lemma}[Free windows]\label{lem:window}
One family of real phases, independent of $u$ and of the test, satisfies the bounds above and, for
every test and each of its free pairs,
\begin{equation}\label{su18}
e^{-bc}\left|\int_J Z_u[T_e(t)]\,dt-Z_u[\phi_{eJ}]\right|
 \le h R^{o(1)} F(u).
\end{equation}
\end{lemma}
The uniformity in the test allows us to pass from this estimate for a
single pair to a differential inequality for the supremum.

\begin{proof}[Proof of Proposition~\ref{prop:current} given Lemma~\ref{lem:window}]
At fixed parameters the uniform lower bound on $F$ and upper bound
on $|Z_u|$ allow us to restrict the supremum to tests of bounded cost,
since $b\ge h$. Their penalized moduli have a common Lipschitz bound,
which $F$ inherits. To bound a forward difference of $F$ we need a
test near the supremum at the \emph{right} endpoint. For a test within
$\epsilon^2$ there, the difference quotient of its penalized modulus
from $u$ to $u+\epsilon$ is bounded above by
\[
\lfloor\beta\rfloor m h^2 R^{o(1)}F(u)
 +chW_1(F(u)-e^{-b(u)c}|Z_u|)+O(\epsilon).
\]
Here the triangle inequality and the two derivative bounds give the
positive terms, and differentiating $e^{-b(u)c}$ gives the negative one.
Adding $\epsilon$ to this bound covers the quotient for $F$. The common
Lipschitz bound makes the difference in parentheses tend to zero, so
$F'\le\beta m h^2 R^{o(1)}F$ almost everywhere. Integrating the
logarithmic derivative and using $F(0)\le1$ gives \eqref{su15}.
\end{proof}

\subsection{Replacing the insertion by a phase}\label{sec:phase}
A normalized clock count inserts a swap at a uniform time in an interval,
whereas all letters of our word must act at the same time. Shorter
intervals improve the time approximation but increase the normalized
counts. Extrapolation cancels the first several powers of the interval
length.

\begin{proof}[Proof of Lemma~\ref{lem:window}]
\emph{Extrapolation.} We use degree $d=\lceil\ell/\log\ell\rceil$,
maximum interval length $\Delta=\ell^{-100}$ and count cutoff
$q_0=\lceil\ell\rceil$. For $1\le j\le d+1$ the nodes $z_j=j/(d+1)$
and coefficients $c_j=(-1)^{j-1}\binom{d+1}{j}$ reproduce evaluation
at zero on polynomials of degree at most $d$ by finite differences,
with $\sum|c_j|\le 2^{d+1}$.

For $t$ in the first half of $J$, the word \eqref{su16} has its diagonal
at $t$ and its letters in chronological order in $k$ successive equal
intervals of length $w_j=z_j\Delta/k$ in $[t,t+z_j\Delta)$. For $t$ in
the second half we use the representation with diagonal on the left and
place the intervals in $[t-z_j\Delta,t)$, again in chronological order.
In either case the word contributes the real function
\[
D(q(t))\prod_{i=1}^k \frac{N_i}{w_j}\ \mathbf 1_{\{\max_i N_i\le q_0\}},
\]
where $N_i$ counts the recorded rings of the specified bond in its interval, including equal-color
swaps.
Summing over words, averaging over nodes with signed weights $c_j$ and
integrating over $t\in J$ defines $\phi_{eJ}$. Measurability follows,
for example, by step-function approximation on every finite-jump history.
Its bound is a subpower since $\log W= o(\ell)+O(d+k\log\ell)=o(\ell)$, including diagonal coefficient
masses.

\emph{Distinguishing a jump.} For a free pair we first remove the phases
in $J$ that observe $B_{\ell^4}(e)$. There are only polylogarithmically
many. By enlargement on their joint observations and $|e^{ix}-1|\le |x|$,
this changes each term of the difference in \eqref{su18} by at most
$h R^{o(1)}F(u)$ after penalty. The inverse phases have modulus one, so
we can include them in the enlarged test. The remaining weight observes
only the exterior of this ball in $J$.

For example, suppose the word is $X_\tau D$ and the interval
$I=[t,t+w)$ lies in $J$. With $\mathcal Z$ denoting $Z_u$ after removal
of the local phases, only the proposed replacement observes the count
$N_I$ of base rings on $\tau$ in $I$. Before truncation we have
\[
 \mathcal Z[D(q(t))N_I/w]
   =\frac1w\int_I\mathcal Z[X_\tau(s)D(t)]\,ds .
\]
A history with two such rings contributes twice on the left, once for
each choice of the distinguished ring. On the right the chosen ring
leaves the list of base jumps and becomes a deterministic insertion at
its own time $s$. The indices and matrix entries are unchanged, even
for equal colors. The count on $\tau$ drops by one, but the remaining
weight cannot see that count. Separating $s$ from the ordered times
has Jacobian one.

On a history lost to truncation, $N_I>q_0$, so $r=N_I-1\ge q_0$
other rings remain after the choice of $s$. We may
distinguish any unordered subset of $q_0$ of them, weighting each choice
by $\binom r{q_0}^{-1}$ to count the overflow exactly once for this $s$.
Since only the letter at $s$ carries the normalizing factor $1/w$, the
extra times in increasing order contribute the full simplex volume
$w^{q_0}/q_0!$.

The intervals for the whole word are disjoint even when a bond occurs
repeatedly. Distinguishing one ring per interval thus gives independent
uniform integration times for all letters, with the diagonal fixed at
$t$. For the truncation error it suffices to distinguish the extra
rings in the first overflowing interval. We evaluate both the indicator
of this first overflow and the reciprocal binomial factor on the
\emph{restored} counts. The resulting local weight is bounded by one,
so enlargement applies. Summing over the $k$ possible intervals and
using $w_j\le\Delta$ bounds the penalized error by
\[
 2k\|D\|\, C_N^k (C_N\Delta)^{q_0}F(u)/q_0! .
\]
The factorial comes from integration in time, so this bound remains valid
for complex history weights.

\emph{Recovering the full generator.} For fixed offsets $v_i$ in the
consecutive subintervals of $[0,\Delta]$ or $[-\Delta,0]$, let
$W_z(\mathbf Y)$ denote the trace with the remaining weight and letters
$\mathbf Y=(Y_1,\ldots,Y_k)$ at times $t+zv_i$, $0\le z\le1$, in the
same order and with diagonal fixed. With $H=G+uhQ$ we claim
\[
 W_z(\mathbf Y)-W_0(\mathbf Y)
 =\sum_{i=1}^k v_i\int_0^z
 W_s(Y_1,\ldots,Y_{i-1},[Y_i,H],Y_{i+1},\ldots,Y_k)\,ds .
\]
To see why the full generator enters despite the observations, consider
cylinder weights depending on fixed-time indices and interval counts.
The indices insert diagonal projections, while Fourier inversion of the
count indicators puts piecewise constant phases on the corresponding
base matrices. In $J$ all these changes to the generator are exterior to
the ball. They commute with each moving letter and hence drop out when
we differentiate the ordered product between crossings. The same
commutation gives matching values across exterior insertions. At zero
the limiting chronological order fixes the product.

For fixed insertions, absolute convergence makes both sides of the
integrated identity finite complex measures on observation histories,
also after integration in time. Agreement on cylinders extends by the
monotone class theorem, with measurability in the time variables following
by the same bounded convergence argument. This permits the full remaining
weight, including observations in other windows. Endpoints and coincident
offsets have measure zero. As long as the new supports stay in the
unobserved ball, iteration through order $d+1$ therefore gives Taylor's
formula with integral remainder.

To bound that remainder, each term of the full generator has radius
$O(\ell^2)$ and at most $C\ell^6$ sites.
The sum of absolute norms of terms incident on a site is bounded by $C+C\ell^6 h R^{o(1)}=O(1)$,
splitting the base diagonal into bond terms.
At derivative order $j\le d+1$ the union of letter supports in each product of the expansion uses at
most $C(k+j)\ell^6$ sites and lies in $B_{\ell^4}(e)$.
Summing over the choice of letter, the meeting generator terms and both products in a commutator costs
at most $C(k+j)^2\ell^6$ times the previous product norm bound, in addition to $\Delta$.
All insertions together cost only polylogarithmically many sites. For a
bound by $F(u)$ we include the inverse product of the removed phases
in the test. It has modulus one and adds only their local observations.
Thus the penalized remainder is at most
\[
2\|D\| C_N^k (C\ell^{10}\Delta)^{d+1}F(u)
\]
even without the Taylor factorial. The offsets have the same uniform law
at every node before multiplication by $z_j$. We can therefore extrapolate
a single polynomial, whose constant term is the simultaneous word with
its diagonal at $t$. After summation over words and nodes and integration
over $J$, the truncation and Taylor remainders together are at most
$R^{-10}F(u)$ for large $R$. The cost of restoring the local phases is
then the error allowed in \eqref{su18}.
\end{proof}

\section{Direction coordinates from two-color compressions}\label{sec:charts}
The compression of $\diag(1,1,-2)$ to the first two colors has zero
traceless part. A single pair can therefore miss a direction altogether,
but several pairs in rotated bases detect every tangent direction.
The remaining difficulty is to express coordinate differences through
the currents of Section~\ref{sec:currents} even along paths where some
local projections vanish.

\subsection{Recovering a matrix direction}\label{sec:tangent}
Let $a$ be any unit direction in $\mathcal H$, with no restriction on its
eigenvalue multiplicities. For each compression $p$ with $p(a)\ne0$, let
$b=p(a)/|p(a)|$. Near this direction the following chart is homogeneous
of degree zero,
\[
g_b(U)=\frac{U-(b\cdot U)b}{|U|+b\cdot U}.
\]

\begin{lemma}[Separation of tangents]\label{lem:tangent}
The differentials at $a$ of $g_b\circ p$ separate the tangent space $a^\perp$.
\end{lemma}
\begin{proof}
If $H$ is in their common kernel then $p(H)$ is parallel to $p(a)$ for every such pair, so the two
compressed matrices commute.
In an eigenbasis of $a$, the pairs of distinct eigenvalues force $H$ to be block diagonal.
After diagonalizing $H$ within these blocks, let $a_i,h_i$ be the two
diagonals. On any triple for which the $a_i$ are not all equal we consider
the compression to the span of $(1,1,1)/\sqrt3$ and
$(1,\omega,\omega^2)/\sqrt3$, where $\omega=e^{2\pi i/3}$.

The off-diagonal Fourier coefficient of $a$ is nonzero. That of $H$ is
a real multiple of it, and the real and imaginary parts of this Fourier
functional span the two contrasts on the triple. Thus the points
$(a_i,h_i)$ on the triple are collinear. Two indices with distinct
$a_i$ determine the line for every remaining index, so $H$ is affine
in $a$. The trace condition removes the constant term and tangency
removes the multiple of $a$.
\end{proof}

By finite dimensionality, finitely many compressions suffice. Composing
their chart values with a linear left inverse of the combined tangent
derivative gives a map $g^a$ into $a^\perp$, homogeneous of degree zero
for positive scalings, vanishing at $a$ and with identity tangent derivative
there. The same list works for nearby centers after recentering and
recomputing the left inverse.
Compactness and the inverse function theorem in finitely many orthonormal frames give uniform bounds
on list size, left inverses and two derivatives, and a uniform positive lower bound on the selected
$|p(a)|$.

The inverse $n^a$ on unit directions exists on uniform neighborhoods with $\|Dn^a\|\le2$.
Since derivatives at the centers are isometries with bounded first variation,
$\|D(g^a\circ n^{a_*})(v)\|\le1+C\vartheta$
when the two centers and $n^{a_*}(v)$ are pairwise within $5\vartheta$.

We call a matrix safe for $a$ if its length lies in $[\mu,M_0]$,
$\mu=r_0/2$, and its direction is within $d_0$ of $a$. For sufficiently
small $d_0$, one fixed positive rescaling puts every selected projection
of a safe matrix at length between some uniform $\mu'>0$ and $3/2$ and
direction in an arbitrarily small cap about $b$. The rescaled projections
of all matrices of length at most $M_0$ have length at most $3/2$.

\subsection{Coordinates on arrays}\label{sec:array}
At a vertex where the compressed average vanishes, its direction is
undefined. A path comparing two averages may nevertheless go through
that vertex. We weight a whole coordinate slab by a product of
polynomials, one factor per vertex. Along a step of the path two of
these factors cancel the two possibly singular denominators. The
number of slabs matters for a different reason. Each family has order
$n_s$ slabs, and each unsafe vertex spoils at most one of them. When there
are at most $k_s=o(n_s)$ unsafe vertices, the remaining slabs keep the
normalizing sum away from zero.

The mesh $b_s$ keeps individual steps within the range of the currents,
while $D_s$ sets the spatial extent of the array. For $\ell_s=\log s$ let
\[
 b_s=[\ell_s^{.96}]_2,\quad n_s=[\ell_s^{.68}]_2,\quad
 D_s=b_s n_s,\quad k_s=\lceil\ell_s^{.50}\rceil,\quad H_s=\exp(\ell_s^{.58}).
\]
We call the array $U_\gamma=u_{b_s}(z+b_s\gamma)$, $|\gamma|_\infty\le2n_s$,
about $z$ admissible when at most $k_s$ of its vertices are unsafe.

\begin{samepage}
\begin{lemma}[Coordinates across scales]\label{lem:coord}
There is a real $(d-1)$-component function $\Phi_s^a(z)$ of the array with norm and Lipschitz constant at
most $H_s$ in the maximum vector norm.
On an all-safe array it equals the mean of $g^a(U_\gamma)$ over $|\gamma|_\infty\le\lfloor
n_s/8\rfloor$ up to $O(n_s^{-100})$.
For $s'\le s$, $b_{s'}\ge b_s/2$, $n_{s'}\ge n_s/2$, and $|z-z'|_\infty\le1$, the difference
$\Phi_s^a(z)-\Phi_{s'}^a(z')$ on two admissible arrays agrees componentwise with a globally defined sum of
the type \eqref{su14}, with total coefficient mass at most $H_s$, supported in $B_{C\ell_s^2}(z)$ and
using paths of length at most $C b_s$.
It is enough to consider large $s$ and $s'$.
\end{lemma}
\end{samepage}
\begin{proof}
It suffices to work with one rescaled projection at a time and then take
the bounded linear combination of Section~\ref{sec:tangent}. In this proof
$U_\gamma,a,g^a,\mu$ denote the projected vector, its chart center,
$g_b$ and $\mu'$, respectively. Safe matrices pass the projected cap test.

For $e$ uniform on the unit circle in $a^\perp$, the vectors $v=a+ie$
and $t=a\times e$ give two identities with complex bilinear products,
\begin{equation}\label{su19}
g^a(U)=\Re\E_e\ t\,\frac{t\cdot U}{v\cdot U},
\qquad
\frac{t\cdot W}{v\cdot W}-\frac{t\cdot U}{v\cdot U}
=\frac{i v\cdot(U\times W)}{(v\cdot U)(v\cdot W)}
\end{equation}
valid on the positive cap. The second identity follows from $v\times t=iv$.
For the first, writing $U=xa+y f$ with $f$ a transverse unit vector
gives the mean of $xy\sin^2\phi/(x^2+y^2\cos^2\phi)$ in direction $f$.
The substitution $\tan\phi$ in a quadrant evaluates this mean as
$y/(x+\sqrt{x^2+y^2})$, and the perpendicular component cancels by reflection.

\emph{Cancellation on a slab.} For a single step the denominators in
\eqref{su19} have the form $w_1w_2$. A polynomial $p$ with $p(0)=0$
supplies the cancellation
\[
 \frac{p(w_1)p(w_2)}{w_1w_2}
 =\left(\frac{p(w_1)}{w_1}\right)\left(\frac{p(w_2)}{w_2}\right),
\]
where the right side extends polynomially through both zeros. Two
further requirements dictate the choice of $p$. Its product over an
entire safe slab must stay close to one, and the cancellation must
persist under a complex deformation so that a circle average can
recover the common real axis in the current formula.

With $n=n_s$, $k=k_s$ and $I=\{-\lfloor n/8\rfloor,\ldots,\lfloor n/8\rfloor\}$,
we introduce the following deformation of the arguments for $|\eta|\le1$,
\[
w_\gamma(\eta)=v\cdot U_\gamma+\eta(\bar v\cdot U_\gamma-c),\qquad c=\mu/8 .
\]
For a safe vector with $x=a\cdot U_\gamma$, choosing $d_0$ small keeps
the argument in a right half-plane throughout the disk, since
\[
 \Re w_\gamma\ge x-\sqrt{(x-c)^2+(e\cdot U_\gamma)^2}>c/2 .
\]
Even at unsafe vertices the modulus is below four. We leave some room
for perturbations by working on $|w|\le5$, where we require approximation
to one only for $\Re w\ge c/3$. On this smaller set a sufficiently large
fixed $D$ gives $|1-w/D|\le r<1$, so
$p_n(w)=1-(1-w/D)^{\lceil C\log n\rceil}$ satisfies $|1-p_n|\le n^{-240}$
for large fixed $C$. On the full disk the geometric sum bounds both
$|p_n(w)|$ and $|p_n(w)/w|$ after cancellation by $n^K$ for fixed $K$.

For each of the two slab families $\gamma_1=i$ and $\gamma_2=i$,
$i\in I$, let $X_i$ be the product of $p_n(w_\gamma)$ over the entire
slab in the array. If the $X_i$ were indicators, selecting the first
successful slab in a uniform ordering would give equal weight to all
successful slabs. We use the same polynomial expression for complex
$X_i$. In each family, averaging over uniform orderings of \emph{all} indices
in $I$, we set
\[
 N_i=\E_{\rm order}\ X_i\prod_{j\text{ preceding }i}(1-X_j),
 \qquad W_i=N_i/Z_{\rm slab},\qquad
 Z_{\rm slab}=\sum_i N_i .
\]
For every ordering the sum telescopes, so
\[
 Z_{\rm slab}=1-\prod_{i\in I}(1-X_i).
\]
Suppose all arguments have modulus at most five and all but at most $k$
lie in the indicated right half-disk. A slab with no exceptions has
$|1-X_i|\le n^{-230}$, whereas a slab with $q\ge1$ exceptions has
$1+|X_i|\le n^{(K+2)q}$. In either family each exceptional vertex
affects at most one slab. Since $k=o(n)$ and $|I|\asymp n$, the decay of
the product over unaffected slabs outweighs any growth on the others,
\[
 |1-Z_{\rm slab}|\le n^{-230(|I|-k)+(K+2)k}\le n^{-200}.
\]
Consequently $|W_i|\le n^{C'(k+1)}$. The numerator of $W_i$ contains
$X_i$ in every ordering, so division by one or two distinct arguments
of its own slab extends holomorphically through zero with the same
form of bound.

These estimates hold on fixed polydiscs about the arguments at $\eta=0$ of admissible arrays, since
safe arguments there have real part above $c/2$.

The weights $w^*_\gamma=W^{(1)}_{\gamma_1}W^{(2)}_{\gamma_2}/|I|$ on $I^3$
sum to one. On admissible arrays we define
\[
\Phi_s^a(z)=\Re\E_e\ t\sum_{\gamma\in I^3}
 \frac{w^*_\gamma}{w_\gamma(0)}\,t\cdot U_\gamma ,
\]
evaluating the weights at $\eta=0$ with the canceled factors.
On this set both the component bounds and the Lipschitz constants are
at most $\exp(O((k+1)\log n))$. For nearby arrays we use Cauchy's
derivative bound on the polydiscs, summed over $O(n^3)$ arguments.
At separations bounded below the norm estimate suffices. For each
real component, taking the infimum over admissible arrays of its value
there plus the Lipschitz constant times the distance gives an extension
to all arrays. Clipping to the original uniform bound preserves the
Lipschitz constant.

The choice of $H_s$ allows these bounds since $(k+1)\log n=o(\ell_s^{.58})$.
On all-safe arrays only the first index in a random ordering contributes
up to $O(n^{-230})$ to each $N_i$, so $W_i=1/|I|+O(n^{-220})$. Averaging
\eqref{su19} now gives the claimed approximation.

\emph{Connecting two arrays.} Multiplying each average by the sum of the
other's weights reduces their difference to pairs of central vertices.
A path between such vertices can use the first-coordinate slab of the
first vertex and the second-coordinate slab of the second. Their physical
planes meet along a line. We take the point on this line with third
coordinate $z_3$ and round its free coordinates in each slab to the nearest
grid point. Both rounded points lie in their arrays since the central
offsets are at most $D_s/8$ and $D_{s'}\ge D_s/4$. Simple coordinate paths in the two slabs and the link between the
rounded points suffice (each individual lattice swap path realizing a
current has length $O(b_s)$). The link has maximum-norm length at most
$b_s+1$; the two mesh widths differ by at most a factor of two, as do
the two grid radii in mesh units, so their physical radii differ by at
most a factor of four.

Telescoping \eqref{su19} along the path gives $iv\cdot(U\times W)$ at
each step, up to sign and the exterior $t$. Its coefficient is the product
of the two weights divided by the two step arguments. On an internal step
one slab weight cancels both denominators, while on the link each weight
cancels one. Even if two physical blocks coincide, their arguments in the
two arrays remain separate variables until cancellation. Perturbation
within the half-disk constraints therefore extends the identity for
nonzero arguments by continuity through zeros.

\emph{A common real axis.} With $\Psi(w(\eta))$ denoting the canceled
coefficient from both arrays, the bound for $Z_{\rm slab}$ makes
$(v+\eta\bar v)\Psi(w(\eta))$ holomorphic on a neighborhood of the closed
unit disk for admissible data. We can thus recover its value at zero
by averaging over the circle. For $\eta=e^{2i\phi}$ we have
\[
v+\eta\bar v=2e^{i\phi}\xi,\qquad
w_\gamma(\eta)=2e^{i\phi}\xi\cdot U_\gamma-ce^{2i\phi},\qquad
\xi=a\cos\phi+e\sin\phi .
\]
The resulting real multiplier depends only on projections on the common
real axis $\xi$. To define it globally we give it value zero whenever
the half-disk and modulus tests allowing $k_s,k_{s'}$ exceptions fail,
using only the displayed complex arguments at that angle. The canceled
estimates bound it by $\exp(O((k_s+1)\log n_s))$. Expanding the cross
products by \eqref{su4} and omitting zero terms costs no coefficient mass,
since the blocks are averaged. The two blocks of each step have pairwise
site distances at most $C b_s$.

The number of steps and vertices is polynomial in $\ell_s$, so the coefficient
bound fits in $H_s$ for large $s$, even after the finitely many linear
combinations. All labels for the same chart can share $e,\phi$.
\end{proof}

There are two uses of these coordinates. In large spatial averages we use
$\widetilde\Phi_s^a$, the metric projection of $\Phi_s^a$ onto the ball of
radius two. This projection is nonexpansive and changes nothing on all-safe
arrays at large widths. The current identity, however, holds for $\Phi_s^a$
itself. We shall estimate their difference after summation by parts.

\section{Directional order across scales}\label{sec:scales}
If unit vectors lie within distance $\sigma$ of a common direction, their
projections onto it are at least $1-\sigma^2/2$. A geometric decrease in
the directional error therefore makes the loss of length summable. The
difficulty is to obtain this decrease when the lengths vary. In the
direction of a sum, longer vectors count more, whereas the spatial mean
of the chart coordinates gives each vector the same weight. A uniform
lower bound $\mu$ on the lengths lets us subtract the common weight $\mu$
from the centered error. Only the excess weight can contribute to first
order, and its share is strictly less than one.

To use this gain in a parent cell we must allow some of its subcells to
fail. The error in a spatial average depends on the volume we discard.
The error in a sum of currents depends also on the boundary we create.
Across the multiscale induction below, the four ingredients interact in
order: the bottom widths supply polarized averages, the deterministic
mask preserves paths to a common reference while controlling their
boundary, the tilt bounds the remaining signed differences, and
subtracting the common lower weight $\mu$ makes the angular contraction
strict.

\subsection{Good cells and the induction step}\label{sec:regular}
The contraction factor and the lengths it preserves are related as follows.
With $m_{-1}=(1-3\delta)r_0$ and $q=1-\mu/(2M_0)$, let
\[
\sigma_j=\sigma_0 q^j,\qquad
m_j=m_{-1}-20M_0\sum_{i=0}^j \sigma_i^2,\qquad \sigma_{-1}=\sigma_0 .
\]
The margin between $1-\mu/M_0$ and $q$ accommodates both a change of chart
and the quadratic error. We first take $\vartheta<d_0/100$ small enough
that $(1+C\vartheta)(1-\mu/M_0)<q$ and use a finite $\vartheta/20$-net of
chart centers with orthonormal frames. We then take $\sigma_0$ small enough
that $1000\sigma_0<\vartheta$, $m_j\ge(1-4\delta)r_0>\mu$ and the quadratic
errors in Section~\ref{sec:signed} fit the strict margin.

Comparisons between neighboring widths accumulate along dyadic chains.
For this reason we use a summable tolerance $\tau_s$, a smaller allowance
$e_s$ for perturbing records, and a direct comparison with the coarser
grid of mesh $r_c(s)$ within the cell. In formulas,
\[
\tau_s=(\log s)^{-4},\quad e_s=(\log s)^{-8},\quad
r_c(s)=s/[(\log s)^{1/2}]_2,\quad
V_s^a(t,z)=t^{-3}\sum_{x\in C_t(z)}\widetilde\Phi_s^a(x).
\]
A cell $(s,z_0)$ of index $j\ge0$ fails as soon as a length is below its
threshold. Otherwise $\nu_t(z)=u_t(z)/|u_t(z)|$ is defined. We say that
the cell has \emph{regular success} when the following inequalities hold
on its parameter set,
\begin{equation}\label{su20}
\begin{aligned}
|u_t(z)|&\ge m_j,\qquad \operatorname{diam}\{\nu_t(z)\}\le30\sigma_j,\\
|g^a(u_t(z))-V_s^a(t,z)|&\le\sigma_j,\qquad
\operatorname{diam}\{V_s^a(t,z)\}\le\tau_s,\\
|V_s^a(t,z)-V_{s'}^a(t,z)|&\le\tau_s \quad(s'=s/2,\ r_c(s)).
\end{aligned}
\end{equation}
The chart inequalities apply to every net point within $\vartheta$ of some
parameter direction. Once the diameter test passes, all the indicated
charts are defined. For \emph{buffered success} each scalar bound is relaxed
by $e_s$ and charts are required within $\vartheta/2$. The same relaxation
applies to seed length and diameter, with the length test again coming first.

Later we tilt the law using distances to the set of successful data.
All the $u_t$ and $V$ in \eqref{su20}, including every chart, depend on
records within $Cs$. A record affects $O(D_s^3)$ array centers, each
parameter cube has volume at least $s^3/8$, and Lemma~\ref{lem:coord}
gives Lipschitz constant $H_s$. Thus one record changes the data by at
most $s^{-3}H_s^2$ for large $s$.

An improvement at width $s$ uses estimates down to width $b_s/2$.
For large dyadic $s_0$ and then dyadic $s_*>s_0$ with $b_{s_*}/2\ge s_0$,
the number of improvements is given by
\[
 j(s)=1+j(b_s/2)\quad(s>s_*),\qquad j(s)=0\quad(s\le s_*).
\]
The index is nondecreasing and tends to infinity, but slowly enough that
the accumulated comparison errors will be $o(\sigma_{j(R)}^2)$. More precisely,
uniformly for $R$ large and $\ell=\log R$,
\begin{equation}\label{su21}
\sigma_{j(R)}^{-2}\le C(\log\ell)^{1/2}.
\end{equation}
Indeed, for $s_0$ large enough that $\log(b_s/2)\le q^4\log s$ for all
$s\ge s_0$, induction gives $q^{-2j(s)}\le(\log s/\log s_0)^{1/2}$ on that range.
One more application at $b_R/2$ gives \eqref{su21} for positive index,
and the bound is immediate at index zero.

\begin{proposition}[Simultaneous directional order]\label{prop:order}
There is a fixed $K_0$ such that for $\beta\ge s_*^2$ and every disjoint family of $k$ cells of dyadic width
$R\ge s_0$ with torus side $L\ge K_0(R+s_*)$,
\begin{equation}\label{su22}
\mathbb P(\text{all fail regular success})\le e^{-k R^\kappa}.
\end{equation}
\end{proposition}

We take $K_0$ larger than $10^6$ and all neighborhood constants in the
surface and seed bounds and the grid lifts. For $k$ disjoint parents of
width $R$ write $b=b_R$, $\tau=\tau_R$, $j=j(R)$ and $\ell=\log R$.
At each parent anchor $z_0$ we align nested grids in
$Q_i=z_0+[-iR,iR)^3$ on lattice points, using all dyadic subcells in
$Q_{64}$ of widths $b/2\le s\le R/2$. Let $h_0$ be the smallest dyadic
width at least $R^{.40}$. Horizontal paths will use the meshes from
$r_f=R/[\ell^8]_2$ to $r_c=r_c(R)$.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}l@{\qquad}l@{}}
\hline
\textbf{Parameter} & \textbf{Role in the comparison} \\
\hline
$b_R/2,\ b_R$ & Lengths and directions at the bottom of each chain \\
$D_R=b_Rn_R$ & Extent of an array and clearance around its center \\
$h_0\asymp R^{.40}$ & First width at which we prescribe the failed cells \\
$r_f\asymp R/\ell^8$ & Fine grid for the mask and the start of the paths \\
$r_c\asymp R/\sqrt{\ell}$ & Coarse component containing the common reference \\
$R$ & Angular contraction and length bound for the parent \\
\hline
$n_0=R/r_c$ & Number of coarse cells across the parent \\
$P_0=\ell^{3.8}$ & Threshold scale for horizontal steps below $r_c$ \\
\hline
\end{tabular}
\end{center}

Under the original law we count failures to select parents and list
the failed cells from $h_0$ through $r_c$. Each list determines which
cells to mask and how to reach the reference from the remaining cells.
Allowing longer paths reduces the perimeter of the mask but increases
the accumulated error in direction. The choice of $P_0$ will make both
errors small enough. The pressure estimate for a given list tilts the
law while keeping this geometry fixed. Below $h_0$ we will need expected
counts under the tilt, including counts on the prescribed boundary.

\emph{Restricted induction hypothesis.} The seed estimate is available
only for sufficiently large families. At each dyadic $b/2\le s\le R/2$
we therefore assume that for any disjoint list of $m\ge k(R/s)^\lambda$
grid cells the probability that all fail their assigned test is at most
$\exp(-m s^\kappa)$. For $j>0$ the tests are all regular. At index zero
we allow either seeds throughout or seeds through a cutoff
$2D_R\le w\le r_f/2$ followed by regular tests of index zero. In both
cases the type is constant on $[r_f,r_c(R)]$. We first deduce \eqref{su22}
at $R$ under this restricted hypothesis, then show how to start the induction.

\subsection{Counting before and after a tilt}\label{sec:counts}
The three exponents from the seed estimate are $\kappa=.94$,
$\lambda=1.12$ and $\alpha=1.20$. We count failures over the whole family
with exponent $\lambda$ and allow the larger exponent $\alpha$ for
individual parents. The difference makes the sum over widths converge
when we select parents. Below $h_0$ it also leaves room for the density
of the tilt.

Let $N_s$ count failed occurrences of width $s$ over all grids, with
multiplicities. A unit is a lattice point in $Q_{32}$ counted separately
for each parent. It is poor if it lies within $50D_R$ of the anchor of a
failed subcell of its own grid at some width $b/2\le s<D_R$. It is exceptional
if at any one such width the number of these anchors exceeds $C_4\ell/s^\kappa$.

\begin{lemma}[Failure counts]\label{lem:counts}
Outside a set of probability at most $e^{-3 k R^\kappa}$ we have, for large $R$ and a fixed large $D_0$,
\begin{equation}\label{su23}
\begin{aligned}
N_s&\le D_0 k(R/s)^\lambda &&(D_R\le s\le R/2),\\
\#\mathrm{poor}&\le kR^3 e^{-\ell^{.72}},\qquad
\#\mathrm{exceptional}\le k R^{1.90}.
\end{aligned}
\end{equation}
For a predetermined subfamily of $k'\ge k/2$ parents, under any law of density at most $\exp(C k'
R^{.96}\ell^4)$ relative to the original joint law,
\begin{equation}\label{su24}
\begin{aligned}
\E' N_s&\le C k'(R/s)^\alpha &&(D_R\le s<R^{.40}),\\
\E'\#\mathrm{exceptional}&\le C k' R^{1.90},\\
\E'\#\{\text{poor occurrences on }U\}&\le C k' R^i e^{-\ell^{.72}} &&(i=2,3)
\end{aligned}
\end{equation}
where counts are now on the subfamily and $U$ is any prescribed list of at most $C k'R^i$ units of
bounded multiplicity, independent of records.
Only dyadic widths are counted.
\end{lemma}
\begin{proof}
At a single width the intersection graph has bounded degree, since
disjointness bounds the number of parent anchors within $200R$ of a
point. Thus a fraction $1/C_3$ of the occurrences can be chosen disjoint.
If the first bound in \eqref{su23} fails for sufficiently large $D_0$,
there are $m=\lceil10k(R/s)^\lambda\rceil$ disjoint failures. Among at
most $Ck(R/s)^3$ candidates their selection costs $O(m\ell)$ in the
logarithm, by the binomial bound. This is $o(ms^\kappa)$ because
$s\ge D_R$ and $(.96+.68)\kappa>1$. The inequality
$ms^\kappa\ge10 kR^\kappa$ leaves room to sum over widths.

For the tilted count in \eqref{su24}, replacing $k,\lambda$ by
$k',\alpha$ still gives eligible lists. Since $s<h_0$ means
$s<R^{.40}$ on the dyadic grid, we now have
\[
 ms^\kappa\ge c k' R^{\alpha-.40(\alpha-\kappa)}
             = c k' R^{1.096}.
\]
This power exceeds $.96$, so the tail absorbs both the density and the
maximal count.

If there are more than $k'R^i e^{-\ell^{.72}}$ poor occurrences on $U$,
one width supplies at least this threshold divided by $C\log\ell$.
Since each failed cell supplies at most $C D_R^3$ units, packing gives
$\lceil k'R^i e^{-\ell^{.72}}\ell^{-C_5}\rceil$ disjoint failures among
at most $Ck'R^i\ell^{C_5}$ candidates for fixed large $C_5$.
The log cost per choice is at most $\ell^{.72}+O(\log\ell)$ against
$(b/2)^\kappa\ge c\ell^{.9024}$, giving a tail at most
$\exp(-k'R^{i-.05})$. The case $i=3$, $k'=k$ gives the estimate in \eqref{su23}.

For exceptional units we can require many failures at a common width.
Above $k'R^{1.90}$ such units, one offending width admits a packing of
$m_0=\lceil k'R^{1.90}\ell^{-C_6}\rceil$ units separated by more than
$200D_R$, for fixed large $C_6$. Each has at least
$r_s=\lfloor C_4\ell/s^\kappa\rfloor+1$ failed witnesses, from which greedy
selection gives at least $m_0 r_s/C_3$ disjoint failures in all.
The logarithmic costs are at most $6m_0\ell$ for units and
$O(m_0r_s\log\ell)$ for witnesses. With $C_4>30C_3$ and $s^\kappa\gg\log\ell$
the tail after summing widths is at most $\exp(-k'R^{1.85})$.

For large $R$ both lists of small cells have size above
$2k'(R/s)^\lambda$, so the restricted hypothesis applies. Even after
multiplication by the density bound and the largest possible count
($k'$ times a polynomial in $R$), the two tails give negligible
contributions to the expectations in \eqref{su24}.
\end{proof}

At a nonexceptional unit the number of array vertices of spacing at least $b/2$ within $5D_R$ whose
locations belong to failed cells at these small scales is bounded by
\begin{equation}\label{su25}
C\sum_{b/2\le s\le(C_4\ell)^{1/\kappa}}
 (\ell/s^\kappa)(1+s/b)^3
 \le C'(\ell b^{-\kappa}+\ell^{3/\kappa}/b^3)=o(\ell^{.50}).
\end{equation}
Indeed, even one such failure requires $s^\kappa\le C_4\ell$.
The little-oh in \eqref{su25} leaves fewer unsafe vertices than the
allowance $k_s$ in the arrays at the comparison widths.

To select parents we divide the failure count at each width $s\ge D_R$
by $(R/s)^\alpha$. On \eqref{su23} the sum of these ratios over all
parents and widths is $O(k)$ because
$\sum_{i\ge1}2^{-i(\alpha-\lambda)}<\infty$. Hence for a sufficiently
large $D$, all but at most $k/16$ parents have at most $D(R/s)^\alpha$
failures at every such width. For each of the two unit counts, at most
$k/16$ parents exceed 16 times the corresponding bound in \eqref{su23}
divided by $k$. At least $k/2$ parents satisfy all three individual bounds.

\subsection{A mask with small perimeter}\label{sec:mask}
Removing scattered sites one by one can create a boundary comparable
with the deleted volume. The current estimate allows only a boundary
of order $R^2$ with a logarithmic saving. For each selected parent we
mark every failed grid cell from $h_0$ through $r_c$. By the individual
bounds the logarithm of the number of possible lists per parent is at
most $O_D(\ell R^{.60\alpha})=o(R^\kappa)$. We can therefore sum over
the lists after estimating the currents for each fixed list.

\begin{lemma}[Mask and reference paths]\label{lem:mask}
The marked list alone determines a mask $\Xi$ with
\begin{equation}\label{su26}
|\Xi|\le C_D R^3\ell^{-4.2},\qquad
\operatorname{Per}(\Xi;Q_{32})\le C_D R^2\ell^{-4.2}.
\end{equation}
Perimeter counts nearest-neighbor unit edges with exactly one masked endpoint.
Every point within $5D_R$ of an unmasked unit in $Q_{16}$ has unmarked ancestors from $h_0$ to $r_f$ and
a path of length $O((\ell^{3.8}+(R/r_c)^3+1)\log\ell)$ from its $r_f$-cell to a common reference,
using unmarked cells at widths $r_f$ through $r_c$.
\end{lemma}
\begin{proof}
In a cubic grid of side $m$ a set of fraction $v\le1/2$ has at least
$v m^2$ boundary edges inside the grid. Indeed, two independent uniform
points differ in membership with probability at least $v$, and the path
joining them in coordinate order uses any given edge with probability
at most $m^{-2}$.
On the $r_c$-grid in $Q_{64}$ the unmarked components have at most
$6D n_0^\alpha$ boundary edges in total. The grid inequality therefore
bounds the fraction of the grid in components of size at most half by
$O_D(n_0^{\alpha-2})=o(1)$. The marked fraction is $O_D(n_0^{\alpha-3})$,
so a single component occupies more than half the grid. We use its
lexicographically first cell as reference. Erasing loops leaves paths
to this cell within the component of length at most $(128n_0)^3$.

A fine cell whose parent is marked may still reach the reference. For
instance, a single horizontal step across the face of its parent may
let it ascend on the other side. We measure the cost of these detours
on the unmarked cells between $r_f$ and $r_c$. Parent--child steps cost
zero, and face-neighbor steps cost one except at $r_c$, where they are
free. Let $d(C)$ be the minimum cost to the reference, possibly infinite.
For a threshold $t$ uniform on $[P_0,2P_0]$ we mask
marked $r_f$-cells and those with cost greater than $t$. A surviving
fine cell has a simple path with at most $2P_0$ paid steps and
$(128n_0)^3$ coarse horizontal steps. Between horizontal steps, nested
inclusion permits at most twice the number of levels in vertical steps.
There are $O(\log\ell)$ levels, giving the asserted path length.

For the perimeter estimate we assign each unmarked fine cell its highest
ancestor reachable by unmarked parent steps. The ancestor has the same
cost and is either coarse or a child of a marked cell. Across an interface
of distinct costs the two assigned ancestors cannot both be coarse.
The interface lies on a noncoarse assigned boundary. In the nested case
it lies on the smaller boundary, since a cell assigned to the larger
cannot ascend past the smaller's marked parent.
Thus the number of unit edges between distinct unmarked costs is at most
\[
 CD\sum_{r_f<s\le r_c}s^2(R/s)^\alpha\le C_D R^2 n_0^{-(2-\alpha)} .
\]
Adjacent unmarked cells of finite cost differ in cost by at most one,
so the chance that the threshold separates them is at most $1/P_0$.
A cell of infinite cost cannot neighbor one of finite cost. The expected
perimeter is therefore at most the last display divided by $P_0$, plus
$C_D R^2(R/r_f)^{-(2-\alpha)}$ for marked fine cells. The smallest
minimizing threshold fixes the cut deterministically. Adding the smaller
marked cells down to $h_0$ costs at most the order of the second term
by the same geometric sum. The two logarithmic savings are
$3.8+.5(2-\alpha)=4.2$ and $8(2-\alpha)=6.4$. The first exceeds the
power four in $\tau$ even though $P_0\log\ell=o(\ell^4)$, as needed
for transport along the surviving paths.

The resulting set has volume fraction $o(1)$ since a unit in the coarse
reference component with no smaller marked ancestor is retained, and the sum of marked volume
fractions below $r_c$ is $O_D(n_0^{-(3-\alpha)})$.
The cubic grid inequality now bounds its volume by $CR$ times its perimeter inside $Q_{64}$.
Thickening by one layer of $h_0$-cells, including corner contacts, preserves
both bounds up to constants. Each added cell is within three face steps of
an old boundary face of area $h_0^2$, and each face accounts for boundedly
many cells. Since $h_0\gg D_R$, this gives the claimed $5D_R$ clearance.
Only the interior $Q_{32}$ is used in \eqref{su26}.
\end{proof}

\subsection{Following directions along surviving chains}\label{sec:chains}
The mask gives paths of cells. We need to transport a direction along
them in one chart, since changing charts at every step could amplify
small errors. A prescription consists of the marked list, success of
the unmarked cells at all listed widths, and a net center $a_*$ within
$\vartheta/20$ of the direction at the reference anchor at width $r_c$.
The buffered prescription uses buffered success and distance $\vartheta/10$.
Only the cells on the chains in question, including the reference, will
need to satisfy it.

In a regular cell the coordinates are $V_s^{a_*}$, and at the parameters of
a seed they are $g^{a_*}(u_t(z))$, used only in the positive cap. Let $A_*$
be the coordinate at the reference anchor. For an unmasked unit in $Q_{16}$
and a lattice point $y$ within $5D_R$, the chain first ascends through
ancestors of the grid cell containing $y$, then follows the path from
its $r_f$-cell to the reference.

We retain the unit if it lies farther than $10D_R$ from every point of
every failed cell at widths $D_R\le s<h_0$. At smaller widths
$b/2\le s<D_R$ the chain for a particular $y$ is complete if $y$ belongs
to no failed cell there. With the buffered prescription at the listed
widths, a complete chain connects the $b/2$-cell to the reference, and
$y$ itself is a valid parameter anchor in its cells at widths $b/2,b$.

\begin{lemma}[Transport in one chart]\label{lem:transport}
Write $\sigma=\sigma_j$, $\sigma_-=\sigma_{j-1}$.
Under the buffered prescription, for each complete chain at a retained unit,
\begin{equation}\label{su28}
|g^{a_*}(u_v(y))-A_*|\le\sigma_-+o(\sigma^2),\quad
 |u_v(y)|\ge\mu\quad(v=b/2,b),\qquad
 |u_{b/2}(y)|\ge m_{j-1}-o(\sigma^2).
\end{equation}
In the all-seed case the first error is $o(\sigma^2)$.
At a nonexceptional retained unit the arrays of widths $R,R/2,r_c(R)$ are admissible for every
$|a-a_*|\le3\vartheta$ and all-safe unless the unit is poor.
\end{lemma}
\begin{proof}
As long as the chain stays in the chart about $a_*$, the coordinate
variation within one cell is at most $2\tau_s$ for sufficiently large
$s$ by \eqref{su20} or the seed diameter bound. Adjacent cells share
parameters of their width, and an inclusion step shares parameters of
the smaller width. Two regular cells agree there up to $\tau_{2s}+e_{2s}$
by the scale test, two seeds agree exactly, and a transition between
types costs at most $\sigma_0+e_{2s}$. There is at most one transition
because the coarse paths have constant type. Along the initial ascent
each width occurs once. On the rest of the path each step costs at most
$C\tau_{r_f}$, so apart from the possible transition the total error is at most
\begin{equation}\label{su27}
C\sum_{s\ge b/2\ {\rm dyadic}}\tau_s+
 C(P_0+n_0^3+1)\log\ell\ \tau_{r_f}
 \le C'((\log b)^{-3}+\ell^{-.2}\log\ell)=o(\sigma_j^2)
\end{equation}
by \eqref{su21}, since $n_0^3=O(\ell^{1.5})$ and $P_0=\ell^{3.8}$.

This estimate also keeps the chain in the chart. Starting at the reference,
suppose a shared actual direction first goes beyond $\vartheta/3$ from
$a_*$. Up to that step, the incoming direction requires
the next cell to use the same chart, and its diameter bound keeps all
its directions in the positive cap. The actual chart value at either
endpoint of a regular cell differs from its coordinate by at most
$\sigma_0+e_s$. Together with the possible single transition and
\eqref{su27}, the 2-Lipschitz inverse thus keeps every actual direction
within $\vartheta/5$ of $a_*$ by the choice of $\sigma_0$. This excludes
the proposed departure.

For $j>0$ the bottom index is $j-1$ at $b/2$ and at least that at $b$, and there is no transition.
For $j=0$ the bottom is a seed with $m_{\rm seed}>m_{-1}$, so only the possible transition contributes
$\sigma_-$.

For $s'=R,R/2,r_c(R)$ the logarithmic definitions give
$b_{s'}\in\{b/2,b\}$ and $n_{s'}\in\{n_R/2,n_R\}$ for large $R$.
At a retained unit every vertex with a complete chain is safe for all
$|a-a_*|\le3\vartheta$ by \eqref{su28}. If the unit is nonexceptional,
\eqref{su25} bounds the number of remaining vertices by the allowance
for admissibility in each of the three arrays. If it is not poor, every
chain is complete. The argument applies separately at either endpoint
of a retained edge and uses no bound on the total number of failures
after changing the records.
\end{proof}

\subsection{A failed parent supplies a signed test}\label{sec:signed}
We return to the original successful prescription and individual bounds
from \eqref{su23}. If the parent fails, we need a test whose sign can be
chosen from a fixed finite set of directions. The length and direction
tests will follow from the chart comparisons, leaving only differences
of spatial averages to test. Below $E_t$ denotes the uniform spatial
mean over a parameter cube, with the anchor understood.

\begin{lemma}[Signed witness]\label{lem:signed}
Every individually controlled failed parent supplies a signed unit projection $Y\ge\tau/3$ of either a
difference of two $V_R^a$ averages or a difference $V_R^a(t,z)-V_{s'}^a(t,z)$ with $s'=R/2,r_c(R)$.
The chart center is within $3\vartheta$ of the prescribed $a_*$.
The number of choices of tests per parent is polynomial in $R$.
\end{lemma}
\begin{proof}
For this averaging argument we also discard poor and exceptional units.
Together with the mask and the exclusions at $D_R\le s<h_0$ these occupy
$o(R^3\tau)$ sites. Indeed the exclusions in that range cost at most
\[
C_D\sum_{D_R\le s<h_0}s^3(R/s)^\alpha
 \le C_D R^\alpha h_0^{3-\alpha}\le C_D R^{1.92},
\]
and the other bounds follow from \eqref{su23} and~\eqref{su26}.

Averaging $u_v(x)$ over the parameter cube for $v=b/2,b$ changes its
direct record average by only $O_N(b/R)$, since the discrepancy is
confined to a boundary layer. The corresponding comparisons are
\begin{equation}\label{su29}
u_t(z)= E_t u_v+o(\sigma^2),\qquad
V_R^a(t,z)= E_t g^a(u_b)+o(\sigma^2) \quad(|a-a_*|\le3\vartheta).
\end{equation}
For the second equality we extend the chart by zero outside a fixed
positive cap containing the safe set. On retained units the all-safe
formula of Section~\ref{sec:array} applies, and averaging its translated
summands costs $O(D_R/R)$. On excluded units the projected coordinate
is bounded. All errors are uniform in the parameters.

Projecting the first equality at $v=b/2$ onto $n^{a_*}(A_*)$, \eqref{su28} and $1-n\cdot
n'=|n-n'|^2/2$ for unit vectors yield
\[
|u_t(z)|\ge m_{j-1}-3M_0\sigma_-^2-o(\sigma^2)\ge m_j.
\]
Also all these directions are within $\vartheta/2$ of $a_*$, since the retained directions are within
$\vartheta/5$ and the excluded fraction vanishes while the lengths are bounded below.
In particular $a_*$ is required in \eqref{su20}, and every required center is within $3\vartheta$ of
it.

If a chart diameter or scale comparison in \eqref{su20} fails, a projection
of the offending difference on a member of a fixed unit $1/2$-net in the
chart space is at least $\tau/3$. There are only polynomially many
parameter pairs and finitely many charts and projection directions.
It remains to show that if all these comparisons pass then the parent
succeeds. For each parameter we first locate $v_*=V_R^{a_*}(t,z)$ relative
to the reference,
\begin{equation}\label{su30}
v_*=A_*+o(\sigma^2).
\end{equation}
If all tests are seeds, \eqref{su29} and the improved bound in
\eqref{su28} give the claim directly. Otherwise the $r_c$-cells are
regular and the scale comparison puts $v_*$ within $\tau$ of
$E_t\widetilde\Phi_{r_c}^{a_*}$. Averaging translates over one more
$r_c$-cube changes this mean by only $O(r_c/R)$ at the boundary and
gives $E_t V_{r_c}^{a_*}(r_c,\cdot)$. On the coarse reference component
the integrand differs from $A_*$ by at most the bound in \eqref{su27}
using just the coarse paths. The complementary fraction is
$O_D(n_0^{\alpha-2})$, so boundedness and \eqref{su21} give \eqref{su30}.

\emph{Contraction.} In the reference chart the coordinates
$Z_*=g^{a_*}(u_b)$ have unweighted mean $E_t Z_*=v_*+o(\sigma^2)$
by \eqref{su29}, whereas the direction of the vector average depends on
the weights $w=|u_b|$. On the retained set we have
$|Z_*-v_*|\le\sigma_-+o(\sigma^2)$ and $\mu\le w\le M_0$.
We can therefore set aside the part of the weighted sum that already
cancels by centering,
\[
 E_t w(Z_*-v_*)=E_t (w-\mu)(Z_*-v_*)+\mu E_t(Z_*-v_*).
\]
The second term is $o(\sigma^2)$, while the first has weight
$0\le w-\mu\le(1-\mu/M_0)w$ on the retained set. Since the excluded
fraction contributes $o(\sigma^2)$ and $E_t w$ stays bounded away
from zero, we obtain
\begin{equation}\label{su31}
\left|\frac{E_t(w Z_*)}{E_t w}-v_*\right|
 \le (1-\mu/M_0)\sigma_-+o(\sigma^2).
\end{equation}
For $F_a=g^a\circ n^{a_*}$, Taylor expansion of $n^{a_*}$ at $v_*$ in \eqref{su29}, followed by
normalization and the chart $g^a$, gives
\[
g^a(u_t(z))=F_a(v_*)+DF_a(v_*)\left(\frac{E_t(w Z_*)}{E_t w}-v_*\right)+O(\sigma_-^2)+o(\sigma^2).
\]
Normalization preserves the first variation because it is tangent to
the unit sphere. In the expansion of $V_R^a(t,z)$ the corresponding
linear term vanishes up to $o(\sigma^2)$ by unweighted centering in
\eqref{su29}, leaving $F_a(v_*)+O(\sigma_-^2)+o(\sigma^2)$. Both
expansions use only the retained data, with bounded errors on the
excluded fraction. Since $\|DF_a(v_*)\|\le1+C\vartheta$ by
Section~\ref{sec:tangent}, the strict margin
$(1+C\vartheta)(1-\mu/M_0)<q$ absorbs the quadratic errors by the
choice of $\sigma_0$. Hence \eqref{su31} gives
$|g^a(u_t(z))-V_R^a(t,z)|\le q\sigma_-\le\sigma_j$.
In the chart at $a_*$ the inverse Lipschitz estimate now bounds the
diameter of the actual directions by $2(2\sigma_j+\tau)\le30\sigma_j$,
completing the parent test.
\end{proof}

\subsection{A tilt with a volume penalty}\label{sec:penalty}
Proposition~\ref{prop:current} applies to a list fixed before the records
are observed. Deleting every poor site after the tilt would introduce a
random boundary into the summation by parts. We therefore prescribe the
mask and the current list first. Poor sites enter only when we estimate
the error on this fixed list.

For a fixed subfamily of $k'\ge k/2$ parents we prescribe their marked
lists satisfying the individual counts, their references and their signed
tests $Y_i$. We write $\mathcal A$ for the event that the prescriptions
hold and $Y_i\ge\tau/3$ for every $i$.

\begin{lemma}[Prescribed tests]\label{lem:tests}
For every such fixed choice, at sufficiently large $R$,
\begin{equation}\label{su32}
\mathbb P(\mathcal A)\le \exp(-k'R^{.95}).
\end{equation}
\end{lemma}
\begin{proof}
A tilt favoring the signed tests might destroy the unmarked paths used
to compare directions. We penalize the volume of cells where even the
buffered conditions fail. This allows a small change in each record
without immediately paying for the whole cell.

For every unmarked cell of listed width $s$ let $a_C$ be the distance in
the maximum data metric to the set satisfying the original inequalities,
divided by $c e_s$ and truncated at one. We set $a_C=1$ if the set is
empty. At the reference the inequalities include the prescribed direction
condition, and for seeds the data consist only of the $u$ averages.
For sufficiently small fixed $c>0$ the score vanishes on success and is
one on buffered failure. Indeed, near success the lengths are bounded
below, normalization and the charts are Lipschitz, and every chart required
by the buffered conditions is required at nearby successful data.
The oscillation per record is at most $s^{-3}H_s^3$.

We want a gain of order $R^{.96}$ per parent while keeping the
expected volume of failures below order $R^2$. A penalty of $R^{-1.02}$
per unit volume leaves exponent $.96+1.02=1.98$ for that volume and
$3-2(1.02)=.96$ for the quadratic oscillation cost in \eqref{su6}.
This leads to the tilt
\begin{equation}\label{su33}
t_*=R^{.96}/\tau,\qquad
K=t_*\sum_i Y_i - R^{-1.02}\sum_C s(C)^3 a_C .
\end{equation}
On $\mathcal A$ all scores vanish and each signed test gains at least
$\tau/3$. If \eqref{su32} fails, restricting the expectation to this event
gives $\log\E e^K\ge k'R^{.96}/4$ for large $R$.
Since $|Y_i|\le4$ and $\E_K K\ge\log\E e^K$,
\begin{equation}\label{su34}
\E_K\sum_iY_i\ge k'\tau/4,\quad
\E_K\sum_C s(C)^3a_C\le 4 k'R^{1.98}\ell^4,\quad
\frac{e^K}{\E e^K}\le \exp(4k'R^{.96}\ell^4).
\end{equation}
There are boundedly many affected cells per width for a change at one site.
Hence \eqref{su33} uses at most $C k' R^3$ sites and has oscillation per record
\[
v\le R^{o(1)}(R^{.96-3}+R^{-1.02})\le R^{-1.02+o(1)} .
\]
By \eqref{su6} and the upper bound $K\le4k't_*$,
\begin{equation}\label{su35}
\int w\,\beta^{-1}D(\nu\Vert\gamma)\le k' R^{.96+o(1)} .
\end{equation}

\emph{The prescribed currents.} For a spatial test we route the difference
of the two uniform parameter measures by a nearest-neighbor flow in
$Q_{16}$. Independent uniform endpoints joined in coordinate order give
that divergence with signed coefficients bounded by $4/R^2$, since each
traversed edge requires two specified coordinates, each with probability
at most $2/R$. A scale test already has individual uniform coefficients
of size at most $8/R^3$ with the prescribed sign.

The fixed mask leaves a spatial test with the edges having both ends
unmasked, and a scale test with the unmasked sites. At a site the two
arrays have the same center. Multiplying the corresponding symbols of
Lemma~\ref{lem:coord} by $R^2$ times the signed coefficients gives a
list $\mathcal L$ of at most $C k' R^3$ labels, with bounded multiplicity
per center. Each label satisfies the hypotheses of \eqref{su15}, with
norm and symbol bounded by $R^{o(1)}$. Since the prescriptions alone
determine $\mathcal L$, we can use the current bound once we show that
\begin{equation}\label{su36}
\E_K\sum_i Y_i
=R^{-2}\E_K\sum_{e\in\mathcal L} D_e+o(k'\tau).
\end{equation}
Deleting masked sites from a scale test costs $C|\Xi|/R^3$ per parent.
For a spatial test, summation by parts on the unmasked units omits
divergence of cost $C|\Xi|/R^3$ and boundary flux of cost
$C\operatorname{Per}(\Xi;Q_{32})/R^2$. Both costs are $O(\ell^{-4.2})$
by \eqref{su26}. The saving over $\tau$ is only $\ell^{-.2}$, so here
we need the bound of two on the projected coordinates, independent of $H_R$.

\emph{Errors on the fixed list.} The same summation by parts for the
projection error $\widetilde\Phi-\Phi$ must precede any classification
of failures under the tilt. On the entire fixed unmasked edge set, the
restricted divergence is bounded by $C/R^3$ plus $C/R^2$ on a prescribed
mask boundary list of at most $C k'R^2$ endpoints. Scale tests use only
$C/R^3$. Deleting poor units first could cost $C/R^2$ at every such unit.

We can now distinguish the units where we must allow the full error,
including the error on incident edges. The width of the failed cell
determines how far its effect can reach.
\begin{itemize}
\item At widths $s\ge r_f$ a buffered failure of an unmarked cell can
interrupt a horizontal path anywhere in the parent. Counting the entire
parent in this case, including failure of the reference direction, costs
at most $C(R/r_f)^3\sum_C s^3 a_C$ units in total.
\item At widths $h_0\le s<r_f$ a buffered failure of an unmarked cell
can affect only the cell and its $10D_R$ neighborhood. These contain at
most $Cs^3a_C$ units since $h_0\gg D_R$.
\item Below the listed widths we count the same neighborhoods of ordinary
failures at $D_R\le s<h_0$, together with all exceptional units.
\end{itemize}

At listed widths only unmarked cells enter these charges. By \eqref{su34}
their expected contribution is at most $k'R^{1.98+o(1)}$ since $R/r_f$
is polylogarithmic. Below $h_0$, \eqref{su24} gives exponents
$\alpha+.40(3-\alpha)=1.92$ for the neighborhoods and $1.90$ for the
exceptional units. Thus even at $CH_R/R^2$ per unit the full charges
cost at most $k'R^{-.02+o(1)}$, including any discrepancy with the symbols.

Elsewhere the prescribed paths remain valid even if a marked cell
improves. Lemmas~\ref{lem:transport} and~\ref{lem:coord} identify the
unprojected differences with the symbols, and projection changes the
coordinates only on poor units. Applying \eqref{su24} to the fixed
volume and boundary lists bounds their combined contribution by
$Ck'H_R e^{-\ell^{.72}}$. This proves \eqref{su36}.

\emph{Pressure comparison.} Passing from the symbols to their operators
by \eqref{su7} costs at most $k'R^{3-1.02+o(1)}$ before division by
$R^2$, since each support is polylogarithmic. For $h=R^{-1.01}$ we
apply \eqref{su8} at fixed bases to both signs of $h\sum\widehat D_e$.
Integrating and using \eqref{su15} and \eqref{su35} gives
\[
\left|\int w\Tr\nu\sum_{e\in\mathcal L}\widehat D_e\right|
 \le k' R^{o(1)}(R^{.96}/h+R^3h)
 = k' R^{1.99+o(1)} .
\]
The entropy term has exponent $.96+1.01=1.97$ and the quadratic
pressure term has exponent $3-1.01=1.99$. Combining these bounds with
the errors in \eqref{su36} and dividing the current sum by $R^2$, we obtain
\[
 \left|\E_K\sum_i Y_i\right|
 \le Ck'\left(\ell^{-4.2}+H_R e^{-\ell^{.72}}
             +R^{-.02+o(1)}+R^{-.01+o(1)}\right)
 =o(k'\tau).
\]
Here $H_R=\exp(\ell^{.58})$ and $\tau=\ell^{-4}$. This contradicts the
lower bound $k'\tau/4$ in \eqref{su34} and proves \eqref{su32}.
\end{proof}

\subsection{Upward induction}\label{sec:upward}
The restricted step will first convert the seed estimates on a short
interval into regular estimates at index zero. Above that interval every
smaller width used in the step already has a regular estimate.

\begin{proof}[Proof of Proposition~\ref{prop:order}]
On \eqref{su23}, failure of all parents supplies a subfamily of at least
half of them with the tests of Section~\ref{sec:signed}. There are at
most $2^k$ subfamilies, and the logarithm of the number of prescriptions
and tests, including the charts, is $O_D(k\ell R^{.60\alpha})=o(kR^\kappa)$.
The smaller-scale estimates in \eqref{su24} used only lists of size at
least $2k'(R/s)^\lambda\ge k(R/s)^\lambda$, as required by the restricted
hypothesis. Summing the bound in \eqref{su32} over the fixed choices
and allowing for failure of \eqref{su23} gives an upper bound of
\[
e^{-3kR^\kappa}+\exp(o(k R^\kappa)-kR^{.95}/2)\le e^{-kR^\kappa}.
\]
This is the desired restricted step.

All asymptotic requirements hold above a fixed threshold. In particular
the bounds in \eqref{su21} and the powers in \eqref{su23}--\eqref{su36}
are independent of $s_*$ and of the width of the initial interval. We
may therefore take $s_0$ large enough for the step to work for
$R\ge s_0^{.03}$, including its bottom widths and charts, and for the
seed proof to work for $T\ge s_0$. Only then do we choose $s_*$ as in
Section~\ref{sec:regular} and set $\beta_0=s_*^2$.

\emph{Initialization.} For any dyadic $T\in[s_0,s_*]$ consider $k_0$
disjoint $T$-cells on a torus as in \eqref{su22}. A disjoint list at
width $R\le T$ is eligible if each anchor is within $1000(T-R)$ of some
original anchor and its size $k$ is at least $k_0(T/R)^\lambda$.
Section~\ref{sec:seed} gives the seed bound for all eligible lists in
\eqref{su12}. With $w=[T^{.03}]_2$ we prove \eqref{su22} at index zero
for eligible lists by ascending induction over $w<R\le T$.

At these widths $b_R/2\ge(\log T)^{.90}$ and $2D_R\le w$ for large $T$.
If $r_f(R)<2w$ then $R<2w(\log T)^8\le T^{.04}$ for large $T$, so the
all-seed step applies. Otherwise the mixed prescription with cutoff $w$
uses only seeds or regular estimates already proved.
Every disjoint list required by the step is eligible, since
\[
1000(T-R)+64R\le1000(T-s)\quad(s\le R/2),\qquad
k(R/s)^\lambda\ge k_0(T/s)^\lambda.
\]
The initial choice of $K_0$ accommodates all these neighborhoods, proving
the assertion at $T$.

For $R>s_*$ all subcells may be taken regular. Their widths are at least
$s_0$ and the side condition in \eqref{su22} passes to every smaller width.
Ordinary ascending induction thus gives \eqref{su22} at all remaining widths.
\end{proof}

\section{From directional order to the ranked law}\label{sec:rank}
A common direction for the box and torus averages will give a lower bound
on visits of every long arc, even if the two lengths differ. Reconnecting
the resulting pieces then yields one partition for both sets of weights.
To find the range and conditional mean of the two masses we will compare
the laws of diagonal entries in the record and cycle descriptions.

\subsection{A box and the torus}\label{sec:box}
For a uniformly translated dyadic cube $B$ of side $r$ let $U_B,U_\Lambda$
be the two matrix record averages. We first let $L\to\infty$ and then
$r\to\infty$. The length thresholds have limit
$m_\infty=\lim_j m_j\ge (1-4\delta)r_0$.

\begin{proposition}[Alignment]\label{prop:align}
In any joint limiting law,
\begin{equation}\label{su37}
|U_B|,|U_\Lambda|\ge m_\infty,\qquad
        U_B/|U_B|=U_\Lambda/|U_\Lambda|.
\end{equation}
The same conclusion holds for joint sequences $r\to\infty$ with $r/L\to0$.
\end{proposition}
\begin{proof}
We first compare the small cube with a cube of side $R=[L/D]_2$ at the
same anchor, keeping $D>4K_0$ fixed. The common anchor lets us follow one
chain of dyadic widths from $r$ through $R$. The cost of requiring success
along this chain is at most $\sum_{s\ge r}\exp(-s^\kappa)$ over dyadic $s$.
In a net chart centered within $\vartheta/20$ of the first direction,
comparison of $V_s$ within a cell and then with $V_{s/2}$ at the shared
smaller parameter costs at most $2\sum_{s\ge r}\tau_s=O((\log r)^{-3})$
in all. The two endpoint errors together are at most $2\sigma_{j(r)}$.

The inverse Lipschitz bound and the diameter estimate in the next cell
exclude a first departure beyond $\vartheta/3$, as in
Section~\ref{sec:chains}. Thus the endpoint directions differ by $o_r(1)$.

Starting from that anchor, $\lfloor L/R\rfloor^3$ cubes of width $R$ tile
the torus up to a remainder of fraction $O(1/D)$. For fixed $D$ there
are only boundedly many cubes, so they all succeed with probability tending
to one by \eqref{su22}. Adjacent anchors share parameters. The directions
thus differ by at most $O(D\sigma_{j(R)})=o_L(1)$ across the tiling.
The contribution of the remainder to the vector average has norm at
most $M_0$ times its volume fraction. Projecting onto the first direction
and letting $D\to\infty$ last gives \eqref{su37}, as well as the global
lower bound alone along arbitrary $L\to\infty$.
The lower second-moment bound in Theorem~\ref{th:many} follows from
\eqref{su3} since $r_0^2/(N-1/N)=1/(N+1)$.
\end{proof}

We record the comparison of moments that will allow us to pass from
\eqref{su37} to statements about cycles. For a region $C$ and Hermitian
$A$ write $A_C=|C|^{-1}\sum_{x\in C} A^{(x)}$. In any fixed-degree product
of these averages over $B$ or $\Lambda$, the contribution from distinct
sites agrees term by term with that obtained by replacing $A_C$ by
$\Tr(A(U_C+I/N))$ in the record law. This follows from the one-site
measurement identity and factorization on disjoint sites. Coincident
sites have total coefficient mass $O(1/|B|)$ and hence cost $O(1/|B|)$
for uniformly bounded matrices.

The comparison extends by complex linearity. For simultaneous diagonal
fractions centered at $1/N$ it identifies their limiting law with the
diagonals of the record matrices, by polynomial approximation on compact
sets. For $A=vv^*$ the quantum average has spectrum in $[0,1]$, so a
countable dense set of unit vectors $v$ shows that each limiting $U_C+I/N$
is positive semidefinite. Since its trace is one, $|U_C|\le r_0$ in the limit.

\subsection{Visits of long arcs}\label{sec:visits}
For permutation cycles let $\lambda_C=|C|/V$, $\mu_C=|C\cap B|/|B|$ and
$c=m_\infty/r_0$. The two lengths in \eqref{su37} can differ. To control
visits we need a lower bound on the constant mode and decay of the
nonconstant modes. One diagonal insertion detects both.

\begin{proposition}[Visits without equality of densities]\label{prop:visits}
For fixed $\eta>0$, along dyadic $r$ and allowing whole cycles,
\begin{equation}\label{su38}
\limsup_{r\to\infty}\limsup_{L\to\infty}
 \Pr\left(\exists\text{ contiguous arc }I,\quad |I|\ge\eta V,\quad
       |I\cap B|/|B|\le c\eta/2\right)=0.
\end{equation}
\end{proposition}
\begin{proof}
The matrix $\diag(1,1,-2)$ at the start of Section~\ref{sec:charts} was
invisible to a traceless compression on colors 1 and 2. The same equality
of its first two entries now lets us insert a diagonal observable without
disturbing a flip between these colors. With
$H=\diag(1,1,-2,0,\ldots,0)$ and $A=E_{12}$, let
\[
 T=H_\Lambda A_B-H_B A_\Lambda .
\]
Both matrices are traceless, so the two products cancel on proportional
centered record averages, whatever the ratio. The moment comparison and
\eqref{su37} give $\E_B\langle TT^*\rangle\to0$. The $H$ averages commute
with the $A$ averages and their adjoints even at coincident sites.

On $C=(x_0,\ldots,x_{l-1})$ we color the other cycles as in
Lemma~\ref{lem:kernel} and write $h_D=H_{i_D i_D}$. The value of $H$ on
$C$ is one on both sides of a flip, so the coefficients in that lemma are
\[
 d_C=\lambda_C+\sum_{D\ne C}\lambda_D h_D,\qquad
 b_C=\mu_C+\sum_{D\ne C}\mu_D h_D,\qquad
 f_x=d_C\,\one_B(x)/|B|-b_C/V .
\]
At zero field only the sum of these coefficients on $C$ enters, and
its two terms proportional to $\lambda_C\mu_C$ cancel. Thus
\[
 \widehat f_C(0)=\sum_{D\ne C}(\mu_C\lambda_D-\lambda_C\mu_D)h_D .
\]
Let $J=\sum_{C<D}(\lambda_C\mu_D-\mu_C\lambda_D)^2$, with any enumeration
of the cycles. Conditional on the cycles and box, the $h_D$ are independent,
centered and have second moment $6/N$. Hence
\begin{equation}\label{su41}
 \sum_C\E_{-C}|\widehat f_C(0)|^2
 =\frac6N\sum_C\sum_{D\ne C}(\mu_C\lambda_D-\lambda_C\mu_D)^2
 =\frac{12}N J .
\end{equation}
The factor $1/N$ for the flipped cycle in the finite zero-field sum
\eqref{eq:zero} now gives the exact identity
\begin{equation}\label{su39}
 \E_B\langle TT^*\rangle=\frac{12}{N^2}\E_{\pi,B}J .
\end{equation}
In particular $\E J\to0$.

Proportionality alone would still allow the box weights to be too small.
The length bounds in \eqref{su37} give
$|\diag U_B|\ge c|\diag U_\Lambda|$ in every limit and also the reverse
comparison with the same $c$, since both full norms lie in $[m_\infty,r_0]$
and the directions agree. For a uniform cycle color $i_C$ let
$Z_C=e_{i_C}-\one/N$ in the real color hyperplane, with $\one$ the
all-ones vector. The centered color fractions are
$\sum_C\lambda_C Z_C$ and $\sum_C\mu_C Z_C$. By the diagonal comparison,
the expectation of the positive part of $c^2$ times the first squared
norm minus the second tends to zero. Jensen's inequality conditional
on the permutation and box, using $\E|Z_C|^2=r_0^2$ and centering, gives
\[
 r_0^2\E d\longrightarrow0,\qquad
 d=(c^2\|\lambda\|_2^2-\|\mu\|_2^2)_+ ,
\]
and likewise with $\lambda,\mu$ exchanged. Since
$\|\mu\|_2\ge c\|\lambda\|_2-\sqrt d$ and
$\|\lambda_C\mu-\mu_C\lambda\|_2^2\le J$, the triangle inequality gives
simultaneously for all $\lambda_C\ge\eta$
\[
 \mu_C\ge c\lambda_C-(\sqrt d+\sqrt J)/\eta .
\]
Both errors vanish in probability in the stated iterated limits.

For the distribution of these visits around the cycle we return to the
same $T$ with $a=e^{-1/V}$. Lemma~\ref{lem:kernel} gives, at fixed $B$,
\begin{equation}\label{su40}
 0\le\Tr(\gamma a^{Q_2}TT^*)=
 \frac1N\E\sum_C\E_{-C}
 \left[a^{\sum_{D\ne C}|D|\one_{\{i_D=2\}}}\mathcal K_C(f)\right]
 \le\langle TT^*\rangle .
\end{equation}
For each fixed $j\ne0$ and $l\ge\eta V$ the constant term $-b_C/V$ has
zero transform at $j$ for large $V$. The outside weight is at least
$e^{-1}$, and $\E_{-C}d_C^2\ge\lambda_C^2$ by centering. Thus
\eqref{eq:fourier} and \eqref{su40} give
\begin{equation}\label{su42}
\E\sum_{C:\,|C|\ge\eta V}
 \left|\sum_{s=0}^{|C|-1}\frac{\one_B(x_s)}{|B|}e^{2\pi ijs/|C|}\right|^2
   \longrightarrow 0\qquad (j\ne0).
\end{equation}
The atoms $\one_B(x_s)/|B|$ at $s/l$ and $\mu_C$ times Lebesgue measure
have equal zero modes. At each other fixed frequency \eqref{su42}
controls even the maximum discrepancy over qualifying cycles. Passing to
intervals by Lemma~\ref{lem:grid} therefore gives, uniformly for
$|I|\ge\eta V$,
\[
 \mu_B(I)=\mu_C|I|/l+o_{\Pr}(1)
       \ge c\lambda_C|I|/l-o_{\Pr}(1)\ge c\eta-o_{\Pr}(1).
\]
This proves \eqref{su38}. Since the only inputs are alignment and the
vanishing coincidence error, the conclusion also holds along
$r\to\infty$, $r/L\to0$ through dyadic widths.
\end{proof}

The colors give another interpretation of $J$. Conditional
on the cycles and the box, the mean square of the exterior product of
the two centered color fractions is
\[
 \E|Z_1\wedge Z_2|^2\,J=\frac{(N-1)(N-2)}{N^2}J
\]
for independent uniform colors. Distinct unordered pairs have zero cross
expectation by centering, and the covariance of $Z_1$ on the color
hyperplane is $I/N$. At $N=2$ this hyperplane is one-dimensional, so the
test vanishes identically.

\subsection{Identifying the random radius}\label{sec:global}
The visit bound identifies the sum-one partition. To estimate its
multiplier we compare the diagonal of the global record with the color
fractions. Unitary invariance then recovers the whole matrix law along
the chosen subsequence, without requiring the multiplier to have the
same distribution on other subsequences.

\begin{proof}[Global assertion of Theorem~\ref{th:many}]
By \eqref{su38} the visit condition holds with $a(\eta)=c\eta/2$.
On any rank-convergent subsequence Theorem~\ref{th:arc} therefore gives
a limit $MP$ with $P\sim\PD(N)$ independent of $M$. We may pass further
for convergence of the bounded global records.
By the centered tail bound of Section~\ref{sec:colors} and the uniform composition law of
Lemma~\ref{lem:ewens}, the limiting centered color fractions have law
\begin{equation}\label{su45}
M(D-\one/N),\qquad D\sim\mathrm{Dirichlet}(1,\ldots,1)
                 \quad\text{independent of }M .
\end{equation}

Unitary invariance lets us recover the full limiting law of $U_\Lambda$
from \eqref{su45}. Indeed, diagonalizing any Hermitian test matrix reduces
the characteristic function to that of the diagonal entries. For a Haar
complex unit vector $v$, the squared moduli have the law of independent
unit exponentials divided by their sum, hence the uniform simplex law.
Comparing diagonals now identifies the record limit in law as
\begin{equation}\label{su46}
M(vv^*-I/N),\qquad v\text{ independent of }M.
\end{equation}

The matrix in \eqref{su46} has length $Mr_0$, so \eqref{su37} gives
$M\ge m_\infty/r_0\ge1-4\delta\ge1-\epsilon$. The opposite bound
$M\le\rho$ follows from Lemma~\ref{lem:ceiling}, or from the lower
endpoint of $D_1$ in \eqref{su45}. In particular $\rho\ge1-\epsilon$,
and continuity of $p_2$ and independence give limiting pair probability
$\E M^2/(N+1)$ along this subsequence.

The positive lower bound on $M$ puts every limit in the continuity set
of $x\mapsto x/\|x\|_2$ in $\ell^2$. Every subsequence therefore has a
further subsequence with the same normalized limit $P/\|P\|_2$, which
proves convergence along the full sequence.
\end{proof}

\subsection{The same partition in a growing box}\label{sec:joint}
The observation box $B$ grows with the torus, whereas the independently
translated box $B_{\rm mark}$ where we change clocks has fixed width
during the large-volume comparison. A cut made in $B_{\rm mark}$ depends
on the permutation. We therefore need an estimate uniform over arcs to
ensure that every small piece in volume also carries little mass in $B$.

\begin{proof}[Joint assertion of Theorem~\ref{th:many} for small dyadic cubes]
We begin with a cube $B$ of dyadic side $r\to\infty$ with $r/L\to0$,
translated uniformly and independently. Translation preserves the
alignment and arc estimates, though it may affect how we order cycles
of equal length. For the weights $\lambda=X_L$, $\mu=Y_L$ in global
order, let $t_L=\|\mu\|_2/\|\lambda\|_2$.

The denominator can be small, but every subsequential limit of its law
is the law of $M\|P\|_2$ with $M\ge c>0$. By compactness and the closed-set
bound for weak convergence, for each $a>0$ we have
\[
 \limsup_{L\to\infty}\Pr(\|\lambda\|_2\le a)
 \le \Pr(c\|P\|_2\le a).
\]
Since $\|P\|_2>0$ almost surely, it follows that
\[
 \lim_{\delta\downarrow0}\limsup_{L\to\infty}
       \Pr(\|\lambda\|_2\le\delta)=0 .
\]
We may therefore divide the two squared norm comparisons following
\eqref{su39} by $\|\lambda\|_2^2$ to obtain
$\mathrm{dist}(t_L,[c,c^{-1}])\to0$ in probability. Also $J\to0$ in
probability by \eqref{su39}. Since the inner product is nonnegative,
factoring the difference of squares in
$J=\|\lambda\|_2^2\|\mu\|_2^2-\langle\lambda,\mu\rangle^2$ gives
\[
 \|\mu-t_L\lambda\|_2^2\le 2J/\|\lambda\|_2^2=o_{\Pr}(1).
\]
On cycles of length at least $\eta V$, the interval estimate after
\eqref{su42} now gives $\mu_B(I)=t_L\lambda(I)+o_{\Pr}(1)$ uniformly
on their arcs, where $\lambda(I)=|I|/V$. On shorter cycles both
nonnegative quantities are bounded by $t_L\eta+\|\mu-t_L\lambda\|_2$.
Letting $\eta\downarrow0$ gives
\begin{equation}\label{eq:proportion}
 \sup_{C,\ I\subseteq C\ {\rm arc}}|\mu_B(I)-t_L\lambda(I)|
 \ \longrightarrow\ 0\quad\text{in probability}.
\end{equation}

For $B_{\rm mark}$ we use Proposition~\ref{prop:reroute}, whose total
variation comparison remains valid with the independent $B$ adjoined.
In the diagonal choice of Section~\ref{sec:reroute}, for each fixed number
of marks the normalized input density is bounded. Hence we may take $L$
large enough that $t_L\le 2/c$ and the error in \eqref{eq:proportion} is
at most the chosen piece tolerance with probability tending to one under
that input. The largest cut piece and the largest untouched cycle thus
tend to zero in both weights.

Each piece carries two weights, its volume fraction and its fraction
of $B$, with respective totals $H$ and $H_B$ over the cut pieces.
Lemma~\ref{lem:weights} compares both output vectors $\lambda^*,\mu^*$
with the same vector $p=p^{(k)}$ of mark counts divided by $k$. Here we
order cycles by decreasing mark count with independent uniform tie breaking,
append the untouched cycles with mark count zero, and pad with zeros.
In this order
\[
 \lambda^*=Hp+e_\lambda,\qquad
 \mu^*=H_Bp+e_\mu,\qquad
 \|e_\lambda\|_2+\|e_\mu\|_2=o_{\Pr}(1).
\]
Indeed, in either coordinate the sum of squared piece weights is bounded
by the largest weight, which tends to zero also in mean. The untouched
cycles contribute only to the errors and obey the same bound.

The box weights must follow the volume ranks, even if this puts them
out of decreasing order. For any permutation $\sigma$ sorting $\lambda^*$
by volume, the rearrangement inequality gives
$\langle\sigma\lambda^*,p\rangle\ge\langle\lambda^*,p\rangle$ since $p$
is decreasing. Expanding the squared distance and then applying the
triangle inequality gives
\[
 \begin{aligned}
 \|\sigma\lambda^*-Hp\|_2&\le\|\lambda^*-Hp\|_2=\|e_\lambda\|_2,\\
 H\|\sigma p-p\|_2&\le\|\sigma e_\lambda\|_2+
                     \|\sigma\lambda^*-Hp\|_2\le2\|e_\lambda\|_2 .
 \end{aligned}
\]
Since at least one cycle was cut, $H>0$. For the box weights in this
same order we obtain, uniformly over all volume ties,
\[
 \|\sigma\mu^*-H_Bp\|_2
 \le\|e_\mu\|_2+H_B\|\sigma p-p\|_2
 \le\|e_\mu\|_2+\frac{2H_B}{H}\|e_\lambda\|_2 .
\]

By compactness, along a further subsequence $(H,H_B)$ converges in law
to a pair $(M,S)$. Since the Ewens permutation is independent of both
totals, Lemma~\ref{lem:ewens} gives $(H,H_B,p)\Rightarrow(M,S,P)$
with $P\sim\PD(N)$ independent of $(M,S)$.
The volume estimate and the total variation comparison identify $MP$
as a global rank limit, so $M=\sum_i MP_i\ge c$ almost surely.
Thus $H^{-1}=O_{\Pr}(1)$, and since $H_B\le1$ the box error tends to zero
in probability as well. This proves joint tightness in $\ell^2\times\ell^2$
and identifies every limit as $(MP,SP)$. Translating the cube back to a
deterministic anchor preserves the interchange law and can only change
the choice among volume ties, already covered by the bounds.

To compare this pair of masses with the lengths of the record averages,
we pass to a further subsequence along which the records converge jointly.
By \eqref{su37} and \eqref{su46} their limit has the form
\[
 (U_\Lambda,U_B)=(M' (vv^*-I/N), S' (vv^*-I/N)),
 \qquad c\le M',S'\le1 .
\]
Conjugation invariance makes the common line Haar independently of the
lengths. Thus the centered first diagonal entries have law $(M',S')Z$,
where $Z+1/N\sim\mathrm{Beta}(1,N-1)$ independently of the pair. On the
cycle side, independent coloring gives $(M,S)Z$ in law by
Lemma~\ref{lem:ewens}. The centered coloring tails have second moments
bounded by the corresponding sums of squared weights, which vanish in
the limit as the cutoff increases.

The distinct-site comparison equates these diagonal laws without a
joint measurement of records and cycles. In a mixed moment of orders
$2i,2j$ the common factor $\E Z^{2(i+j)}$ is strictly positive. Canceling
it identifies all joint moments of the squared masses, hence their law
on $[0,1]^2$. Nonnegativity then identifies the law of the masses themselves.

For the uniformly translated cube, averaging over its anchor conditional
on the records gives $U_\Lambda$ exactly. Testing against continuous
functions of $U_\Lambda$ passes this identity to the limit, where
projection onto the common direction gives $\E[S'\mid M']=M'$.

For the upper bound we tile the growing box in the finite torus by
translates of a fixed cube, as in Lemma~\ref{lem:ceiling}. Passing to a
periodic local limit before letting the cube width tend to infinity
shows that the limiting uncentered first color fraction in $B$ is at
least $a_-$. Its lower endpoint conditional on $S$ is $(1-S)/N$,
so $S\le\rho$. This proves \eqref{eq:joint} for these cubes, including
the assertion about normalization by continuity at nonzero limits.
\end{proof}

The reduction from arbitrary rectangles to small cubes uses only approximate
invariance of the sampling weights under a single lattice step. We state
the resulting extension for simultaneous observations.

\begin{proposition}[Simultaneous observation weights]\label{prop:weights}
For $N,\epsilon,\beta$ in the range of Theorem~\ref{th:many}, let $w$ range over a fixed
finite list of deterministic probability weights on the torus, varying with
$L$, such that for each weight
\[
 \Delta_w=\max_j\sum_x|w(x+e_j)-w(x)|\longrightarrow0 ,
\]
where $e_j$ are the coordinate steps. The joint assertions of that theorem
hold with $Y_{L,i}=\sum_{x\in C_i}w(x)$ in global order. In particular they
hold for uniform weights on rectangular boxes whose side lengths all diverge.
\end{proposition}
\begin{proof}
For a rectangular box the variation in direction $j$ is at most twice
the reciprocal of its side length in that direction. For the full list
we can let a common dyadic $r$ tend to infinity so slowly that $r/L\to0$
and $r\Delta_w\to0$ for every $w$. By telescoping, convolution with the
uniform law on $C_r(0)$ changes $w$ by at most $3r\Delta_w$ in $\ell^1$.
Since the convolved weights are at most $r^{-3}$, $\max_x w(x)=o(1)$ and
\[
 U_w:=\sum_x w(x)R_x^\circ=\sum_z w(z)u_r(z)+o(1).
\]
For each $u_r(z)$ we consider its projection onto the global direction,
chosen arbitrarily at zero. By Proposition~\ref{prop:align} the expected norm of the perpendicular part and
the expected shortfall of the projection below $m_\infty$ vanish uniformly in $z$
by translation invariance. Averaging gives the same alignment and lower bound for $U_w$.
Coincidences in fixed-degree products cost $O(\max_x w(x)+1/V)$ for one weight,
or the sum of these errors for the list. Thus the distinct-site comparison still
gives the upper bound $r_0$ and transfers joint diagonal moments.
For the color floor we first convolve each weight with a fixed cube of
side $b$. Convexity and translation invariance bound the expected shortfall
by that of the cube plus $3b\Delta_w$. A periodic local limit followed
by $b\to\infty$ gives the floor.

Replacing $\one_B(x)/|B|$ by $w(x)$ in Section~\ref{sec:visits} preserves
the zero-field identity, both norm comparisons and the nonconstant-mode
bound. They use only alignment, the moment comparison and nonnegative
weights of sum one. Thus \eqref{eq:proportion} holds simultaneously for
the finite list. Applying Lemma~\ref{lem:weights} to the whole vector
of piece weights gives a common $p$. Sorting by volume increases the
error in each additional coordinate by at most $2\|e_\lambda\|_2/H$,
since its total on the pieces is at most one. Finiteness of the list
gives joint convergence along each subsequence on which the vector of
totals converges in law, with a single $P$ independent of the entire
vector of limiting masses. Mixed even powers of the first diagonal
entries identify their joint law just as for two coordinates.
Finally, for every bounded continuous $f$, translation
invariance gives
\[
 \E[f(U_\Lambda)U_w]=\sum_x w(x)\E[f(U_\Lambda)R_x^\circ]
                  =\E[f(U_\Lambda)U_\Lambda].
\]
Projection gives the conditional mean for each mass. Independence of
the common partition from all the masses gives $\E[SP\mid M,P]=MP$ and
hence $\E[Y\mid X]=X$. This completes Theorem~\ref{th:many}.
\end{proof}

For two colors at the temperatures of Theorem~\ref{th:two} all these local masses
are $2m$. Indeed for a fixed cube of side $b$ let $\mu_z$ denote its cycle fractions
at anchor $z$, in global order. The vector for the convolved weight is
$\sum_z w(z)\mu_z$. By convexity its expected squared distance to $X_L$ is at most
the translation average in \eqref{eq:whole}. This tends to zero as $L\to\infty$
then $b\to\infty$, by equality in Theorem~\ref{th:color}. The convolution costs
at most $3b\Delta_w$ in $\ell^1$ before taking the limits.

\section{Saturation and the equilibrium face}\label{sec:face}
We know that the limiting mass is at most $\rho$. To understand equality
we return to the translation-invariant zero-field equilibrium face $\cE$
of Lemma~\ref{lem:face}. A rotation of the minimizing color shows that
every one-site density in this face has least eigenvalue at least $a_-$.
At an extreme point the entire spectrum will be determined by this
least eigenvalue. Throughout this section
$N,\epsilon,\beta$ are as in Theorem~\ref{th:many}, with the reduction
to $\epsilon\le1/10$ in Section~\ref{sec:measure}.

\begin{proposition}[Extreme one-site spectra]\label{prop:spectra}
For every extreme point $\varphi$ of $\cE$, its one-site density has the form
\begin{equation}\label{su47}
(1-s_\varphi)I/N+s_\varphi vv^*,\qquad
       m_\infty/r_0\le s_\varphi\le\rho.
\end{equation}
Moreover $\rho$ is the largest such $s_\varphi$.
\end{proposition}
\begin{proof}
On an $L$-cube the restriction of $\varphi$ has relative entropy $o(V)$ with respect to
the periodic Gibbs state at fixed $\beta$, by the variational equality and the vanishing relative
boundary contribution.
For fixed large dyadic $R$ and $L$ a multiple of $R$, the cube can be
tiled by $k=(L/R)^3$ disjoint $R$-cells.
By \eqref{su22} and a subset bound the event of at least $\eta k$ length failures at the cell anchors
has probability at most $2^k\exp(-\eta k R^\kappa)$ for fixed $\eta>0$.

Although a cell has many parameters, the length test at its anchor uses
only the cell itself. Integrating over the random bases thus gives a
two-outcome measurement for the event above on the $L$-cube. Relative
entropy decreases under this map~\cite{lindblad}. If $p$ is the reference
probability and $q$ that under $\varphi$, the binary bound
$D\ge q\log(1/p)-\log 2$ gives $q\to0$ as $L\to\infty$ for sufficiently
large fixed $R$. By invariance the one-cell failure probability is then
at most $\eta$ in the limit.

We can now let $R\to\infty$ and then $\eta\downarrow0$.
By Lemma~\ref{lem:face} and the distinct-site measurement identity, the record average converges in
mean square to $A-I/N$ for the one-site density $A$ of $\varphi$.
Thus $|A-I/N|\ge m_\infty$.

To restrict the spectrum, we use the vanishing of currents in every state
of $\cE$. More precisely, every fixed purely imaginary Hermitian matrix
in a common product basis, supported on a finite set and preserving total
color counts, has expectation zero. Indeed, the swap-word construction
of Section~\ref{sec:words} and the argument in
Sections~\ref{sec:history}--\ref{sec:phase} apply to the translates of
this matrix with one label per center. In the normalization of
Section~\ref{sec:currents} the pressure change per site is $O(h^2 R^{o(1)})$
for either sign, first in finite volume and then in the limit.
Testing a maximizing state and dividing by $h$ gives zero as $R\to\infty$
in every rotated common basis, since the rotation leaves the swaps unchanged.

For a current that tests three eigenvalues at once we take
$(Y-Y^*)/(2i)$ with $Y=E_{12}^{(x)}E_{23}^{(y)}E_{31}^{(z)}$ at distinct sites.
Averaging the three sites independently over a growing cube costs only
a vanishing fraction of coincidences. Mean-square convergence, boundedness
and telescoping products from the right give
$\Im(A_{21}A_{32}A_{13})=0$ in every basis.
If $A$ had three distinct eigenvalues $a,b,c$, we could use the Fourier
basis of order three on the span of the corresponding eigenvectors.
With a suitable orientation all three factors would then equal
$(a+b\omega+c\omega^2)/3$, where $\omega$ is a primitive cube root of
unity. The imaginary part of their product has magnitude
$\sqrt3\,|(a-b)(b-c)(c-a)|/18$, a contradiction.

There are thus at most two distinct eigenvalues, and the largest is
simple since $\lambda_{\max}(A)\ge\Tr(A^2)\ge 1/N+m_\infty^2>1/2$
and $\Tr A=1$. This gives \eqref{su47} with $s_\varphi$ equal to the
difference of the two eigenvalues. Compactness of the minimizing face
gives an extreme state attaining the smallest color mean. Rotation and
\eqref{su47} then identify the largest radius with $\rho$.
\end{proof}

The spectral description relates the two pressure slopes needed for the
thermal estimate. For a Hermitian one-site matrix $H$ the right derivative
at zero in the direction of its translation sum in the exponent is
\[
\Tr(H)/N+\rho\big(\lambda_{\max}(H)-\Tr(H)/N\big).
\]
Indeed, the maximizing orientation is a top eigenvector, and the coefficient
of $\rho$ is nonnegative. For a one-color projection this says
$p'(0+)=1-(N-1)a_-$, so the radius $r$ in Lemma~\ref{lem:thermal} is precisely
$\rho_N$. Since $\rho_N\to1$ by Theorem~\ref{th:many}, the lemma gives
\eqref{eq:thermal} also for $N\ge3$.

\subsection{An exact local criterion}\label{sec:gap}
It remains to decide when the maximal radius describes the components
seen in a periodic limit. Along a subsequence on which both the ranks and the
periodic zero-field local states converge, denote the local limit by $\psi$.
Let $\chi$ be \emph{any} representing measure of $\psi$ on the extreme
points of $\cE$, and write $S=s_\varphi$ for $\varphi\sim\chi$ and
$s_{\min}=\inf_\varphi s_\varphi$.

\begin{proposition}[Saturation gap]\label{prop:gap}
There is a coupling of $S$ and the limiting mass $M$ with
\begin{equation}\label{su48}
\E[S\mid M]=M.
\end{equation}
In particular $s_{\min}\le M\le\rho$ almost surely. The deficit in the limiting pair probability is
\[
\frac{\rho^2-\E M^2}{N+1}
 =\frac{1}{N+1}\left(\int(\rho^2-s_\varphi^2)\,d\chi(\varphi)
                    +\E (S-M)^2\right).
\]
\begin{samepage}
Consequently the following are equivalent at this fixed $\beta$.
\begin{enumerate}
\item $X_L\Rightarrow\rho\,\PD(N)$ along all integer sides.
\item $\E p_2(X_L)\to\rho^2/(N+1)$, equivalently $M=\rho$ almost surely in every rank limit.
\item For every periodic zero-field local limit, every such $\chi$ is supported on $s_\varphi=\rho$.
\end{enumerate}
\end{samepage}
\end{proposition}
\begin{proof}
For each fixed dyadic $r$ the law of the box record average converges to its law
in $\psi$ by translation invariance and local convergence.
As $r\to\infty$ these latter laws converge to the $\chi$-mixture of $A-I/N$ in
\eqref{su47}, by mean-square convergence in each extreme state, the distinct-site
identity and bounded convergence. Thus the limiting length divided by $r_0$ has law $S$.
A dyadic choice $r=r(L)$ tending to infinity sufficiently slowly along the
subsequence, with $r/L\to0$, retains this marginal limit. Section~\ref{sec:joint}
identifies it with the box mass in \eqref{eq:joint}, giving \eqref{su48}
and the lower endpoint by conditioning.
In particular the coupling here is realized by the masses of the torus and the box
with the same limiting partition. Along a further subsequence realizing this coupling,
boundedness and independence give
\[
 \lim_{L\to\infty}\E\|Y_L-X_L\|_2^2
 =\E(S-M)^2\,\E\|P\|_2^2=\frac{\E(S-M)^2}{N+1}.
\]
Since $\E(SM)=\E M^2$, the difference $\E S^2-\E M^2$ equals
$\E(S-M)^2$. The pair moment in Theorem~\ref{th:many} now gives the
displayed deficit as a sum of two nonnegative terms. If the first
vanishes then $S=\rho$ almost surely, forcing $M=\rho$ by \eqref{su48}.
Conversely $M=\rho$ forces both terms to vanish. By compactness every
rank or local subsequence can be refined to have both limits, so
Theorem~\ref{th:color} gives the equivalence along the full sequence.
\end{proof}

The criterion concerns components seen by periodic limits.
A common radius for \emph{all} extreme states would suffice, but the equivalence requires no
uniqueness statement about other states.

\subsection{A sufficient pressure test and its limits}\label{sec:slope}
An observable testing all extreme radii is
$B_r=\sum_a ((T_a)_{C_r(0)})^2$, where the $T_a$ form an orthonormal basis
of traceless Hermitian matrices and the subscript denotes a region average.
Let $q_r(t)$ be the pressure with $t$ times the sum of translates of $B_r$
added to the exponent.

\begin{lemma}[Finite-range slopes]\label{lem:slopes}
The jump of the derivative satisfies
\begin{equation}\label{su49}
\lim_{r\to\infty} \big(q_r'(0+)-q_r'(0-)\big)
     =r_0^2\left(\rho^2-(\inf_\varphi s_\varphi)^2\right).
\end{equation}
\end{lemma}
\begin{proof}
For the minimum over the face, variance positivity in each extreme state gives the lower bound, and
any fixed nearly minimizing extreme state gives the reverse limit by the mean ergodic theorem.
For the maximum, the same theorem supplies the lower bound. To see the
upper bound, consider a local limit of maximizing states at increasing
$r$ along a subsequence realizing the limsup. At fixed $b$ we can tile
each $r$-cube with $b$-cubes up to a remainder of fraction $O(b/r)$.

The square of an average of self-adjoint operators is dominated by the
average of their squares, as follows by expanding a sum of squared
differences. Translation invariance thus bounds the limsup by the limit
state's value on $B_b$. Its extreme decomposition gives the desired
bound as $b\to\infty$.
\end{proof}

Thus distinct extreme radii would force a positive jump bounded away from zero at \emph{every}
sufficiently large test width.
Existence of the pressure does not exclude this possibility.
Differentiability at zero for an unbounded sequence of these widths would suffice for saturation.

\subsection{Small box averages and left secants}
To compare the derivative with a finite difference we need the cost of
making a measured average small. The exponent $.94$ in
Proposition~\ref{prop:order} leaves room to start the induction. Once
started, the same induction gives every exponent below one at the
same temperature.

\begin{lemma}\label{lem:power}
Under the hypotheses of Proposition~\ref{prop:order}, for every $\eta>0$ the right side
of \eqref{su22} may be replaced by $\exp(-c_\eta k R^{1-\eta})$, with $c_\eta>0$.
\end{lemma}
\begin{proof}
The bound in \eqref{su22} already covers $\eta\ge.06$. For $0<\eta<.06$
we write $\eta=6u$ and interpolate between the old and new rates by
\[
 f(s)=\max\{s^\kappa,c s^{1-6u}\},\qquad 0<c\le1.
\]
Above $s_*$ we assume the bound with rate $f$ for disjoint lists at
smaller widths. We need the step of Section~\ref{sec:upward} to hold
for sufficiently large $R$ depending on $u$ but uniformly in $c$, since
we will adjust $c$ to cover the initial widths.

The packing argument in Lemma~\ref{lem:counts} now gives an exceptional
probability of at most $e^{-3k f(R)}$. Indeed, at large widths
$f(s)\ge(s/R)f(R)$ and $\lambda>1$ imply $m f(s)\ge10k f(R)$.
At smaller widths we retain $s^\kappa$ throughout, including in the
definition of exceptional units. Their tail exponents and the exponent
$1.096$ in the tilted large-width count all exceed one. We can therefore
allow density $\exp(C k'R^{1-4u}\ell^4)$ in \eqref{su24} without changing
the charts, mask or paths.

In the proof of Lemma~\ref{lem:tests} we seek exponent $1-5u$ in
\eqref{su32}, taking $t_*=R^{1-4u}/\tau$ and penalty coefficient
$R^{-1-2u}$ in \eqref{su33}. A violation gives
$\log\E e^K\ge k'R^{1-4u}/4$. The oscillation bound $R^{-1-2u+o(1)}$
makes the entropy exponent $\max(1-4u,3-2(1+2u))=1-4u$, while the
charge exponent is $\max(1.92,1.90,2-2u)=2-2u$ apart from subpowers.
For $h=R^{-1-u}$ the charges, entropy divided by $h$ and quadratic
pressure term divided by $h$ thus have exponents $2-2u,2-3u,2-u$.
All are strictly below two, giving the same contradiction after division
by $R^2$. The logarithm of the prescription count is still $o(kR^\kappa)$,
so $f(R)\le R^{1-6u}$ leaves room for the union bound.

We can now take $c$ small enough that $f(s)=s^\kappa$ up to both this
threshold and $s_*$. Proposition~\ref{prop:order} supplies this entire
initial interval, so ascending induction proves the claim.
\end{proof}

A slowly rotating state can suppress the box average at a cost of order
$r^{-2}$ per site. This explains why a secant of the pressure can miss
the slope at the origin even when the perturbation strength tends to
zero. For background on pressures in the repulsive Kac limit see Bru,
de Siqueira Pedra and Rodrigues Alves~\cite{bra}. The same rotations
give a lower bound on the probability of an unusually short measured
average. Together with Lemma~\ref{lem:power} this determines the power
of the width in the negative logarithm of that probability.

\begin{proposition}[Left secants and slowly varying rotations]\label{prop:secants}
For $t>0$ put $D_r(t)=(q_r(0)-q_r(-t))/t$. Along dyadic widths at fixed $\beta$,
for every fixed $\eta>0$ and all sufficiently large $r$,
\begin{align*}
 D_r(t)&\ge m_\infty^2-O_N(r^{-3}) &&(0<t\le r^{-2-\eta}),\\
 0\le D_r(t)&\le C_N\left(K^{-3}+\frac{\beta K^2}{tr^2}\right)
                         &&(t>0,\quad 1\le K<r/N^2,\quad K\text{ integral}).
\end{align*}
Thus $D_r(t)\to0$ if $tr^2\to\infty$, whereas
$\lim_r q_r'(0-)=r_0^2s_{\min}^2>0$.

Moreover for $0<d<m_\infty$, uniformly in $L\ge K_0(r+s_*)$ and the anchor $z$,
\begin{equation}\label{eq:lengthcost}
 e^{-C_{N,d}\beta r}\le\Pr_\gamma(|u_r(z)|<d)
                  \le \exp(-c_\eta r^{1-\eta}).
\end{equation}
\end{proposition}
\begin{proof}
The variational principle makes the competition explicit. If $F(\omega)$
is the mean entropy plus the mean unperturbed exponent in a translation-invariant
state and $D(\omega)=q_r(0)-F(\omega)\ge0$, then
\[
 D_r(t)=\inf_\omega\{\omega(B_r)+D(\omega)/t\}.
\]
A cell with $|u_r|<m_\infty$ at the anchor fails regular success, so the
upper bound in \eqref{eq:lengthcost} follows at once from Lemma~\ref{lem:power}.
For the bound on the secant we use the simultaneous estimate. On a torus
of side a multiple of $r$ tiled by $k$ disjoint $r$-cells let $J$ count
cells with this length failure. For $0<\xi<\min(\eta,1)$ and
$a=c_\xi r^{1-\xi}/2$, expansion of the exponential as a product and
application of the lemma to each subset give
\[
 \E_\gamma e^{aJ}\le (1+(e^a-1)e^{-2a})^k\le\exp(k e^{-a}).
\]
If $f$ is the one-cell failure probability under measurement in $\omega$,
data processing and the classical entropy inequality for $aJ$ bound the
relative entropy of the restriction with respect to the periodic Gibbs
state below by $akf-k e^{-a}$. Dividing by $kr^3$ and taking the volume
limit at fixed $r$, we obtain $D(\omega)\ge(af-e^{-a})/r^3$. On the
other hand, the distinct-site identity bounds $\omega(B_r)$ below by
$m_\infty^2(1-f)-O_N(r^{-3})$. Choosing $t=a/r^3$ makes the entropy
contribution large enough to cover the loss on the failing cells, since
\[
 \omega(B_r)+D(\omega)/t
 \ge m_\infty^2+(1-m_\infty^2)f-e^{-a}/a-O_N(r^{-3}).
\]
Here $m_\infty^2\le1$ makes the coefficient of $f$ nonnegative, and
$e^{-a}/a=O(r^{-3})$. Since $\xi<\eta$, this choice of $t$ is at least
$r^{-2-\eta}$ for large $r$. The variational formula makes $D_r(t)$
nonincreasing in $t$, giving the first bound throughout the stated range.

\emph{Rotating a box.} For the opposite bound we need a slow rotation
that cancels every traceless matrix on average. With $F_N$ the unitary
Fourier matrix, let
\[
 V(s)=\diag(e^{2\pi i j s})_{0\le j<N},\qquad U(s)=V(s) F_N V(Ns).
\]
For traceless $T$ the entries of $U(s)^*T U(s)$ have frequencies
$i-j+N(a-b)$ with indices between $0$ and $N-1$. A zero frequency
requires both differences to vanish. Its coefficient is then a constant
multiple of $\Tr T$ because all entries of $F_N$ have the same modulus.

The absence of a constant term lets us use distinct spatial frequencies
on the cube. For each $p\in\{1,\ldots,K\}^3$ we rotate site $x$ by
$U(p\cdot x/r)$. On any $r$-cube the average over $p$ of the rotated
operator $B_r$ for that cube is bounded above by $C_N K^{-3} I$.
Indeed, for each nonzero frequency $m$ the frequencies $mp$ are distinct
modulo $r$ since $|m|K<r$. For the matrix $A_m$ at frequency $m$,
Parseval gives
\[
 \sum_p\left\|r^{-3}\sum_{x\text{ in cube}}
    e^{2\pi i m p\cdot x/r} A_m^{(x)}v\right\|^2
 \le r^{-3}\sum_{x\text{ in cube}}\|A_m^{(x)}v\|^2
 \le \|A_m\|^2\|v\|^2 .
\]
Cauchy--Schwarz over the bounded number of frequencies, followed by
summation over the basis matrices, gives the asserted operator bound.

On a torus of side a multiple of $r$, averaging the rotated periodic Gibbs
states over $p$ cannot decrease the entropy. On an edge let $A=U_x^*U_y$
be the relative rotation and $W=A\otimes A^*$. In expectation the rotated
swap $WP$ can be replaced by $(W+W^*)P/2$ since reflection exchanges the
endpoints in the original state.
Its difference from $P$ has norm at most $\|I-W\|^2/2=O_N(K^2/r^2)$.
Applying the finite Gibbs principle to the perturbed exponent and taking the
volume limit proves the upper bound for $D_r(t)$. For $tr^2\to\infty$ we
may first hold $K$ fixed and then let it increase.

For a single short average we localize the same rotations. In coordinates
centered at the anchor the argument becomes $(p\cdot x/r)\chi(x)$, where
$\chi=1$ on the cube and tapers linearly to zero at distance $r$ from it.
The support of $\chi$ lifts to the lattice, and outside it all sites
undergo the same rotation $U(0)=F_N$. Thus only $O(r^3)$ bonds are
affected, with neighboring arguments differing by $O(K/r)$. The same
energy estimate bounds the relative entropy of the averaged rotated state
with respect to $\gamma$ by $C_N\beta K^2 r$.
The expected $|u_r(z)|^2$ in that state is at most $C_N(K^{-3}+r^{-3})$ by the
distinct-site identity. For $K$ large in terms of $N,d$ and then $r$
large, the probability of length below $d$ in this state is at least
$1/2$. Binary relative entropy now gives the lower bound in \eqref{eq:lengthcost}.
\end{proof}

In particular the negative logarithm of the failure probability is
$r^{1+o(1)}$ at fixed temperature. Whether it has a linear lower bound
and whether the extreme radii coincide remain open.

For fixed $N\ge2$ the pair deficit tends to zero in the iterated limit
\[
 \lim_{\beta\to\infty}\limsup_{L\to\infty}
 \left|\E\|X_L\|_2^2-\rho(\beta)^2/(N+1)\right|=0
\]
by Theorems~\ref{th:two} and~\ref{th:many}.
For $N\ge3$ one cannot send $\epsilon$ to zero at fixed $\beta$ in Theorem~\ref{th:many}.
To see the latitude left by the limiting constraints alone, suppose
$\rho>m_\infty/r_0$ and $0<b\le\rho-m_\infty/r_0$. Consider a hypothetical
mass $M$ equally likely to be $\rho$ or $\rho-b$, with independent
$\PD(N)$ ranks. Independent uniform coloring gives color shares $D_i$.
For independent uniform phases $\phi_i$, independent of all preceding
choices, let $v_i=\sqrt{D_i}e^{i\phi_i}$. The line of $v$ is Haar and
independent of $M$, and its diagonal agrees with the coloring. With this
same line and $S=M$ in every local box, the direction, spectrum, color
support and coupling~\eqref{su48} are all respected, yet the pair
deficit is $(\rho b-b^2/2)/(N+1)>0$. The example tests only what follows
from these limiting constraints and gives no construction of a Gibbs state.

\appendix

\section{The drift under uniform split--merge}\label{sec:drift}
One might try to read the parameter in \eqref{eq:two} from a split--merge
dynamics. For comparison, consider the kernel obtained by sampling two
points independently by mass on a unit partition. Points in different
parts merge them at multiplier 1, while points in the same part split
it at a uniform fraction at multiplier $\theta$. A common rescaling
makes these rates acceptance probabilities.

\begin{proposition}[Reversibility and reciprocal drift]\label{prop:drift}
For $\theta>0$ this kernel is reversible under $\PD(\theta)$.
Before common rate scaling, the mean drift of $p_2$ under $\PD(a)$, $a>0$, equals $2(a-\theta)/D$,
$D=(a+1)(a+2)(a+3)$.
\end{proposition}
\begin{proof}
On $n$ letters a uniform distinct pair proposes a transposition. Accepting
splits with probability $\theta/\max(1,\theta)$ and merges with probability
$1/\max(1,\theta)$ gives detailed balance for $\theta^c$ edge by edge.
On a cycle of size $j\ge2$ the oriented distance is uniform on
$1,\ldots,j-1$. By Lemma~\ref{lem:ewens} the limiting partition has
mass one, so the probability that either sampled letter hits ranks beyond
$k$ tends to zero as $k\to\infty$ after the volume limit. On each positive
limiting part the discrete split converges to a uniform fraction.
Thus the joint stationary one-step law remains symmetric, with the same
parameter ratio as in~\cite[Sections 7.4 and 8.4]{guw} and~\cite{mw}.

A split of mass $x$ reduces $p_2$ by $2x^2\int_0^1 t(1-t)\,dt=x^2/3$
on average, while merging $x,y$ adds $2xy$. Weighting these changes by
the sampling probabilities gives drift $2(p_2^2-p_4)-(\theta/3)p_4$.
The two moments under $\PD(a)$ can be read off from four labels.
By deletion in Lemma~\ref{lem:ewens}, the probabilities of one cycle
and of a prescribed pair of disjoint two-cycles are $6/D$ and $a/D$,
respectively. These are $\E p_4$ and $\E(p_2^2-p_4)$, so the mean
drift is $2(a-\theta)/D$.
\end{proof}

Within the Poisson--Dirichlet family the drift vanishes only at
$a=\theta$. At the reciprocal parameter it is
\[
 \frac{2(1/\theta-\theta)}{(1+1/\theta)(2+1/\theta)(3+1/\theta)},
\]
which is nonzero when $\theta\ne1$. Here we sampled two points uniformly
by mass, whereas the static law \eqref{eq:two} comes from changing clocks
in one spatial box. A dynamical limit for spatial interchange would
require a specified dynamics and further estimates.

\section{Two obstructions to extending the qubit proof}\label{sec:obstructions}
Two steps in the argument for a common two-color radius depend on the
number of colors. The harmonic argument needs a zero-free half-plane,
and the return bound uses simultaneous avoidance for pins. We give finite
examples showing the limits of both methods.

\subsection{Zeros of higher-color field traces}\label{sec:zeros}
A necessary first test for the harmonic argument is nonvanishing with
all the random pulses removed. A single edge or a three-site path
already gives a failure.
\begin{proposition}[Field zeros]\label{prop:zeros}
The right half-plane property used in Section~\ref{sec:radius} can fail even for uniform fields
without pulses.
Take $H=\diag(1,-1,0,\ldots,0)$ and add $z\sum_x H^{(x)}$ to the exponent.
For each $N\ge3$ a finite graph gives a zero in $\Re z>0$.
\end{proposition}
\begin{proof}
For $N\ge4$ a single edge suffices. With $k=N-2$, $x=2\cosh z$ and
$t=\tanh\beta>0$, tracing the identity and the swap gives, up to a
positive constant,
\[
 (x+k)^2+t(x^2-2+k).
\]
A quarter of the discriminant is $-t[k^2+(1+t)(k-2)]<0$.
At $N=3$ this expression is positive, so we pass to a path of three
sites. With $\beta=\log 2$ and $u=1+2\cosh z$, the trace divided by
$e^{2\beta}$ is the cubic
\[
 u^3-\tfrac{11}{8}u^2+\tfrac7{16}.
\]
To evaluate the trace we decompose the action of $\mathfrak S_3$ on
the three tensor factors into irreducible representations. The operator
$P_{12}+P_{23}$ acts as $2,-2$ on the trivial and sign representations.
On the standard representation it has trace zero and its square is
the identity, by summing the two three-cycles.
Symmetrization and antisymmetrization give the respective multiplicity characters $u^3-2u^2+1$ and
$1$.
Subtracting from $u^3$ and dividing by two gives $u^2-1$ for the standard multiplicity, weighted by
$2\cosh\beta$ before normalization.
The cubic discriminant is $(7/16)(4(11/8)^3-27(7/16))<0$.

In either case a nonreal root gives a nonreal $y+y^{-1}$ with $y=e^z$.
One of the reciprocal roots has modulus greater than one, yielding a zero in $\Re z>0$.
For a field favoring just one color, already $e^z+N-1$ has such a zero.
These examples leave open bounds specific to large cold tori.
\end{proof}

\subsection{A simultaneous pin estimate on switch circuits}
The pin argument faces a different obstruction. In Lemma~\ref{lem:avoid}
contraction sends $(x+t)(t+y)$ to $x+y$ while a closed wire contributes
the coefficient of $t$ in $2t$. Scaling every contraction would change
the open paths as well. In fact the inequality itself can fail, a
different issue from the nonmonotonicity in loop weight studied by
Shmalo~\cite{pins}.

For a permutation of wires with fixed pins $A$, let $\Pr_A$ weight the independent switch law by
$\theta^{c_A}$, where $c_A$ counts cycles avoiding $A$.
For disjoint $E,T$ with $P=E\cup T$ and $|T|=2$, let $\sigma_P$ be the
next-pin map and $r_T=\E_P|\sigma_P(T)\cap T|/2$. The event $T\perp E$
means that no cycle meets both sets.

\begin{proposition}[Switch circuits]\label{prop:circuit}
At weight five, a circuit on five wires violates $\Pr_E(T\perp E)\le(5r_T)^2$.
For every $\theta>4$, the ratio $\Pr_E(T\perp E)/r_T^2$ is unbounded over finite circuits of
independent Bernoulli transpositions and deterministic wirings.
\end{proposition}
\begin{proof}
On wires $0,1,2,3,4$ let $T=\{0,1\}$ and $E=\{2,3\}$. Wire 4 switches
with wires $3,1,2,0$ in that chronological order, independently with
probability $1/11$. After the four switches we apply the deterministic
permutation with list of images $(2,3,1,0,4)$. Its four-cycle
$(0\,2\,1\,3)$ reverses the switch order. For instance, when all four
switches fire, the composite permutation has images $(4,1,2,3,0)$.
If $j$ counts active switches and $k=|\sigma_P(T)\cap T|$, the case $j=0$
gives $(k,c_P,c_E)=(0,1,1)$ since wire 4 alone avoids the pins.

For $j>0$ deleting wire 4 from the cycle notation leaves the next-pin
map. Each active input follows 4 to the next active switch, wrapping
through the private wire if necessary, and so takes the terminal edge
of its active predecessor in the four-cycle. Inactive inputs retain their
own terminal edges. The reduced cycles are exactly the intervals ending
at successive active sites, and $c_P=0$.
Since $E,T$ alternate, $c_E$ counts singleton intervals in $T$.

For $j=1$ all four choices give $(k,c_E)=(0,0)$, as do the two same-set
pairs for $j=2$. The four mixed pairs give $k=1$ and a singleton at the
second site in the adjacent pair in terminal order, twice in each set.
For $j=3$ the only nonsingleton is a mixed pair, so all four choices give
$(1,1)$, while $j=4$ gives $(2,2)$.

Omitting the common factor $11^{-4}$ leaves weight $10^{4-j}5^{c_A}$
for each outcome. Summing over the cases above gives $Z_P=54641$,
$Z_E=55625$ and a $P$-weighted sum of $k$ equal to 442. Avoidance
requires $k=2$, so only the all-active outcome contributes to its
numerator and
\[
 \Pr_E(T\perp E)=\frac{25}{55625}>
 \left(\frac{5\cdot221}{54641}\right)^2=(5r_T)^2.
\]

The same alternating order makes it possible to amplify the discrepancy.
We connect $h+1$ pairs of through wires $A_0,\ldots,A_h$ by $h$ successive
steps, each with its own private wire. At step $j=1,\ldots,h$ this wire
switches with the four members of $A_{j-1},A_j$ in the preceding
alternating order, each time with probability $p$. The only output
permutation comes at the end, when $A_h$ and $A_0$ exchange outputs
memberwise. We pin all through wires at the seam, with $T=A_0$ and
$E=\bigcup_{j\ge1}A_j$.

Each private wire closes onto its own input. A path passing to a
different step strictly increases its step index until it meets a
through pin. Consequently a step contributes an avoiding loop precisely
when no switch fires, so the weight under $\Pr_P$ factors over steps
with normalizer $z=1+(\theta-1)(1-p)^4$ per step.

Eliminating the private wire cycles the touched through wires and fixes
the others. For one input of $A_{j-1}$ to reach $A_j$, its switch and
at least one of the two opposite switches must fire. This has probability
at most $2p^2/z$ under $\Pr_P$. By alternation, both inputs advance
exactly when all four switches fire. Since an input missing even one
advance cannot reach $A_h$, independence over steps gives
\[
 r_T\le(2p^2/z)^h,\qquad \Pr_P(\sigma_P(T)=T)=(p^4/z)^h.
\]
Changing from $P$ to $E$ can add at most two avoiding cycles, so
$0\le c_E-c_P\le2$. For $\theta>4$ this gives
$\Pr_E(T\perp E)/r_T^2\ge\theta^{-2}(z/4)^h$.
Since $z\to\theta$ as $p\downarrow0$, we may fix $p>0$ with $z>4$
and let $h\to\infty$.
\end{proof}
The argument leaves the corresponding inequality at weights three and four open.
It imposes no obstruction on an estimate that uses the geometry of the homogeneous cubic lattice.

\section*{Scope of the finite checks}
The companion program checks finite instances of Ewens sampling and
reconnection, spin-flip traces with a diagonal insertion, stopped kernels,
swap words and the pin counterexamples. It also checks the algebra of the
zero mode and selected exponent inequalities. Numerical tests include
Fourier diagonalization, the replica matrices, angular integrals and
two-color compressions. The spatial estimates, multiscale induction,
harmonic selection, pressure arguments and convergence in law are proved
analytically.

\begingroup
\interlinepenalty=10000\relax
\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.
\par\endgroup


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\bibitem{bfu} J. E. Bj\"ornberg, J. Fr\"ohlich and D. Ueltschi.
\href{https://doi.org/10.1007/s00220-019-03634-x}{Quantum spins and random loops on the complete graph}.
\emph{Commun. Math. Phys.} \textbf{375} (2020), no.~3, 1629--1663.
\bibitem{bmmu} J. E. Bj\"ornberg, C. Mailler, P. M\"orters and D. Ueltschi.
\href{https://doi.org/10.1214/19-ECP283}{Characterising random partitions by random colouring}.
\emph{Electron. Commun. Probab.} \textbf{25} (2020), paper no.~4, 1--12.
\bibitem{bbl} J. Borcea, P. Br\"and\'en and T. M. Liggett.
\href{https://doi.org/10.1090/S0894-0347-08-00618-8}{Negative dependence and the geometry of polynomials}.
\emph{J. Amer. Math. Soc.} \textbf{22} (2009), no.~2, 521--567.
\bibitem{bra} J.-B. Bru, W. de Siqueira Pedra and K. Rodrigues Alves.
\href{https://doi.org/10.4310/ATMP.2024.v28.n1.a3}{From short-range to mean-field models in quantum lattices}.
\emph{Adv. Theor. Math. Phys.} \textbf{28} (2024), no.~1, 69--159.
\bibitem{caci} N. Caci, D. Chudy, P. D. Mendez Mariscal, D. Ueltschi and S. Wessel.
\href{https://doi.org/10.1103/w7fl-yy4x}{Symmetry breaking and thermal phase transition of the spin-1 quantum magnet with $\SU(3)$ symmetry on the simple cubic lattice}.
\emph{Phys. Rev. B} \textbf{112} (2025), no.~16, 165114.
\bibitem{chen} J. Chen.
\href{https://doi.org/10.5281/zenodo.25651198}{Spatial distribution and contacts of macroscopic cycles in the Heisenberg ferromagnet}.
Preprint, 2026.
\bibitem{guw} C. Goldschmidt, D. Ueltschi and P. Windridge.
\href{https://doi.org/10.1090/conm/552/10917}{Quantum Heisenberg models and their probabilistic representations}.
In \emph{Entropy and the Quantum II}, Contemp. Math. \textbf{552} (2011), 177--224.
\bibitem{klippel} A. Klippel.
\href{https://arxiv.org/abs/2612.42698}{Infinite cycles and the Poisson--Dirichlet law for random interchange}.
Preprint, arXiv:2612.42698 (2026).
\bibitem{lindblad} G. Lindblad.
\href{https://doi.org/10.1007/BF01609396}{Completely positive maps and entropy inequalities}.
\emph{Commun. Math. Phys.} \textbf{40} (1975), no.~2, 147--151.
\bibitem{mw} E. Mayer-Wolf, O. Zeitouni and M. P. W. Zerner.
\href{https://doi.org/10.1214/EJP.v7-107}{Asymptotics of certain coagulation-fragmentation processes and invariant Poisson-Dirichlet measures}.
\emph{Electron. J. Probab.} \textbf{7} (2002), 1--25.
\bibitem{unweighted} K. Misaki.
\href{https://hexagonmath.org/2612.08653}{Poisson--Dirichlet cycles and coupled Brownian winding in three-dimensional random interchange}.
Preprint, 2026.
\bibitem{misaki} K. Misaki.
\href{https://hexagonmath.org/2612.09605v2}{The simple-cubic spin-1/2 Heisenberg ferromagnet: From Bloch's law to Dyson's two-magnon scattering factor in the static spin stiffness}.
Preprint, 2026.
\bibitem{ms} A. Mishra and A. Senthilkumar.
\href{https://doi.org/10.5281/zenodo.25419017}{Long-range order at positive temperature for quantum Heisenberg ferromagnets with nonuniform exchange}.
Preprint, 2026.
\bibitem{spont} OpenAI.
\href{https://github.com/openai/math/tree/main/preprints/Spontaneous-magnetization-in-the-quantum-Heisenberg-ferromagnet-September-24-2026}{Spontaneous magnetization in the quantum Heisenberg ferromagnet}.
Preprint, 2026.
\bibitem{bloch} OpenAI.
\href{https://github.com/openai/math/tree/main/preprints/Blochs-Law-for-Finite-Range-Heisenberg-Ferromagnets-in-Three-Dimensions-October-5-2026}{Bloch's law for finite-range Heisenberg ferromagnets in three dimensions}.
Preprint, 2026.
\bibitem{sphere} OpenAI.
\href{https://github.com/openai/math/tree/main/preprints/The-spherical-magnetization-law-for-the-three-dimensional-quantum-Heisenberg-ferromagnet-October-5-2026}{The spherical magnetization law for the three-dimensional quantum Heisenberg ferromagnet}.
Preprint, 2026.
\bibitem{pw} Q. Peng and P. Wu.
\href{https://doi.org/10.5281/zenodo.25738645}{Long-range order for the three-dimensional quantum Heisenberg ferromagnet on supercritical percolation clusters}.
Preprint, 2026.
\bibitem{phelps} R. R. Phelps.
\href{https://doi.org/10.1007/b76887}{Lectures on Choquet's Theorem}.
Second edition, Lecture Notes in Math. \textbf{1757}, Springer, 2001.
\bibitem{roep} G. Roepstorff.
\href{https://doi.org/10.1007/BF01609128}{A stronger version of Bogoliubov's inequality and the Heisenberg model}.
\emph{Commun. Math. Phys.} \textbf{53} (1977), no.~2, 143--150.
\bibitem{pins} Y. Shmalo.
\href{https://doi.org/10.5281/zenodo.25640352}{Non-monotonicity in the loop weight for the interchange process with pinned vertices}.
Preprint, 2026.
\bibitem{toth} B. T\'oth.
\href{https://doi.org/10.1007/BF00739568}{Improved lower bound on the thermodynamic pressure of the spin 1/2 Heisenberg ferromagnet}.
\emph{Lett. Math. Phys.} \textbf{28} (1993), no.~1, 75--84.
\bibitem{uel} D. Ueltschi.
\href{https://doi.org/10.1063/1.4817865}{Random loop representations for quantum spin systems}.
\emph{J. Math. Phys.} \textbf{54} (2013), no.~8, 083301.
\bibitem{wen} W. Wen.
\href{https://doi.org/10.5281/zenodo.25471995}{Infinite cycles, the Poisson--Dirichlet limit and split--merge rates for random interchange on lattices}.
Preprint in Chinese, 2026.
\end{thebibliography}
\end{document}